\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6in,textheight=8.90in,centering]{geometry}
\usepackage{lmodern,amssymb,booktabs,tikz}
\usepackage{microtype}
\usepackage[hidelinks,pdfusetitle,hypertexnames=false]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[prop]{Remark}
\newcommand{\HH}{\mathbb H}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}

\DeclareMathOperator{\vol}{vol}

\newcommand{\voct}{v_{\mathrm{oct}}}
\newcommand{\vthree}{v_{\mathrm{tet}}}
\definecolor{ink}{gray}{0.10}
\definecolor{teal}{RGB}{19,79,105}
\allowdisplaybreaks[1]
\newcommand{\FF}{\mathbb F_2}
\newcommand{\CC}{\mathbb C}
\DeclareMathOperator{\area}{area}

\newcommand{\HHs}{\mathcal H}
\newcommand{\PPs}{\mathcal P}
\newcommand{\GGs}{\mathcal G}
\DeclareMathOperator{\sys}{sys}

\hypersetup{pdftitle={Volume per cusp in hyperbolic three-manifolds},pdfauthor={Saijun Wang},pdfsubject={Hyperbolic geometry and low-dimensional topology}}
\title[Volume per cusp]{Volume per cusp in hyperbolic three-manifolds}
\author{Saijun Wang}
\date{19 December 2026. Preprint}
\begin{document}
\begin{abstract}
We study the least volume of a finite-volume hyperbolic three-manifold
with a prescribed number of cusps. Allowing nonorientable manifolds,
we obtain a unique minimizer for each of three and four cusps.
Their volumes are those of one regular ideal octahedron and six
regular ideal tetrahedra, respectively. For $n\ge5$ we obtain a lower bound of $1.907n$ by
estimating each cusp region separately. A condition on peripheral
homology improves the coefficient to $3\pi/4$ in the orientable case.
We also give an argument for existence of the limiting orientable
volume per cusp and express it as an infimum over manifolds with
two totally geodesic thrice-punctured spheres as boundary.
The identification of this limit with the volume of the regular
ideal octahedron, conjectured by Agol, remains open.
\end{abstract}
\maketitle

\section{Introduction}
Let $N$ be a connected complete hyperbolic three-manifold of
curvature $-1$, of finite volume and without boundary. We allow
nonorientable manifolds. Let $\mu_n$ denote the least volume of
such a manifold with $n$ cusps and $\mu_n^+$ the corresponding
orientable minimum. The existence of minima follows from the
J{\o}rgensen--Thurston volume theorem \cite{ThNotes}, using
the orientation double cover in the nonorientable case. Write
$\vthree=1.0149416\ldots$ and $\voct=3.6638623\ldots$ for the
volumes of the regular ideal tetrahedron and octahedron.

\begin{thm}\label{thm:main}
The unrestricted minima satisfy
\[
    \mu_3=\voct,\qquad \mu_4=6\vthree,\qquad
    1.907\,n<\mu_n\le(n-2)\voct\quad(n\ge5).
\]
For odd $n\ge5$ the lower bound improves to $1.907\,n+0.0029$.
Up to isometry, only the examples $N_0$ and $N_*$ of Adams and
Sherman \cite{AS} attain the three- and four-cusp minima,
respectively. Every other four-cusped manifold has
volume greater than $6.095$.
\end{thm}

In particular there is a single comparison valid for all $n\ge3$,
\[
                 \frac{n-1}{2}\voct\ \le\ \mu_n\ \le\ (n-2)\voct .
\]
Equality in the lower bound occurs only for $n=3$. Neither this comparison
nor the sharper lower bound determines $\mu_n$ for $n\ge5$.
At five cusps Remark~\ref{num} and the minimally twisted five-chain
link complement \cite[\S1.1 of the preprint]{MPR} give
$9.53811<\mu_5\le 10\vthree=10.149416\ldots$.

For the history of the problem see the lists of Kirby \cite{Kir}
and Baykur, Kirby and Ruberman \cite[Problem~3.1(b),(d)]{K3}.
Adams \cite{Ad} proved $\vol N\ge n\vthree$, with equality
possible precisely at $n=1,2$. Thus $\vthree$ is the optimal
coefficient in a bound of the form $\vol N\ge cn$ valid for all
$n\ge1$ without an orientability assumption.
Adams and Sherman \cite[Theorems~5.1 and~5.2]{AS} identified $N_0$
and $N_*$ by the number of tetrahedra. The former has one torus
and two Klein bottle cusps, the latter four Klein bottle cusps.
A bound on the number of tetrahedra alone does not imply a volume
bound, since a tetrahedron can have arbitrarily small volume.
We recover the decompositions from volume inequalities.
For one cusp Adams \cite{AdOne} proved that the Gieseking
manifold uniquely minimizes volume, with $\mu_1=\vthree$.
Cao and Meyerhoff \cite{CaoM} proved $\mu_1^+=2\vthree$,
attained precisely by the figure-eight knot complement and its
sister. For orientable manifolds Agol \cite{Ag2} determined the minimum
at two cusps and Yoshida \cite{Y} at four. The orientable
three-cusp problem remains open here. See Zhang \cite{Z}.

\subsection{Volume per cusp}
Agol \cite[Conjecture~4.1]{Ag2} conjectured that
$\mu_n^+/n\to\voct$. The upper estimate
$\mu_n^+\le(n-1)\voct$ for $n\ge2$ follows from the cyclic
covers of the Whitehead link complement discussed by Venzke, as
reported by Agol \cite[\S4]{Ag2} and Kaiser, Purcell and Rollins
\cite{KPR}.
Indeed, the character dual to one component vanishes on the
other peripheral group because the linking number is zero.
A cover of degree $n-1$ has one cusp over the first component
and $n-1$ over the second. Thus the conjecture asks for the
largest possible leading coefficient. It leaves room for a
deficit at every finite cusp number.

We give two descriptions of the limiting quantity. Let $\HHs$ be
the class of orientable cusped manifolds without boundary containing a
closed embedded orientable incompressible nonseparating surface of
genus two. Let $\mathcal Q$ be the class of orientable manifolds
bounded by two totally geodesic thrice-punctured spheres, with three
annular cusps joining the two boundary components. Write $n(M)$ for
the number of torus cusps of $M$ and $h(Q)$ for that number in $Q$.
Then the argument of Theorems~\ref{reduce}, \ref{global} and
\ref{final} gives
\[
 1.907\ \le\
 \lim_{n\to\infty}\frac{\mu_n^+}{n}
 =\inf_{M\in\HHs}\frac{\vol M}{n(M)}
 =\inf_{\substack{Q\in\mathcal Q\\h(Q)>0}}\frac{\vol Q}{h(Q)}
 \ \le\ \voct .
\]
The last infimum can be restricted further, as in
Theorem~\ref{final}. Corollary~\ref{excessrank} gives an equivalent
test involving only the first Betti number and the cusp count.
The genus-two formulation leads to a quantitative sufficient
condition in Theorem~\ref{dense}.

\subsection{A bound without a cutting hypothesis}
Write $B_i$ for the cusp sections of a compact truncation of $N$,
and $\Gamma=\pi_1N$. A peripheral subgroup is the full stabilizer
of a lift of a cusp. A pair of distinct cusps is \emph{generating}
if some choice of their lifts gives peripheral subgroups generating
$\Gamma$. Put $b=\sqrt3/2$. Choose horospherical sections of
area $b$ and take Voronoi regions with respect to signed distance
from the lifted horoballs. Write $V_i$ for the quotient volume of
the region corresponding to $B_i$.

\begin{thm}\label{thm:general}
If $n\ge5$, then $V_i>1.907$ for every $i$. This also holds for
$n=3,4$ unless some two cusp sections induce a surjection
\[
 H_1(B_i;\FF)\oplus H_1(B_j;\FF)\longrightarrow H_1(N;\FF).
\]
\end{thm}

The lower estimate comes from two constraints. A free product of
peripheral groups gives a separation inequality for horoballs.
In a horosphere the separation depends on the labels as well as
the sizes of the horoballs. A weighted planar packing estimate and
a count of the angles in a Delaunay triangulation bound the volume
lost at the bisectors. With three peripheral factors one can
estimate several separations at once. Theorem~\ref{thm:triplevol}
gives the coefficient $3\pi/4$ under explicit rank assumptions.
Proposition~\ref{prop:surface} gives an alternative in terms of
closed surface groups.

We retain the equality analysis from an earlier three-cusp manuscript
\cite{SW}. For three Klein bottle cusps, Section~\ref{sec:threeklein}
uses a mod-two character to separate short returns to each cusp. In the four-cusp case we
recover the ideal tetrahedra from equalities in packing estimates.
The orientable asymptotic argument starts in Section~\ref{oct}.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents

\section{When the peripheral groups are free factors}\label{sec:group}

All homology in this section is over $\FF$ unless specified.
For a compact truncation $K$ of $N$ the rank of the image of
$H_1(\partial K)\to H_1(K)$ is $n$. In fact the connecting map
$H_2(K,\partial K)\to H_1(\partial K)$ is adjoint by duality
to the inclusion on first homology, and the two ranks add to $2n$
by exactness. For orientable $K$ the same holds over any field.
Write $\Gamma=\pi_1 N$. A peripheral subgroup means the full
stabilizer of a lift of a cusp.

\begin{lem}\label{lem:alt}
Assume $n\ge3$. If $\Gamma$ is generated either by two peripheral
subgroups from distinct cusps, or by one peripheral subgroup and
one extra element, then some pair of cusp sections surjects on
$H_1(N;\FF)$ as in Theorem~\ref{thm:general}. In particular
$b_1(N;\FF)=n\le4$. For orientable $N$ in either case one has
$H_1(N;\ZZ)\cong\ZZ^n$.
\end{lem}
\begin{proof}
In the case of two peripheral subgroups the
surjection is immediate, and the rank of the full boundary image
is $n$. In the second case $n\le b_1(N;\FF)\le3$. Thus $n=3$,
the first cusp contributes dimension two, and some other cusp
contributes a vector outside that image. For orientable $N$ the
same argument gives dimension $n$ over $\QQ$ and over every
prime field, excluding all torsion by the universal coefficient theorem.
\end{proof}

\begin{lem}\label{lem:group}
Assume $n\ge3$. For peripheral subgroups $P,Q$ from distinct
cusps and $g\notin P$, consider either natural map
\[
             P*Q\longrightarrow\Gamma,\qquad
             P*\langle g\rangle\longrightarrow\Gamma .
\]
Each map is either surjective or injective with image of
infinite index. Surjectivity of the first requires $n\le4$,
and surjectivity of the second requires $n=3$.
\end{lem}
\begin{proof}
Let $H$ be the image and $D$ the corresponding free product,
with $r=2$ or $1$ specified peripheral factors. Then $b_1(H)\le r+2$.
If $H$ has finite index $d>1$, each specified cusp has a lift
of degree one, so it has at least two lifts. There are at least
$n+r$ cusps in the cover. Its first Betti number is at least
$n+r>r+2$ by the same boundary calculation. Index one gives
the restrictions on $n$ by Lemma~\ref{lem:alt}.

Now let $H$ have infinite index. It is nonelementary since it contains
a rank-two parabolic subgroup and an element moving its fixed point.
It is also geometrically finite. Indeed its orientation-preserving subgroup of index at most
two is finitely generated and contains $\ZZ^2$. We use the subgroup tameness theorem, which follows from
the tameness theorems of Agol \cite{ATam} and Calegari and Gabai
\cite{CG} together with Canary's covering theorem \cite{Can}.
The formulation in \cite[Theorem~5.2 in the survey version]{AFW} applied in the
orientable cover rules out every alternative except geometric
finiteness, since a surface fiber group here cannot contain $\ZZ^2$.
Geometric finiteness is unchanged by finite extension.
The quotient $\HH^3/H$ has a compact aspherical core $C$ whose
boundary includes
the $r$ specified rank-two cusp sections and has negative total
Euler characteristic. Indeed, truncate the convex core along the
cusps, working first in the orientable cover and making the truncations
invariant under the covering group \cite{Bow,CEG}. The convex hull
has nonempty interior since a group preserving a plane cannot contain
a rank-two parabolic subgroup. Its quotient has nonempty pleated
boundary since the covolume is infinite and the convex core has finite
volume. The pleated surfaces have finite area and negative Euler
characteristic. Truncating and joining them along annular sections of
rank-one cusps does not change their total Euler characteristic.
Rank-two cusp sections are separate closed boundary components.
These assertions about the Euler characteristic and the rank-two
sections descend to the quotient. The prescribed sections are distinct
since they lie over distinct cusps of $N$, and their full stabilizers
in $\Gamma$ already belong to $H$.
In particular $\chi(C)=\chi(\partial C)/2\le -1$.

The specified $r$ classes in $H_2(C)$ are independent because there is
at least one further boundary component. Consequently
\[
 r+2\ge b_1(H)=1+b_2(C)-\chi(C)\ge r+2 .
\]
Thus $H_1(D)\to H_1(H)$ is an isomorphism, and $H_2(D)\to H_2(H)$
is onto since the specified classes already generate $H_2(C)$.
We recall the kernel argument in Stallings' mod-two theorem
\cite{St}. With $K=\ker(D\to H)$ the five-term sequence in group
homology \cite[Chapter~VII]{Brown} gives
\[
 H_2(D;\FF)\to H_2(H;\FF)\to K/([D,K]K^2)
       \to H_1(D;\FF)\to H_1(H;\FF).
\]
Thus $K=[D,K]K^2$. Inductively $K$ lies in every term of the
series $D_1=D$, $D_{j+1}=[D,D_j]D_j^2$. This series terminates
in every finite $2$-group. Hence the map is injective provided
$D$ is residually a finite $2$-group.

For that property, the Klein bottle group $\ZZ\rtimes_{-1}\ZZ$,
like $\ZZ^2$, has separating quotients by reducing coordinates
modulo powers of two. A nontrivial reduced word thus survives in a
free product of finitely many finite $2$-groups. The kernel of the natural map
of this free product to the direct product is free of finite rank
by its free action on the Bass--Serre tree \cite{Serre}. Its
characteristic lower exponent-$2$ central series has trivial
intersection and finite $2$-power indices, since free groups are
residually finite $2$-groups \cite{Gru}. Taking the same subgroups
in the free product gives the required separating quotients.
\end{proof}

\begin{thm}\label{thm:odd}
If $n\ge3$ is odd and either $n\ge5$ or no two cusp sections
surject as in Theorem~\ref{thm:general}, then $\vol N>1.907\, n+0.0029$.
\end{thm}

\begin{cor}\label{cor:small}
Suppose $n\ge3$ and $\vol N\le1.907\,n$. Then $n=3$ or $4$,
and $\dim H_1(N;\FF)=n$. If $N$ is orientable then
$H_1(N;\ZZ)\cong\ZZ^n$.
\end{cor}
\begin{proof}
We prove the local estimate in Theorem~\ref{thm:general} whenever
neither generation alternative of Lemma~\ref{lem:alt} holds.
Thus under the volume hypothesis at least one alternative holds,
and Lemma~\ref{lem:alt} applies.
\end{proof}

\begin{cor}\label{cor:links}
If $N$ is the complement of a three-component hyperbolic link
in $S^3$ with all pairwise linking numbers even, then
$\vol N>5.7239$. A four-component hyperbolic link in $S^3$ with volume at most
$7.628$ has a partition into two pairs such that the $2\times2$
matrix of linking numbers between the pairs has odd determinant.
\end{cor}
\begin{proof}
In the meridian basis a preferred longitude has coordinates
given by the linking numbers with the other components and zero
on its own component. After projecting away the two chosen
meridians the two longitude columns must span the remaining
coordinates over $\FF$ for surjectivity. Apply
Theorems~\ref{thm:general} and \ref{thm:odd}.
\end{proof}

\section{Area at infinity}\label{sec:area}
Decorate the cusps by horospheres of quotient area $b$. The decoration
initially need not be embedded. For distinct lifts with horoballs
$H,K$ put $w(H,K)=\exp d(H,K)$, using signed distance along the line
of centers, negative for overlap. When $H=\{t\ge1\}$ in upper
half-space, $K$ has Euclidean diameter $1/w(H,K)$. Write $s_i$ for
the least $w$ between distinct lifts of cusp $i$, and $w_{ij}$ for
the least $w$ between lifts of distinct cusps $i,j$. To see that the minima exist, shrink all horoballs by the same
factor until they are disjoint. At a fixed lift at infinity,
an upper weight bound gives a positive lower bound on the diameters of the
finite horoballs. Disjointness then gives only finitely many such
centers modulo the stabilizer of the fixed lift. Uniform shrinking
multiplies all weights by a common factor.
Scaling areas by $a_i>0$ gives a packing exactly when
\begin{equation}\label{eq:packing}
             a_i\le s_i,\qquad a_i a_j\le w_{ij}^2 \quad(i\ne j).
\end{equation}

For an orbit of pairs of lifts of different labels $i,j$, fixing the
first lift $H$ leaves one orbit of centers of the second lift under
$P=\operatorname{Stab}(H)$. We call this a $j$-orbit at $i$. It is a
\emph{nearest orbit} if the weight is $w_{ij}$. The action of $P$ on
the Euclidean plane is free, so each orbit has one point per area $b$.
In particular the stabilizer of two distinct lifts is trivial.

We recall two packing bounds. In the Euclidean plane a periodic point
set of separation $\delta$ has area per point at least $b\delta^2$,
with equality only for a triangular lattice \cite{Fej}. After scaling
to $\delta=1$, the latter assertion follows by taking Voronoi polygons
on a large translation quotient. A polygon with $k$ sides containing
the central disk of radius $1/2$ has area at least $k\tan(\pi/k)/4$,
by moving the sides inwards to tangency and using convexity on the
angular gaps. The mean side count is at most six by Euler's formula.
Strict convexity and monotonic decrease of $x\tan(\pi/x)$ for $x\ge3$
force regular hexagons at equality. Passing to the translation cover
does not change the area per point on a Klein bottle.

In $\HH^3$, the horoball density bound of B\"or\"oczky
\cite{Bor,AdD} is $b/\vthree$. As the total volume of the cusp
neighborhoods is $(b/2)\sum_i a_i$, any packing satisfies
\begin{equation}\label{eq:density}
                    \vol N\ge(\vthree/2)\sum_i a_i .
\end{equation}
One may apply the density theorem in the orientable double cover,
where both volumes double.

\begin{lem}\label{lem:inversion}
For a measurable plane set $E$ of finite positive area and $c\in\CC$,
\[
          \int_{\CC\setminus E}|z-c|^{-4}\,dA(z)\ge
          \frac{\pi^2}{\area(E)}.
\]
\end{lem}
\begin{proof}
Replace $E$ by the disk about $c$ of the same area. The integral
can only decrease, by comparing the two set differences with the
value of the integrand on the circle. Radial integration gives the
formula.
\end{proof}

\begin{prop}\label{prop:area}
Set $p=\pi/b$, $S=2p$ and $m=\sqrt S$. If $n\ge4$, or if $n=3$ and
no peripheral subgroup together with one extra element generates
$\Gamma$, then
\[
           s_i\ge S,\qquad w_{ij}\ge m.
\]
Moreover $w_{ij}\ge p$ whenever the pair is not generating.
\end{prop}
\begin{proof}
For the infinite-index free products of Lemma~\ref{lem:group}, the
limit set has spherical measure zero, by geometric finiteness and
infinite covolume \cite{BJ}, applied to the orientation-preserving subgroup, which has the same limit set. On the ordinary set take a measurable
fundamental domain $D_0$. Proper discontinuity and absence of torsion
give disjoint translates covering a conull set. For example, select
one sheet on each of countably many evenly covered Borel pieces of
the quotient. Up to null sets a point is thus labeled by the unique
group element taking $D_0$ to its translate containing the point.

First take two lifts of the same cusp, $H=\{t\ge1\}$ and $gH$,
and write $P=\operatorname{Stab}(H)$. In $P*\langle g\rangle$ let
$U,V$ be the sets labeled by words beginning with a positive,
respectively negative, power of $g$. The $P$-translates of $U\cup V$
are pairwise disjoint and $g(\CC\setminus V)=U$ up to null sets.
The first assertion follows by prefixing a nontrivial $P$-syllable,
and the second by deleting one initial $g$ from a word beginning
with a positive power. Write $u=\area(U)$ and $v=\area(V)$.
Then $u+v\le b$, and both areas are positive since $D_0$ has positive measure. For $w=w(H,gH)$ the absolute planar Jacobian of
$g$ is $w^{-2}|z-g^{-1}\infty|^{-4}$, also when $g$ reverses
orientation. This follows by factoring its boundary action into a
translation, inversion, similarity and possibly conjugation.
Lemma~\ref{lem:inversion} gives $uv\ge\pi^2/w^2$, hence $bw\ge2\pi$.
This is a direct area argument for the free bicuspid estimate
of Agol \cite[Lemma~3.2]{Ag}, allowing Klein bottle sections.
Here and in the next comparison we use the numbering of the
published version of \cite{Ag}.

For two lifts of different cusps with a free product $P*Q$, place
their centers at $\infty,0$ with $H=\{t\ge1\}$. Use the set $E$ of
words beginning in $Q$. Its $P$-translates are disjoint, while the
$Q$-translates of its complement are disjoint, the complement
including the identity word. Thus $0<\area(E)\le b$. Under inversion
$z\mapsto1/z$ the second horoball becomes $\{t\ge w\}$ and the
conjugated $Q$ has planar covolume $bw^2$, where $w$ is the weight
of these two lifts. Consequently
\[
 bw^2\ge\int_{\CC\setminus E}|z|^{-4}\,dA(z)\ge\pi^2/b .
\]
This proves the improved pair bound.

Finally, at $H$ the orbit under $P$ of the center of any lift of
cusp $j$ of diameter $1/w$ is separated by at least $\sqrt{s_j}/w$.
Indeed for two finite horoballs of diameters $D,D'$ and centers on
the ideal plane at $z,z'$ their weight is $|z-z'|^2/(DD')$.
The orbit has one point per area $b$. The planar packing theorem
\cite{Fej} gives $b\ge b s_j/w^2$, so $w^2\ge s_j$ even
without a hypothesis on generation. Interchanging the labels gives
$w^2\ge s_i$ as well. Under the hypothesis on self-pairs we have
already proved $s_j\ge S$.
\end{proof}

\begin{cor}\label{cor:prelim}
For $n\ge5$, $\vol N\ge(\pi/\sqrt3)\, n\vthree$.
\end{cor}
\begin{proof}
For $n\ge5$, Lemma~\ref{lem:group} excludes generating pairs. By
Proposition~\ref{prop:area}, $a_i=p$ for all $i$ satisfies
\eqref{eq:packing}. Apply \eqref{eq:density}.
\end{proof}

For comparison, a weaker simultaneous packing in the orientable
case follows from the single-cusp estimate of Agol
\cite[Lemma~3.3]{Ag}. For $n\ge4$ the boundary rank is at least
four. Each cusp expanded on its own thus has maximal volume at
least $\pi$, so $s_i\ge 2\pi/b$ for every $i$. These individual
maximal neighborhoods may overlap. The planar separation estimate
$w_{ij}^2\ge\max(s_i,s_j)$ just proved allows us to take
$a_i=\sqrt{2\pi/b}$ simultaneously in \eqref{eq:packing}.
Consequently \eqref{eq:density} gives
\[
            \vol N\ge \vthree\sqrt{\pi/\sqrt3}\,n .
\]
The larger coefficient in Corollary~\ref{cor:prelim} uses the
two distinct peripheral groups together.

\section{Integrating over a cusp region}\label{sec:vol}
Consider any packing with area parameters $x_i$ (areas $bx_i$). Set $V_i$ equal
to the volume, modulo a lift stabilizer, of the region closest to
that horoball, using signed distances. These volumes sum to $\vol N$.
Indeed the family is locally finite, since each lifted horoball
meeting a compact ball contains a unit ball in the ball enlarged
by two. The bisectors have measure zero.

\begin{lem}\label{lem:volume}
Place the chosen lift at height one at infinity. For each finite
horoball write $a$ for its Euclidean diameter. For $W>1$ let
$G_W(a)=(\pi/b)(Wa-1-\log(Wa))$ when $a>1/W$ and zero otherwise.
Then
\[
               2V_i/b\ \ge\ W x_i-\sum_{a>1/W}G_W(a)
\]
with one term per orbit under the stabilizer of infinity.
\end{lem}
\begin{proof}
A ball based at $z_0$ of diameter $a$ cuts out the constraint
$t^2\ge a-|z-z_0|^2$ for the region of infinity. Let $f(z)$
be the supremum of the positive parts of the right hand sides.
Integrating $t^{-3}$ on a vertical ray gives
$2V_i=\int f^{-1}\,dA$ on a fundamental region of area $b x_i$.
Bound $1/f$ below by $W$ minus the sum of the positive losses
$W-1/(a-|z-z_0|^2)$ on the disks where $a-|z-z_0|^2>1/W$.
Unfolding one orbit, its loss is at most
\[
 2\pi\int_0^{\sqrt{a-1/W}}(W-1/(a-r^2))r\,dr=bG_W(a).
\]
Summing can only overcount the loss in overlapping disks.
\end{proof}

\section{Two planar estimates for many cusps}\label{sec:many}
Until the end of Section~\ref{sec:local}, suppose that $n\ge3$
and neither generation alternative of Lemma~\ref{lem:alt} holds.
This is automatic for $n\ge5$, or if no two boundary components
surject on mod-two homology. Thus the following argument proves
the slightly stronger assertion used in Corollary~\ref{cor:small}.

We improve Corollary~\ref{cor:prelim} in two stages.
Pairs of distinct peripheral labels give free products of infinite index
by Lemma~\ref{lem:group}. The first estimate exploits
the shape of a fundamental domain at infinity. The second accounts
for different diameters of the horoballs seen from one cusp.

\subsection{A polygonal estimate at infinity}
\begin{lem}\label{lem:polygon}
If $D$ is a bounded convex polygon with at most six sides and $0$
in its interior, then
\[
  \area(D)\int_{\CC\setminus D}|z|^{-4}\,dA(z)
              \ \ge\ \sqrt3\,\pi+\frac92 .
\]
\end{lem}
\begin{proof}
We use a polygonal moment argument in the spirit of Fejes T\'oth
\cite{Fej}. Divide the plane into sectors subtended at $0$ by the
sides. For one side at distance $h$ from $0$, let the angular
interval relative to its outward normal be $[\alpha,\beta]$ in
$(-\pi/2,\pi/2)$. Put $w=\beta-\alpha$ and $v=\cos(\alpha+\beta)$.
Integrating in polar coordinates, the sector contributes
\[
   A=\frac{h^2\sin w}{\cos w+v},\qquad
   I=\frac{w+v\sin w}{4h^2}
\]
to the area and the integral, respectively. The product decreases
as $v$ increases, since $\sin w\cos w-w<0$. Thus
\[
             \sqrt{AI}\ge f(w),\qquad
             f(w)=\tfrac12\sqrt{\tan(w/2)(w+\sin w)} .
\]
Here $f$ is convex for $0\le w<\pi$ with $f(0)=0$. To check the
derivative, write $x=w/2$, $u=\tan x$, $g(x)=xu+\sin^2x$.
Then $f(2x)=\sqrt{g(x)/2}$ and
\[
  2gg''-(g')^2=
  \frac{\bigl(x(1+u^2)^2+u^3-u\bigr)
  \bigl(3u^4x+3u^3+2u^2x+u-x\bigr)}{(1+u^2)^2}>0.
\]
Use $x\ge u/(1+u^2)$ in the first factor and $u\ge x$ in the
second. By Cauchy--Schwarz and Jensen's inequality, adding zero
angles to make six if needed, the product for the polygon is at
least $(6f(\pi/3))^2=\sqrt3\,\pi+9/2$.
\end{proof}

\begin{prop}\label{prop:sharpweight}
For any two lifts of distinct cusps with stabilizers generating
their natural free product of infinite index, the weight satisfies
\[
                    w\ge c_0=\sqrt{6+4\pi/\sqrt3}.
\]
In particular this applies to all distinct labels under the standing hypotheses.
\end{prop}
\begin{proof}
Use the coordinates and the set $E$ in the two-factor argument of
Proposition~\ref{prop:area}. Let $D$ be the Euclidean Voronoi cell
of $0$ in its orbit under the first peripheral group $P$. Its
area is $b$, and it has at most six sides. Indeed, the cells are
congruent by transitivity, and their mean number of sides is at
most six on a large translation quotient.

The projection of $E$ to $\CC/P$ is injective up to null sets.
For each orbit its representative in $D$ is closest to $0$, since
$|z|\le |z-g^{-1}0|=|gz|$ for $z\in D$ and $g\in P$.
Consequently $\area(E\cap B_R)\le\area(D\cap B_R)$ for all disks
$B_R$ centered at $0$. Integrating the complementary inequalities
against $4R^{-5}\,dR$ and using Lemma~\ref{lem:polygon} gives
\[
 bw^2\ge\int_{\CC\setminus E}|z|^{-4}\,dA(z)
       \ge\int_{\CC\setminus D}|z|^{-4}\,dA(z)
       \ge\frac{\sqrt3\,\pi+9/2}{b}.
\]
The claim follows since $b^2=3/4$.
\end{proof}

\subsection{A weighted planar packing inequality}
The next lemma is purely Euclidean and also applies in the exceptional
cases of three and four cusps.
\begin{lem}\label{lem:power}
Let a locally finite planar set be periodic under a lattice.
Give each point $x$ a periodic parameter $a_x\in[0.45,1]$.
If $|x-y|^2\ge a_xa_y$ for distinct points, then on a period
parallelogram of area $A$ one has
\begin{equation}\label{eq:power}
 b\sum_x H(a_x)\le A,\qquad
 H(a)=\frac{a^2+2a-1}{2}=2a-1+\frac{(1-a)^2}{2}.
\end{equation}
The sum counts one representative of each orbit. The same assertion
holds for a flat Klein bottle by passage to its translation cover.
\end{lem}
\begin{proof}
Take the power diagram \cite{Aur} minimizing $|z-x|^2-F(a_x)$,
where $F(a)=a-\sqrt a$. The cell of a point of parameter $a$
contains the disk of radius $R(a)=\sqrt a-1/2$ about it. Indeed
for another point of parameter $v$ at distance $\rho\ge\sqrt{av}$,
the distance to the power bisector, measured toward the other point,
is
\[
                  \frac{\rho^2+F(a)-F(v)}{2\rho}.
\]
It is nondecreasing in $\rho$ since $F(a)-F(v)\le av$. To check
this, use $F(a)-F(v)\le1/4$ if $a\ge5/9$. Otherwise use
$F(a)-F(v)\le F(5/9)+1/4<0.07<av$.
At the minimum put $u=\sqrt a$ and $z=\sqrt v$. Then
\[
 av+F(a)-F(v)-2\sqrt{av}\,R(a)
       =(1-z)(1-u)((1+u)z-u)\ge0 .
\]
Here $z>1/2\ge u/(1+u)$. The cells are bounded by comparison
with translates of their centers.

A cell with $k$ sides thus has area at least
$k\tan(\pi/k)R(a)^2$. We claim
\begin{equation}\label{eq:polygoncost}
       k\tan(\pi/k)R(a)^2\ge bH(a)+0.024(6-k).
\end{equation}
For $k=6$ use $4R(a)^2=2a-1+2(1-\sqrt a)^2\ge H(a)$.
For $k\ge7$ use convexity of $s\tan(\pi/s)$, $R(a)^2\le1/4$
and $7\tan(\pi/7)>3.37>6\tan(\pi/6)-4(0.024)$.
For $k=3,4,5$ take $C=5.19,4,3.63$, respectively, as lower
bounds on $k\tan(\pi/k)$. Since $H(a)>0$ on the indicated range,
the difference of the two sides is bounded below by
\[
 J(a)=C(\sqrt a-1/2)^2-0.866026\,H(a)-0.024(6-k).
\]
Here $J''=C/(4a^{3/2})-0.866026>0$. The tangent lines at
$0.5,0.575,0.718$, respectively, exceed $0.031,0.010,0.0018$,
respectively, at both endpoints. This proves \eqref{eq:polygoncost}.
On a sufficiently large translation quotient the average number of
sides is at most six by Euler's formula. Sum and divide by the
covering degree.
\end{proof}

\section{A lower bound for each Voronoi region}\label{sec:local}
We prove Theorem~\ref{thm:general} whenever the two generation
alternatives in Lemma~\ref{lem:alt} are both absent. Fix a lift
at infinity of cusp $i$, at height one in the area-$b$ decoration.
Put
\[
             c=3.64076<c_0,\qquad W=5.2,\qquad m=c/W .
\]
Keep the finite horoballs of weight $w<W$ from this lift.
None has label $i$, since $W<S$. Multiply horizontal lengths
by $\sqrt c$ and attach the parameter $a=c/w$ to each retained
center. Thus $m<a\le1$, and a fundamental region has area $bc$.
The squared distance of two points of parameters $a,a'$ equals
$aa'$ times their mutual weight divided by $c$. Hence
\begin{equation}\label{eq:scaled}
 |x-x'|^2\ge aa',\qquad |x-x'|^2\ge (S/c)aa'
                          \quad\text{for equal cusp labels}.
\end{equation}

\subsection{Four orbits}
Order the parameters by orbit as $a_1\ge\cdots\ge a_s$.
Orbits of the same cusp label are counted separately. Define
\[
       G(a)=p(a/m-1-\log(a/m)),\qquad m\le a\le1 .
\]
Lemmas~\ref{lem:power} and \ref{lem:volume} give
\begin{equation}\label{eq:both}
    \sum_\nu H(a_\nu)\le c,\qquad
    V_i\ge\frac b2\left(W-\sum_\nu G(a_\nu)\right).
\end{equation}
\begin{lem}\label{lem:fourpoints}
If $V_i\le1.907$, then $s=4$ and
\[
       0\le y=3-a_1-a_2-a_3<0.05,\qquad
       a_4> t=0.764+2.024y .
\]
If $V_i\le1.9099$, there are exactly three orbits of weight
less than $c/0.9081$.
\end{lem}
\begin{proof}
Both $G$ and $G\circ H^{-1}$ are increasing and convex on their
respective domains. For the latter the second derivative has sign
that of $H'(a)-a(a/m-1)H''(a)>0$ since $m>0.70$.
A decreasing comparison list dominating every initial sum of
the parameters therefore gives an upper bound on the loss. The
same holds in the $H$ variables. Indeed, the sum of $(a_\nu-z)_+$
is the largest partial sum of $a_\nu-z$, including the empty sum.
Integrate against $G''(z)\,dz$ using $G(m)=G'(m)=0$.
The same argument works in the other variable and also proves
that domination in the original variables implies domination in
the $H$ variables for lists of equal length, retaining the affine
part of $H$.

For $s\ne4$ compare with $(1,1,1)$, padding by $m$ if necessary.
For $s\ge5$ use
\[
 \sum(a_\nu-m)\le c/2+5(1/2-m)<3(1-m),
\]
by $H(a)\ge2a-1$. For $s=4$, if $y\ge0.05$, the first three
entries are dominated by $(1,1,0.95)$, also after applying $H$.
Since $2+H(0.95)+H(0.8653)>c$, the list $(1,1,0.95,0.8653)$
dominates all four partial sums in the $H$ variables. For
$y<0.05$ and $a_4\le t$, compare in the original variables with
$(1,1,1-y,t)$. Its loss is convex in $y$, so it suffices to use
its two endpoint lists, increasing $0.8652$ to $0.8653$ at the
right endpoint.

Finally put $u=0.9081$. Since $2+2H(u)>c$, if $s=4$ and either
$a_3\le u$ or $a_4\ge u$, the first three $H$ values sum to at
most $2+H(u)$. Thus $(1,1,u,u)$ dominates in these variables.
The following lower bounds prove both assertions.
\[
\begin{array}{c|c}
 \text{parameters}&(b/2)(W-\sum G)\\ \hline
 1,1,1 &>1.91328\\
 1,1,0.95,0.8653 &>1.90703\\
 1,1,1,0.764 &>1.90712\\
 1,1,0.9081,0.9081 &>1.90999
\end{array}\qedhere
\]
\end{proof}

\subsection{A covering radius}
Suppose $V_i\le1.907$. Divide horizontal lengths in the last
scale by $\sqrt{1-y}$. Call the first three orbits ordinary
and the last distinguished. Write $r=\sqrt t$. The area per
fundamental region is
\begin{equation}\label{eq:budget}
                    \frac{bc}{1-y}<\frac{3.153}{1-y}.
\end{equation}
Ordinary points are separated by at least one, since the product
of two different ordinary parameters is at least $1-y$, and
points in one ordinary orbit have separation at least
$\sqrt{(S/c)(1-y)}>1.375$ by \eqref{eq:scaled}. An ordinary and
a distinguished point are separated by at least $r$. Two
distinguished points are separated by at least $\sqrt{S/c}\,t>1.41t$.

\begin{lem}\label{lem:empty}
Every point is at distance less than $0.69$ from one of the
four orbits in this last scale.
\end{lem}
\begin{proof}
Otherwise return to the scale of area $bc$ and insert the full
orbit of such a point with parameter $v=0.69^2(1-y)>0.45$.
Its distance to each old point is at least $\sqrt v$.
Each nontrivial translation has length at least
$\sqrt{S/c}(1-y)>1.34$ by applying it to a point in the first
orbit. A glide reflection moves each point by at least half the
length of its square, hence by more than $0.67>v$. The inserted
orbit therefore satisfies the separation hypothesis internally,
even for a Klein bottle. Lemma~\ref{lem:power} now gives
\[
 c\ge3-2y+H(t)+H(v)>c ,
\]
since the middle expression increases in $y$ and exceeds $3.645$
at zero. This contradiction proves the lemma.
\end{proof}

\subsection{Angles in the Delaunay triangulation}
Use a Euclidean Delaunay triangulation of the four orbits,
subdividing cyclic polygons if necessary \cite{Aur}. The
subdivision can be chosen equivariantly since any stabilizer of
a bounded polygon fixes its centroid and is trivial. Each triangle
has circumradius at most $0.69$. By Euler's formula on a translation
cover there are eight triangles per fundamental domain, counting
incidences with multiplicity. The total angle at each orbit is $2\pi$.

Set
\[
 h=\tfrac12\sqrt{t-1/4},\quad
 \theta_0=\arccos(1-1/(2t)),\quad g=\sqrt3/4,\quad
 B=\begin{cases}0.165& y\le0.03,\\0.195& y>0.03.\end{cases}
\]
Thus $h$ and $\theta_0$ are the area and apex angle of the
triangle with sides $r,r,1$. We have
$0.764\le t<0.8652$, $1.135<\theta_0<1.218$ and $h/r<0.422$.

\begin{lem}\label{lem:triangles}
For a triangle of area $A$, let $\theta$ be the sum of its
angles at distinguished vertices. Then
\[
 A\ge g\quad(\theta=0),\qquad
 A\ge h+B(\theta_0-\theta)_+\quad(\theta>0).
\]
If $\theta\ge\pi/2$ or there are at least two distinguished vertices, then
\[
          A\ge\min\{(t/2)\sin(1.82),\ 0.705\,t^{3/2}\sin(0.91)\}
             >h+0.011 .
\]
\end{lem}
\begin{proof}
Every angle is at least $\arcsin(r/1.38)$, so every angle is
at most $\pi-2\arcsin(r/1.38)<1.78$. When $\theta=0$, apply
the area formula to the two sides at the largest angle. For
$\theta_0\le\theta\le1.82$ use $A\ge(t/2)\sin\theta$.
With one distinguished vertex use its two incident sides, and
with two use the angle $\pi-\theta$ at the remaining vertex.
The lower bound at $\theta_0$ is $h$. With two distinguished
vertices $\theta\ge\pi-1.78$, so on the range of the second
assertion $\sin\theta\ge\sin(1.82)$ when $\theta\le1.82$.
For $\theta>1.82$ at least two vertices are distinguished. One
of their angles is at least $0.91$, also when all three are
distinguished. Its incident sides are at least $1.41t$ and $r$.
This gives the other lower bound. Both expressions in the minimum
exceed $h+0.011$ by differentiation in $t$ and evaluation at $0.764$.

If $0<\theta<\theta_0$, there is just one distinguished vertex.
Its opposite side is at least one, whence $\theta\ge
\arcsin(1/1.38)>0.810$. Let $P$ be the product of the lengths
of the adjacent sides. Their squared lengths sum to at most
$t+P^2/t$ since each is at least $r$. The cosine rule gives
\[
   1\le t+P^2/t-2P\cos\theta,\qquad
   P\ge t\cos\theta+r\sqrt{1-t\sin^2\theta}.
\]
The other root is negative. Multiplying by $\sin\theta/2$ gives
$A\ge(r/2)\sin U$, where $U=\theta+\arcsin(r\sin\theta)$.
At $\theta_0$, $U_0=\pi/2+\theta_0/2$ and
$(r/2)\sin U_0=h$.

When $U\ge\pi/2$, concavity gives
$\sin U-\sin U_0\ge0.27(U_0-U)$ since
$(1-\cos x)/x>0.27$ for $1.135/2\le x\le1.218/2$.
Since $U''=r(t-1)\sin\theta/(1-t\sin^2\theta)^{3/2}<0$,
$U'$ decreases up to $\theta_0$, where it equals $2t$.
Hence $A-h\ge0.27t^{3/2}(\theta_0-\theta)$ and
$0.27t^{3/2}>B$ in each range. When $U<\pi/2$, use the following
bounds obtained from $\theta\ge\arcsin(1/1.38)$.
\[
\begin{array}{c|ccccc}
 &r>&h/r<&\theta_0<& U>&
 r(\tfrac12\sin U-h/r)/(\theta_0-\theta)>\\ \hline
 y\le0.03 &0.874&0.4175&1.218&1.496&0.17\\
 y>0.03 &0.908&0.4217&1.167&1.528&0.196
\end{array}
\]
For the last column use the preceding four columns and
$\theta>0.810$. This proves the first assertion in all cases.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:general} and~\ref{thm:odd}]
Let $l$ count the triangles with at least one distinguished
vertex per fundamental domain. If $l\le5$ we claim that the
total area is at least
\begin{equation}\label{eq:fivecost}
                         3g+5h+0.062 .
\end{equation}
For $l\le3$ use $2(g-h)>0.062$. If $l=4$, some $\theta\ge\pi/2$.
For this triangle $g+A-2h>0.062$ by the second estimate in
Lemma~\ref{lem:triangles}. Indeed the two resulting functions
$g+(t/2)\sin(1.82)-2h$ and
$g+0.705t^{3/2}\sin(0.91)-2h$ are respectively decreasing and
increasing and exceed $0.067$ and $0.085$ at their minima.

Suppose $l=5$. If some triangle has three distinguished vertices,
its angle sum is $\pi$ and its area is at least
$(1.41t)^2g>h+0.062$, using its largest angle. If an edge joins
two distinguished points and no triangle has three, the incident
triangles are distinct modulo the cusp group. Indeed each contains
only one such edge and an identification would fix its midpoint.
The opposite angles sum to at most $\pi$ by the Delaunay condition.
The two distinguished angle sums therefore add to at least $\pi$.
By Lemma~\ref{lem:triangles} the remaining three triangles
contribute excess at least $B(3\theta_0-\pi)$ above $3h$.
The total excess is greater than
$0.022+0.165(3\cdot1.135-\pi)>0.062$.

If an edge joins points in the same ordinary orbit its length
$L$ is at least $1.375$. In one incident triangle the angle
opposite this edge is at most $\pi/2$. Its sine is at least
$1.375/1.38>0.996$. If the triangle is ordinary throughout its
area is at least $0.996/2>g+0.062$. Otherwise the adjacent
lengths $x,x'$ at the opposite vertex satisfy $x,x'\ge r$ and
$x^2+(x')^2\ge L^2$. Thus $(xx')^2\ge t(L^2-t)$, giving
\[
 A\ge0.498\sqrt{t(1.375^2-t)}>h+0.062 .
\]
The last inequality follows by bounding the square root at
$t=0.764$ and $h$ at $0.8652$. Only one incident triangle is
used, even if both project to the same face.

In the remaining case every triangle uses three distinct orbits.
Let $p_{ij}$ count triangles with a distinguished vertex and
ordinary orbits $i,j$. Each of the other three triangles contains
all three ordinary orbits. Thus $p_{ij}+3$ is even by counting
edge incidences of type $ij$. The three odd counts sum to five,
so they are $3,1,1$. The ordinary orbit absent from the pair
counted three times has degree five. No triangle is counted twice at this orbit. If $\beta$ is an angle there,
the excess of its triangle over $g$ or $h$ is at least
$0.065(\beta-\pi/3)$. For $\beta\le\pi/3$ this follows already
from Lemma~\ref{lem:triangles}. Otherwise apply concavity of
sine on $[\pi/3,1.78]$ to the respective area bounds
$(\sin\beta)/2$ and $r(\sin\beta)/2$, using $h/r<0.422$ and
$r>0.874$. Summing gives excess at least $0.065\pi/3>0.062$.
This proves \eqref{eq:fivecost}.

If $l\ge6$, put $q(t)=1.135+0.73(0.8652-t)$. Then
$\theta_0\ge q(t)$ since $-\theta_0'=1/(t\sqrt{4t-1})>0.73$.
Sum Lemma~\ref{lem:triangles} over the section. Since
$h+Bq(t)>g$, its area is at least
\[
       (8-l)g+lh+B(l\theta_0-2\pi)
           \ge 2g+6h+B(6q(t)-2\pi).
\]
Both lower bounds contradict \eqref{eq:budget}. After subtracting
$3.153/(1-y)$ the differences are concave on each interval of
constant $B$. The following strict lower bounds at the endpoints
use the value of $B$ on the indicated interval.
\[
\begin{array}{c|cc}
 &\text{left endpoint}&\text{right endpoint}\\ \hline
 \eqref{eq:fivecost},\ [0,0.05]&0.00038&0.00295\\
 l\ge6,\ [0,0.03]&0.0238&0.0059\\
 l\ge6,\ [0.03,0.05]&0.0270&0.0028
\end{array}
\]
This proves $V_i>1.907$. Finally form the finite multigraph on
the cusps with an edge per orbit of unordered pairs of lifts of
weight less than $c/0.9081$. There are no loops since this cutoff
is less than $S$. If $n$ is odd some degree differs from three,
and Lemma~\ref{lem:fourpoints} gives $V_i>1.9099$ there.
\end{proof}

\begin{remark}[Checking the inequalities]\label{num}
Terminating decimals in inequalities are exact rationals.
For the logarithms above and below one may use
$z=(x-1)/(x+1)$ for $x\ge1$ and
\[
 0\le\log x-2\sum_{j=0}^{15}\frac{z^{2j+1}}{2j+1}
 \le\frac{2z^{33}}{33(1-z^2)}.
\]
The alternating arctangent series in Machin's formula give
$3.141592653589793<\pi<3.141592653589794$. The Maclaurin
polynomials for sine and cosine through degree 20 have error at most
$2^{21}/21!$ on $[-2,2]$. Square roots may be bounded by squaring,
and inverse trigonometric estimates checked by monotonicity.
All endpoint comparisons in this section follow from these bounds.
The table in Lemma~\ref{lem:fourpoints} also permits a slightly
stronger numerical conclusion. Its first three rows force the same
four-orbit configuration for $V_i\le1.90703$, and the first and
last rows give the same degree condition for $V_i\le1.90999$.
The geometric exclusion uses only these bounds on
$y$ and $a_4$. Thus for $n\ge5$ we obtain
\[
        \vol N>1.90703\,n+0.00296\,{\bf 1}_{\{n\ \mathrm{odd}\}} .
\]
In particular, if $c_5=\inf_{n\ge5}\mu_n/n$, then
\[
           1.90703\le c_5\le \mu_5/5\le 2\vthree .
\]
The last inequality uses the example of \cite{MPR}. We do not
claim sharpness of the lower bound. The condition $n\ge5$
includes the individual small values of $n$, so $c_5$ need
not coincide with an asymptotic coefficient.
\end{remark}

\section{A stronger bound from three peripheral subgroups}\label{sec:forest}

Write $b=\sqrt3/2$, $p=\pi/b$, and put
\[
                         K=3\pi/4 .
\]
The gain over the two-subgroup estimate depends on how the cusp
sections contribute to first homology. For a set $I$ of cusp labels
of $N$ let $r(I)$ be the rank over $\QQ$ of
\[
      \bigoplus_{i\in I} H_1(B_i;\QQ)\longrightarrow H_1(N;\QQ).
\]

\begin{thm}\label{thm:triplevol}
Suppose $N$ is orientable with $n\ge7$ cusps. If $r(I)=6$ for all
triples and $r(J)\ge7$ for all sets of four labels, then
\[
                            \vol N>K n .
\]
More generally, let $m$ count the labels $i$ for which the two
rank conditions hold for every triple and every set of four
containing $i$. Then $\vol N>Km+1.907(n-m)$.
\end{thm}

For a link exterior in $S^3$, $r(I)$ equals $|I|$ plus the
rational rank of the matrix of linking numbers between the components
in $I$ and those outside $I$. Indeed, the meridians in $I$ are
independent, and projecting away their coordinates leaves the
indicated entries of the preferred longitudes. Thus it suffices that
every such matrix for three or four rows have rank at least three.

\subsection{Free products detected by cusp homology}

\begin{lem}\label{lem:triplefree}
Suppose $N$ is orientable and $n\ge7$. Let $I$ be a triple with
$r(I)=6$ and suppose $r(I\cup\{\ell\})\ge7$ for every $\ell\notin I$.
For any choice of one lift of each cusp in $I$, the stabilizers
generate their natural free product, of infinite index.
\end{lem}
\begin{proof}
Let $D$ be the abstract free product and $H$ its image.
Since $b_1(H;\QQ)\le6$, the cover of $N$ associated to $H$
cannot be finite-sheeted. Such a cover would have at least $n$
cusps and hence first Betti number at least $n$. As in the proof
of Lemma~\ref{lem:group}, $H$ is geometrically finite with a
compact aspherical core $C$. Its boundary contains the three
prescribed tori $A$, mapping by degree one onto the three chosen
sections. The rest of the boundary, denoted by $B$, includes a
component of negative Euler characteristic. Every torus in $B$ is
a section of a rank-two cusp, since the other components are formed
from punctured surfaces of negative Euler characteristic by attaching
annuli.

In this paragraph take homology over $\QQ$. The inclusion
$i_A:H_1(A)\to H_1(C)$ is surjective by generation and injective by
$r(I)=6$. The rank of the full boundary image equals half the
dimension of boundary homology, by duality. Consequently
$\dim H_1(B)=6$. In particular the sum of the genera in $B$ is
three. The kernel of $H_1(\partial C)\to H_1(C)$ is the graph of
$-\phi$, where $\phi=i_A^{-1}i_B:H_1(B)\to H_1(A)$. This kernel is
isotropic for the boundary intersection pairing, since it is the
image of the relative boundary map, dual to restriction in
cohomology. Thus
\[
             \langle\phi x,\phi y\rangle_A=-\langle x,y\rangle_B.
\]
In particular $\phi$ is injective.

If $B$ is disconnected it consists of a genus-two surface and a
torus $T$. The torus covers a cusp section $B_\ell$ of $N$ by
some positive degree $d$, with the boundary orientations on both
sections. If $\ell\notin I$, its full rational homology image in
$N$ is in the span of the three prescribed sections, contrary to
$r(I\cup\{\ell\})\ge7$. If $\ell\in I$, injectivity of $H_1(A)\to H_1(N)$
identifies $\phi|_{H_1(T)}$ with the map of the covering to the
corresponding summand of $H_1(A)$. It multiplies the intersection
pairing by $d>0$, contradicting the displayed identity.

Hence $B$ is connected of genus three, so $\chi(C)=-2$.
The map $H_1(D;\FF)\to H_1(H;\FF)$ is an isomorphism: its source
has dimension six and its target has dimension at least six by
the rational rank, and the map is surjective. Therefore
$b_2(C;\FF)=3$. The three prescribed boundary tori have independent
classes since $B$ is nonempty. Thus $H_2(D;\FF)\to H_2(H;\FF)$
is onto. The mod-two argument of Lemma~\ref{lem:group} now gives
injectivity of $D\to H$.
\end{proof}

\subsection{An inequality for a forest of cusp lifts}

The following estimate uses no orientability hypothesis. Decorate
the cusps by sections of area $b$ and denote the weights of specific
pairs of lifts by $w(H_i,H_j)$.

\begin{lem}\label{lem:forest}
Let $H_1,\ldots,H_r$ be horoballs whose stabilizers generate
their natural free product of infinite index, with $r\ge2$.
If $T$ is any forest on these vertices, then for $t_i\ge0$
\[
       2p\sum_{ij\in E(T)}\frac{t_i t_j}{w(H_i,H_j)}
                      \le \sum_{i=1}^r t_i^2 .
\]
In particular, for a star with center $H_1$ and all other vertices
as leaves,
\[
                      \sum_{j=2}^r\frac{p^2}{w(H_1,H_j)^2}\le1 .
\]
\end{lem}
\begin{proof}
On the sphere at infinity let $f_i\,dA$ be the pullback of Euclidean
area in coordinates taking $H_i$ to the horoball at infinity of
height one. Here $dA$ is a fixed common area measure in a complex
coordinate. In these coordinates the stabilizer of $H_i$ has
covolume $b$. As in the two-factor argument, label a conull set
by translates of a measurable fundamental set for the free product.
Let $E_i$ consist of the points whose reduced label starts in
the $i$th factor. The translates of $E_i^c$ by that factor are
disjoint, so $\int_{E_i^c} f_i\,dA\le b$.

At each point root each tree at its initial label if present,
and at an arbitrary vertex otherwise. Orient its edges toward the
root. The source of each oriented edge $ij$ lies outside the initial
label, and no vertex is a source twice. Hence
\[
 \sum_{ij\in E(T)}\min(t_i^2 f_i,t_j^2 f_j)
           \le \sum_i {\bf 1}_{E_i^c}t_i^2 f_i .
\]
For a pair of weight $w$, take the two centers to $\infty,0$ with
the first horoball at height one. The measures have densities
$1$ and $w^{-2}|z|^{-4}$ relative to planar area. The integral
of the minimum of their weighted densities is $2\pi t_i t_j/w$,
by splitting at $|z|^2=t_j/(wt_i)$ when both weights are positive.
This proves the first inequality. In the star use $t_1=1$ and
$t_j=p/w(H_1,H_j)$.
\end{proof}

\subsection{Two orbits of the same label}

Throughout this subsection $n\ge5$. At the chosen lift of cusp
$i$ at infinity, the centers of lifts with label $j\ne i$ form
several orbits of the stabilizer $P$. The following separation
of their weights uses both the planar shape restriction coming
from $P*Q$ and the lower bound on self-weights at $j$.

\begin{lem}\label{lem:twoorbitsame}
Let $u,w$ be the weights of two distinct $j$-orbits at $i$, and
put $R=0.695$. If $u\le1.063p$, then
\[
                         uw>2p/R^2 .
\]
In particular there is at most one $j$-orbit of weight at most
$1.063p$.
\end{lem}
\begin{proof}
Call the two orbits $A$ and $B$. Take the origin in $A$, and
let $D$ be the Voronoi polygon at the origin for $A$ alone.
We first show that the separation of $A$ exceeds $0.76$.
Otherwise take a nearest neighbor $g0$ at distance at most
$0.76$. The neighbor $g^{-1}0$ has the same distance and is
distinct, by torsion freeness and the free action of $P$.
The rays to these neighbors make an angle at least $\pi/3$.
In the two disjoint sectors of half-angle $\alpha=\pi/6$
about the rays, $D$ has radial function at most $d\sec\theta$,
where $d=0.38$ and $\theta$ denotes angle from the central ray.

Among regions of area $b$ with these radial restrictions, the
complementary integral of $|z|^{-4}$ is minimized by taking
the full allowed sectors and a common radius $\rho$ elsewhere,
with
\[
             \rho^2=\frac{b-2d^2\tan\alpha}{\pi-2\alpha}.
\]
Indeed $\rho>d\sec\alpha$ and the assertion follows by comparing
the two set differences with the integrand at radius $\rho$, as
in Lemma~\ref{lem:inversion}. The proof of
Proposition~\ref{prop:sharpweight} now gives
\[
 bu^2\ge\int_{\CC\setminus D}|z|^{-4}\,dA
 \ge\frac{\alpha+\sin\alpha\cos\alpha}{d^2}
              +\frac{\pi-2\alpha}{\rho^2}
 > b(1.063p)^2 ,
\]
a contradiction.

Assume $uw\le2p/R^2$. Two finite horoballs of label $j$
have mutual weight at least $2p$. Thus the distance from $A$
to $B$ is at least $R$ and the separation of $B$ is at least
\[
       \frac{\sqrt{2p}}{w}\ge\frac{R^2u}{\sqrt{2p}}
         \ge R^2\sqrt{p/2}>0.65 .
\]
We show that these three distance conditions cannot hold.

For a torus, let $h$ be the shortest nonzero translation
length, so $0.76<h\le1$. The lattice is a union of rows
with spacing $b/h$, with points $h$ apart along each row.
The squared distance to the nearest point is therefore at most
$(h^2+b^2/h^2)/4<R^2$, by convexity and the endpoint values.

For a Klein bottle use coordinates in which $P$ is generated
by $(x,y)\mapsto(x+h,-y)$ and $(x,y)\mapsto(x,y+Y)$ with
$hY=b$. Indeed one may use the standard Klein bottle relation
$\gamma\delta\gamma^{-1}=\delta^{-1}$ with the glide axis of $\gamma$ horizontal and
the translation $\delta$ vertical. Both $2h$ and $Y$ exceed $0.76$.
After interchanging the horizontal direction if necessary,
represent the two orbits by $(0,s)$ and $(x,t)$ with
$0\le x\le h/2$. The squared distance between the orbits is
at most $(h^2+Y^2)/4$, so $h<0.74$ by convexity on
$[0.74,b/0.76]$ and the endpoint values.

Write $\|\cdot\|$ for distance to $Y\ZZ$ and put
$G(v)=\sqrt{R^2-v^2}$ for $0\le v\le R$. The two cross distances
require
\[
        \|s-t\|\ge G(x),\qquad \|s+t\|\ge G(h-x).
\]
The arguments of $G$ lie in its domain. This is clear for
$h\le0.645$. For $0.645\le h\le0.74$ the first distance implies
\[
   x\ge x_0=\sqrt{R^2-b^2/(4h^2)},\qquad h-x_0<0.467 .
\]
Indeed $x_0'=b^2/(4h^3x_0)>1$ throughout this interval,
by checking its right endpoint.

Represent $s-t,s+t$ modulo $Y$ as $Y/2+e,Y/2+f$, respectively,
where $|e|,|f|\le Y/2$. Then
\[
   |e|\le Y/2-G(x),\quad |f|\le Y/2-G(h-x),\quad
   \sqrt{0.76^2-h^2}\le\|2s\|\le |e+f|.
\]
For $0.38\le h\le0.55$, we also have
$\sqrt{0.65^2-h^2}\le\|2t\|\le |f-e|$. Since
$|e+f|+|f-e|=2\max(|e|,|f|)$, this gives
\[
 \sqrt{0.76^2-h^2}+\sqrt{0.65^2-h^2}+2G(h)\le b/h.
\]
For $0.55\le h\le0.645$ the bound on $\|2s\|$ alone gives
\[
 \sqrt{0.76^2-h^2}+R+G(h)\le b/h ,
\]
using $G(x)+G(h-x)\ge G(0)+G(h)$ by concavity. Both
inequalities are impossible, since the left side minus the
right side is concave and exceeds $0.01$ at both endpoints
of its respective interval.

Finally, for $0.645\le h\le0.74$, concavity and symmetry give
$G(x)+G(h-x)\ge G(x_0)+G(h-x_0)>Y/2+G(0.467)$.
Consequently
\[
 \sqrt{0.76^2-0.74^2}+G(0.467)< Y/2\le b/(2\cdot0.645),
\]
which is false. This proves the weight bound. The last
assertion follows from $(1.063p)^2<2p/R^2$.
\end{proof}

\subsection{The volume at a cusp}

\begin{prop}\label{prop:tripleregion}
Allow either orientability and suppose $n\ge5$. Fix $i$ and
assume that every triple of lifts of three distinct cusp labels
including $i$ has stabilizers generating their natural free product
of infinite index. Then the equal-area Voronoi region of cusp $i$
has volume $V_i>3\pi/4$.
\end{prop}
\begin{proof}
Choose a nearest label $j\ne i$ and put
\[
    u=\min(w_{ij},\sqrt2\,p),\qquad
    z=u/p,\qquad v=\sqrt{z^2-1}.
\]
Here $w_{ij}$ is the minimum over the lifts. By the pair estimates
$1\le z\le\sqrt2$. For $k\ne i,j$ the star inequality gives
$w_{ik}\ge u/v$ (interpreted as infinity if $v=0$). Indeed we
can realize both minima with the same lift of $i$. If the
truncation defining $u$ is active, the claim follows just from
minimality of $w_{ij}$.

Place the chosen lift at infinity at height one. For a cutoff
$W\le 2p$ retain centers of weight $w<W$ as seen from this lift.
There are no self-pairs since $s_i\ge2p$. Give each retained
orbit the parameter $a=u/w$, so $1/2\le a\le1$. All labels
other than $j$ have $a\le v$. Write
\[
   f(x)=\begin{cases}x-1-\log x & x>1,\\0 & 0\le x\le1.\end{cases}
\]
Lemma~\ref{lem:volume} gives
\begin{equation}\label{eq:forestvolume}
          \frac{2V_i}{\pi}\ge\frac Wp-\sum f(aW/u).
\end{equation}
The two applications of Lemma~\ref{lem:power} that we need are
\begin{equation}\label{eq:forestcost}
 \sum_{\text{all}}(2a-1)\le 2L,\qquad
 \sum_{\text{label }j}(2a-1)\le L,\qquad L=\frac{p z^2}{2}.
\end{equation}
Indeed centers with parameters $a,a'$ have squared distance
at least $paa'/u^2$, and at least $2paa'/u^2$ for a common
label. Rescale lengths by $u/\sqrt p$ and $u/\sqrt{2p}$ in the
two cases. Both sums count one term per orbit.

First suppose $1\le z\le2/\sqrt3$ and take $W=2p$. Only label
$j$ can occur since $v\le z/2$. We will show
$\sum f(2a/z)<1/2$. Write $c=2a-1$. The function
$c\mapsto f((1+c)/z)$ is increasing in the weak sense,
convex and vanishes at zero. Thus a decreasing list of
nonnegative costs that dominates all initial sums gives an
upper bound on the loss, as in Lemma~\ref{lem:fourpoints}.

For $z\le1.063$ put $R=0.695$ and take the first orbit of label $j$ at weight
$u$. Every further orbit has $a=u/w<R^2L$ by
Lemma~\ref{lem:twoorbitsame}. Put $A=R^2L$. The three costs
\[
                    1,\qquad 2A-1,\qquad L-2A
\]
are nonnegative and decreasing, since $1.81<L<2.05$.
They dominate all initial sums by \eqref{eq:forestcost}.
Thus, with $R=0.695$ as above,
\[
 \sum f(2a/z)\le f(2/z)+f(pR^2z)
                    + f(1/z+p(1/2-R^2)z).
\]
The right side is convex in $z$ by composition.
Proposition~\ref{prop:sharpweight} gives $z\ge c_0/p>1.0035$.
At $1.0035$ and $1.063$ the right side is less than $0.4991$
and $0.4902$, respectively.

For $1.063\le z\le2/\sqrt3$ use the costs $1,1,L-2$, since
$2<L<3$. Then
\[
            \sum f(2a/z)\le 2f(2/z)+ f(pz/2-1/z).
\]
This bound is convex as well. For the last term put
$q=pz/2-1/z$. The function $q$ increases and $f(q)=0$ where
$q\le1$. Where $q>1$ we have $q<1.24$, $q'>2.5$ and $q''\ge-2$,
so $(f(q))''=(q'/q)^2+(1-1/q)q''>0$. Since $f'(1)=0$ the first
derivatives agree at the junction, proving convexity.
The endpoint values of the
sum on the right are less than $0.499$ and $0.389$.
These logarithmic comparisons follow, for example, from the
series given after the proof of Theorem~\ref{thm:general}.
This proves $2V_i/\pi>3/2$ throughout the first range.

Now let $2/\sqrt3\le z\le\sqrt2$ and set $W=\sqrt3\,p$.
The ratio $f(aW/u)/(2a-1)$ is nondecreasing for $a>1/2$
by convexity and vanishing at $a=1/2$. By \eqref{eq:forestcost},
\[
      \sum f(aW/u)
      \le L\left(f(\sqrt3/z)+\frac{f(\sqrt3\,v/z)}{2v-1}\right).
\]
We bound the right side by $0.127\,p/2$. 
Up to $z=\sqrt{3/2}$ the second term vanishes, and
$z^2 f(\sqrt3/z)$ decreases, since its derivative has
the sign of $s-1-2\log s$ for $s=\sqrt3/z\in(1,3/2]$.
Its maximum $(4/3)f(3/2)$ is less than $0.127$. Above
$\sqrt{3/2}$ use
$\log x\ge 2(x-1)/(x+1)$ for $x\ge1$ to bound the two terms
after multiplication by $z^2$ by
\[
 h(z)=\frac{z(\sqrt3-z)^2}{\sqrt3+z},
 \qquad
 k(z)=\frac{1+\sqrt2}{4}\,(\sqrt3-z/v)_+^2 .
\]
Here $y_+=\max(y,0)$. For the second bound a nonzero contribution
requires $v>1/\sqrt2$. Use $1+\sqrt3\,v/z\ge2$ and
$v^2/(2v-1)\le(1+\sqrt2)/2$ on $[1/\sqrt2,1]$.
The function $h$ decreases and $k$ increases. On the four
successive intervals with endpoints
$\sqrt{3/2},1.30,4/3,1.38,\sqrt2$, the sums of the
separate upper bounds at the two ends are less than
$0.124,0.110,0.117,0.116$, respectively, by squaring.
Thus
\[
        2V_i/\pi\ge \sqrt3-0.127p/2 > 3/2 .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:triplevol}]
For each of the $m$ specified labels, Lemma~\ref{lem:triplefree}
applies to every triple of labels through it. Use
Proposition~\ref{prop:tripleregion} at these labels and the
general local bound $V_i>1.907$ at the other labels, then sum.
\end{proof}

\section{An obstruction from a closed surface group}
\label{sec:smallgenus}

There is a topological alternative to the rank conditions of
Section~\ref{sec:forest}. For a related use of low-genus surface
subgroups in a one-cusp volume estimate see Culler and Shalen
\cite{CS}.
A surface subgroup here means an isomorphic copy of the fundamental
group of a closed orientable surface. We do not claim an embedded
surface in the original manifold.

\begin{prop}\label{prop:surface}
If $n\ge7$ and
\[
            \vol N\le (3\pi/4)n,
\]
then three peripheral subgroups of distinct cusp labels generate
a group containing a surface subgroup of genus two or three.
If $N$ is orientable the genus can be taken to be two.
\end{prop}

\begin{lem}\label{lem:lowgenus}
In $N$ let $H$ be generated by $r\ge2$ full
stabilizers of distinct cusp lifts. Suppose that $H$ has infinite
index and the chosen lifts lie over $r$ distinct ends in the
$H$-cover. Either the stabilizers generate their natural free
product or $H$ contains the fundamental group of a closed
surface $S$ with $0<-\chi(S)\le 2r-4$. When $N$ is orientable,
$S$ is orientable.
\end{lem}

\begin{proof}
Take the compact core $C$ obtained by truncating the convex core
as in Lemma~\ref{lem:group}. It is aspherical and irreducible.
Indeed the truncation is homeomorphic to a compact core with
product ends removed, and a sphere in its interior bounds a ball
in the full cover which cannot contain any noncompact end.
There are $r$ marked cusp sections. The remaining boundary
has total first Betti number at most $2r$ over $\FF$, since the
rank of the boundary image is half the dimension of boundary
homology and $b_1(H;\FF)\le2r$. Each component has nonpositive
Euler characteristic. If the remaining boundary is connected
and has first Betti number $2r$, the following argument applies.
We have $b_1(H;\FF)=2r$
and $\chi(C)=1-r$, so $b_2(C;\FF)=r$. The marked cusp sections have
independent fundamental classes. Apply the mod-two argument of
Lemma~\ref{lem:group} to the natural epimorphism from the free
product to $H$.

In every other case each component $S$ of the remaining boundary
has $b_1(S;\FF)\le 2r-2$. Indeed each contributes at least two,
and if there is only one, its Euler characteristic is even since
$\chi(\partial C)=2\chi(C)$. In particular $-\chi(S)\le2r-4$.

Compress the boundary along disks until no compression is
possible, cutting the core at each step. The disks have two-sided
boundary curves, since these curves are null homotopic in the
ambient manifold. The sum over the boundary components of
$b_1(S;\FF)^2$ strictly decreases at each cut. A separating
essential compression splits the first Betti number as a sum of
two positive integers, and a nonseparating compression lowers
it by two. Irreducibility persists under cutting along a disk
and each piece group injects as a free factor by van Kampen.
A boundary projective plane is impossible. Its orientation
character is the restriction of the ambient one, whereas its
fundamental group maps trivially into the torsion-free group
$H$. A final boundary with negative Euler characteristic gives
the claimed subgroup by the loop theorem \cite{Hat}. In its
absence all final boundaries are spheres, tori or Klein bottles.
A piece with a sphere boundary is a ball by irreducibility.
Each other piece has Euler characteristic zero.

Reversing the cuts expresses $H$ as a free product of the piece
groups and a free group. Each marked cusp section lies in a piece, so
projection killing all the piece groups kills every generator
and the free group is trivial. Retraction onto any nontrivial
piece factor shows it is generated by conjugates of its assigned
marked peripheral groups, since all the other factors project
trivially. In particular this factor contains $\ZZ^2$. If it
were nonelementary, the argument of Lemma~\ref{lem:group}
would give it a compact aspherical core of strictly negative
Euler characteristic. This contradicts the zero Euler
characteristic of the piece, which is aspherical since the
original core is obtained from the pieces by attaching
one-handles. Thus each nontrivial factor is a rank-two
parabolic group. It equals its assigned full stabilizer up to
conjugacy and cannot contain two of the marked groups up to
conjugacy, by the distinct-end hypothesis. Hence $H$ is the
free product of exactly these $r$ factors. The original
epimorphism gives isomorphisms on first and second homology
over $\FF$, since its summands map isomorphically onto conjugates
of the distinct factors. Apply the mod-two argument of Lemma~\ref{lem:group} once more.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:surface}]
Some $V_i\le K$. By Proposition~\ref{prop:tripleregion} a triple
through $i$ fails its free product hypothesis. Its group has
infinite index because a finite cover would have at least
$n>6$ cusps and first Betti number greater than six.
The labels are distinct. Apply Lemma~\ref{lem:lowgenus} with
$r=3$. An orientable surface in the conclusion has genus two.
For a nonorientable surface take its orientation double cover,
of genus $1-\chi(S)\in\{2,3\}$.
\end{proof}

\section{The three-cusp minimum}\label{sec:third}
We turn to the first exceptional cusp number in
Theorem~\ref{thm:main}. Assume for now that $n=3$.
The two-cusp theorem of Agol \cite[Theorem~3.6]{Ag2} and the four-cusp theorem of
Yoshida \cite[Theorem~1.2]{Y} account for most of the volume estimate.
Indeed, a sufficiently long Dehn filling of one cusp of an orientable
three-cusped manifold gives a two-cusped manifold of strictly smaller
volume \cite[Theorems~5.8.2 and 6.5.6]{ThNotes}, \cite{NZ}. Agol's
bound for the filled manifold is $\voct$, so $\vol N>\voct$
in this case. If $N$ is nonorientable and has $t$ torus cusps, its
orientation cover $X$ satisfies
\begin{equation}\label{eq:cover}
  \vol X=2\vol N,\qquad \#\{\text{cusps of }X\}=2t+(3-t)=3+t.
\end{equation}
A torus cusp lifts twice, whereas the orientation cover of a Klein bottle
is a single torus. If $t\geq1$, Yoshida's theorem, preceded by filling
$t-1$ cusps when necessary, gives $\vol X\geq2\voct$. Equality requires
$t=1$ and determines $X$ up to isometry.

\section{Three Klein bottle cusps}\label{sec:threeklein}

The area argument has a separate consequence when $n=3$.
In this case a peripheral subgroup and one element can generate
the whole group. Passing to the one-dimensional quotient in
mod-two homology still separates all the short returns to the
same cusp.

\begin{lem}\label{lem:three_self}
Suppose $n=3$. Put $p=\pi/b$, $S=2p$ and $q=\sqrt{2S}$.
For each label $i$, we have $s_i\ge q$. At a fixed lift of $i$,
the mutual weight of any two distinct lifts of $i$ of weight
less than $S$ from that fixed lift is at least $S$.
\end{lem}
\begin{proof}
Fix the lift $I$ with stabilizer $P$. Whenever $gI\ne I$ has
weight less than $S$ from $I$, the self-pair argument in
Proposition~\ref{prop:area} implies that $P,g$ generate
$\Gamma$. Indeed the free product alternative of
Lemma~\ref{lem:group} gives weight at least $S$ for that pair,
regardless of generation elsewhere. Since $b_1(N;\FF)\ge3$,
we have equality and $P$ contributes a plane to $H_1(N;\FF)$.
Modulo that plane $g$ represents the unique nonzero class.
Thus for two such distinct lifts $gI,g'I$, the element
$g^{-1}g'$ has zero class modulo the plane, and cannot generate
with $P$. This proves the assertion on mutual weights.

If $s_i<S$, choose $g$ realizing $s_i$. The orbits of $gI$
and $g^{-1}I$ under $P$ are different, since otherwise some
element of $\Gamma$ would exchange $I$ and $gI$ and fix a
point on their common perpendicular. Their union has two points
per area $b$ and separation at least $\sqrt S/s_i$. Planar
packing gives $s_i^2\ge 2S$, as required.
\end{proof}

\begin{prop}\label{prop:three_direct}
A hyperbolic three-manifold with exactly three cusps, all with
Klein bottle sections, has volume greater than $3.68$.
\end{prop}
\begin{proof}
Suppose $\vol N\le3.68$. For every $i$, $s_i<S$. Otherwise,
use area parameters $S$ at $i$ and $1$ at the two remaining
cusps. These satisfy \eqref{eq:packing} by
Lemma~\ref{lem:three_self} and the unconditional estimate
$w_{ij}^2\ge\max(s_i,s_j)$ at the end of the proof of
Proposition~\ref{prop:area}. Now \eqref{eq:density} gives
$\vol N\ge(S+2)\vthree/2>4.6$. Thus
$H_1(N;\FF)$ has dimension three and every peripheral group maps
to a plane on mod-two homology, by the preceding proof.

Use coordinates in which the peripheral group of a lift of $i$
is generated by a horizontal translation $U_i$ of length $u_i$
and a glide reflection $V_i$ with vertical axis and vertical
displacement $h_i$, where $u_i h_i=b$. We need not put the
glide axis through the origin. The three classes $[U_i]$ in
$H_1(N;\FF)$ are nonzero and have sum zero. Indeed the dual of
the restriction of the orientation character to each Klein bottle
is the horizontal translation class, as is seen by intersecting
it with the translation and the glide. The total dual is the
boundary of the relative fundamental class capped with the
orientation character. In particular these three classes are
distinct. Since the only nonzero orientation-preserving class
in the image of the $i$th section is $[U_i]$, it follows that
$[U_j]$ is nonzero modulo this image whenever $j\ne i$.

\smallskip\noindent
\emph{The two short returns.}
We claim that $w_{ij}>2.37$ for $i\ne j$. Suppose instead that
$w=w_{ij}\le 2.37$, and take lifts $I,J$ realizing $w$. In the
coordinates at $J$, put the center of $I$ at zero. Write $u=u_j$,
$h=h_j$. Among the glide reflections $U_j^a V_j$ with class
nonzero modulo the $i$th plane, choose one minimizing the absolute
horizontal displacement $d$ of zero. The eligible integers $a$
form one parity class, so $0\le d\le u$. Among the glides in
the other parity class the corresponding minimum is $u-d$.

The horizontal translation and the chosen glide produce returns
from $I$ to lifts of its own cusp, of respective weights
\[
                   s=w^2u^2,\qquad t=w^2(h^2+d^2).
\]
Both are at least $q$. The glide in the other parity class and
the translation $V_j^2$ have zero class modulo the $i$th plane,
so their returns have weight at least $S$. Hence
\begin{equation}\label{eq:three_par}
        w^2(h^2+(u-d)^2)\ge S,\qquad 4w^2h^2\ge S .
\end{equation}
These estimates imply
\begin{equation}\label{eq:three_prod}
                          st<qS .
\end{equation}
Put $c=b^2w^4<24<S(q-1/2)=qS-q^2/4$ and $z=w^2ud$.
Then $st=c+z^2$, $s\le 4c/S<14$ and $0\le z\le s$.
By \eqref{eq:three_par} we have $(s-z)^2\ge Ss-c$ and
\[
       S\le s+t-2z\le q+(c+z^2)/q-2z
\]
since $(s-q)(t-q)\ge0$. Consequently $(z-q)^2\ge qS-c>q^2/4$.
Were $z>3q/2>5.7$, then $(s-5.7)^2\ge(s-z)^2>7s-24$.
This contradicts convexity of $(s-5.7)^2-7s+24$ on $[5.7,14]$
and its negative values at both endpoints. Thus $z<q/2$,
so $st<qS$ and $s,t<S$.

\smallskip\noindent
\emph{Distinct return orbits.}
The translation, the glide and their inverses give four distinct
orbits of lifts under $\operatorname{Stab}(I)$. We have already
checked distinctness for each inverse pair. Suppose that the
two pairs meet. Then
\[
                 f=A g B,\qquad A,B\in\operatorname{Stab}(I),
\]
where $g$ is the translation or its inverse and $f$ the glide or
its inverse. Exactly one of $A,B$ reverses orientation. Taking
inverses if necessary, assume $A$ is a translation.

Use complex coordinates $x$ at $I$ and $y$ at $J$, with the
other center at zero in each chart, and horizontal translations
real. Choose the chart orientations consistently. Then
$y=\kappa/x$ with $|\kappa|=1/w$. Write $\theta=\arg\kappa$.
In the $y$-coordinate we have
$g(y)=y+v$, $v=\pm u$, and $f(y)=-\bar y+T$, with
$\operatorname{Im}T=\pm h\ne0$. In the $x$-coordinate write
$A(x)=x+\alpha$, $B(x)=-\bar x+\beta$. The expressions
\[
  g(x)=\frac{\kappa}{v}-
          \frac{(\kappa/v)^2}{x+\kappa/v},\qquad
  f(x)=\frac{\kappa}{T}+
          \frac{|\kappa|^2/T^2}{\bar x-\bar\kappa/T}
\]
show, by comparing the constant terms and the coefficients of
$1/\bar x$ at infinity in $f=A g B$, that
\[
       T=\varepsilon v e^{-i\theta},\qquad
       \alpha=\frac{|\kappa|}{v}
                  (\varepsilon e^{2i\theta}-e^{i\theta}),
       \qquad \varepsilon=\pm1 .
\]
Thus $|\alpha|\le 2/\sqrt s\le2/\sqrt q$.
At $I$ the vertical period satisfies
$2h_i\ge\sqrt S/w>2/\sqrt q$ by applying the second inequality
of \eqref{eq:three_par} at the opposite end. Consequently
$\alpha$ is real. As $\sin\theta\ne0$, this forces
$2\varepsilon\cos\theta=1$, giving $|\alpha|=1/\sqrt s$.
But every nonzero horizontal translation at $I$ has length at
least $u_i\ge\sqrt q/w>1/\sqrt q$, a contradiction.

Relabel $s,t$ so $s\le t$. By \eqref{eq:three_prod},
$t/s<S/q=q/2<2$. At $I$ the four orbits have all mutual
weights at least $S$ by Lemma~\ref{lem:three_self}.
Rescale horizontal lengths by $s/\sqrt S$ and apply
Lemma~\ref{lem:power} with parameters $1,1,s/t,s/t$.
This gives $4s/t\le s^2/S$, so $st\ge4S>qS$, a contradiction.
We have proved $w_{ij}>2.37$.

\smallskip\noindent
\emph{Volume.}
Use Lemma~\ref{lem:volume} at cutoff $W=3.20$ with the
area-$b$ decoration. No return to the same cusp contributes
since $q>W$. At a fixed cusp, at most two orbits of any one
other label have weights below $W$, by planar packing with
separation $\sqrt q/W$ and $W^2<3q$. If two occur, of weights
$w_1\le w_2$, apply Lemma~\ref{lem:power} at scale
$w_1/\sqrt q$ with parameters $1,w_1/w_2$. It gives
$w_1w_2\ge2q$. Put
\[
    F(t)=p(W/t-1-\log(W/t)),\qquad 0<t\le W .
\]
By convexity in $\log t$ and monotonicity,
$F(w_1)+F(w_2)\le F(2q/W)<F(2.37)$.
Indeed one may decrease $w_1$ to $2q/w_2$ and then maximize
on the segment of constant product with both weights at most
$W$. The same last bound holds for a single contributing orbit.
Therefore
\[
      \vol N\ge \frac{3b}{2}\big(W-2F(2.37)\big)
                  >3.68>\voct ,
\]
since $F(2.37)<0.182$. This contradiction proves the proposition.
\end{proof}

\section{The three-cusp equality case}\label{sec:descent}
\subsection{A criterion for canonicity}
A decoration is a choice of a horospherical cross-section at each cusp.
We recall a special case of the convex hull construction of Epstein
and Penner \cite{EP}. In the hyperboloid model, represent a horosphere by
the future lightlike vector $v$ for which its equation is
$-\langle x,v\rangle=1$.

\begin{lem}\label{lem:canonical}
Suppose that a decorated ideal polyhedral decomposition lifts to a
face-to-face tiling of $\HH^3$. Suppose each tile $C$ has an interior
point $o_C$ such that
\[
                   -\langle o_C,v\rangle=h
\]
at all decorated vertices of $C$, with the same $h>0$ for every tile.
Then every isometry preserving the decoration preserves the decomposition.
\end{lem}
\begin{proof}
Let $\ell_C(x)=-\langle o_C,x\rangle/h$. On the open future timelike
cone define $f$ by $\ell_C$ on the cone over $C$. The linear forms agree
across common faces since they take the value one at the decorated face
vertices. For adjacent tiles $C,C'$, the common face lies in the
bisector of $o_C$ and $o_{C'}$. On the $C'$ side we have
$\ell_{C'}<\ell_C$ off the face. Thus $f$ is concave. Indeed, on a
generic compact segment the successive slopes are nonincreasing,
and local finiteness and continuity give the assertion on all segments.

In particular $f\leq\ell_C$ everywhere, for every $C$. Approaching a
decorated vertex $v$ inside an incident tile gives $\ell_C(v)\geq1$.
If $v$ is not a vertex of $C$, it is strictly beyond some face of $C$.
For the neighbor $C'$ across that face,
$\ell_C(v)>\ell_{C'}(v)\geq1$. Thus precisely the vertices of $C$
lie on the associated visible supporting facet of the Epstein--Penner
convex hull. Indeed a bounded sublevel of $\ell_C$ on the closed future cone is
compact, and the decorated vertex set is locally finite there
by disjointness of sufficiently small horoballs. Thus the support
plane acquires no extra vertices by a limiting process. The facets
project to the given tiling and exhaust it.
Every isometry of the decoration preserves the convex hull.
\end{proof}

\subsection{The four-cusped cover}
We describe a model with equal-area cusp sections. For $i\in\ZZ/4\ZZ$
take tetrahedra $A_i,B_i$ with vertices labeled $0,1,2,3$. Give the
edges $02,13$ angle $\pi/2$ and the other edges angle $\pi/4$.
Each tetrahedron is a quarter of a regular ideal octahedron cut along
a diagonal, with $02$ the diagonal. Number each face by the vertex
it omits. The pairings are
\begin{equation}\label{eq:pairing}
     (A_i,\text{face }j)\ \longleftrightarrow\
     (B_{i+j},\text{face }j)
       \qquad\text{by matching labels}.
\end{equation}

\begin{lem}\label{lem:model}
The pairings \eqref{eq:pairing} give the orientable four-cusped
manifold of volume $2\voct$. Every isometry preserves this triangulation.
\end{lem}
\begin{proof}
Each $A_i$ meets every $B_k$, so the space is connected. Opposite
orientations on the two families are compatible. Around the edge
complementary to $\{j,l\}$, crossing faces $j,l$ in that order takes
$A_i$ to $A_{i+j-l}$. The valence is therefore four for $j-l=2$
modulo four, and eight otherwise. These are precisely the edges of
angles $\pi/2$ and $\pi/4$, respectively. Labels prevent edge reversal.

The symmetries of the tetrahedron preserving the pair of right-angled
edges act transitively on its vertices. Choose small horospheres
equivariantly under these symmetries, in the same way in every
tetrahedron. The label-preserving face maps match the horospherical
segments. Thus there is no translation holonomy along an edge and
the corner triangles form closed flat vertex links. For a fixed
label $k$, the differences of the three labels other than $k$ generate
$\ZZ/4\ZZ$. Hence all the corners at $k$ belong to one link. The four
links are tori, each with eight congruent triangles. This proves
completeness and gives a decoration of equal area at the four cusps.
The volume is $8\voct/4=2\voct$.

Yoshida's uniqueness theorem \cite[Theorem~1.2]{Y} and finite-volume
rigidity \cite{Mostow,Prasad} identify the model up to isometry.
A center fixed by the tetrahedral symmetry group satisfies
Lemma~\ref{lem:canonical} by vertex transitivity. Every isometry
preserves the equal-area decoration, so preserves the triangulation.
\end{proof}

\subsection{A face pairing for the example}
For identification we record a triangulation of $N_0$. The following
table is obtained from the SnapPy entry \texttt{m124} \cite{Snap}
by interchanging labels $2$ and $3$ in the first tetrahedron and
keeping the other labels fixed. Its geometric properties can be checked
directly.
Take four tetrahedra $D_0,\ldots,D_3$, each with right angles at
$03$ and $12$ and angle $\pi/4$ elsewhere. Write $i:j$ for the face
of $D_i$ opposite $j$. A permutation in the left column takes the
labels of the first face of each pair to those of the second.
\[
\begin{array}{c@{\qquad}ccc}
\text{map}&\multicolumn{3}{c}{\text{paired faces}}\\ \hline
\mathrm{id}& 0{:}0\leftrightarrow1{:}0&
              0{:}1\leftrightarrow2{:}1&
              0{:}3\leftrightarrow3{:}3\\
\mathrm{id}& 1{:}2\leftrightarrow3{:}2&
              1{:}3\leftrightarrow2{:}3&
              2{:}0\leftrightarrow3{:}0\\
(1\,2)&0{:}2\leftrightarrow1{:}1&
       2{:}2\leftrightarrow3{:}1&
\end{array}
\]
The four edge classes consist of the edges labeled $03$, the edges
labeled $12$, those labeled $01$ or $02$, and those labeled $13$
or $23$. Their valences are $4,4,8,8$. No edge is inverted. In
particular the cycle of $12$ uses only faces opposite $0$ and $3$.
Both label maps preserve the pair of right-angled edges, so congruent
corner triangles match as above.

The vertex classes are $\{0\},\{3\},\{1,2\}$. On the link of $0$ the
choices of orientation signs $+,+,-,-$ relative to the label orders of
$D_0,D_1,D_2,D_3$ are compatible. On the link of $3$ the two gluings
between $D_0$ and $D_1$ impose opposite requirements. On the remaining
link the corners labeled $1$ in $D_1,D_2,D_3$ form an odd cycle of
identity pairings. Hence the links are a torus and two Klein bottles.
The resulting complete manifold has volume $\voct$ and is $N_0$ by
\cite[Theorem~5.1]{AS}. This description uses no assumption about
completeness of a census.

\begin{proof}[The three-cusp part of Theorem~\ref{thm:main}]
By Section~\ref{sec:third} and Proposition~\ref{prop:three_direct},
$\vol N\ge\voct$. Equality requires $N$ to be nonorientable with
$t=1$. Let $\tau$ be the covering involution of $X$.
Identify $X$ with the model of Lemma~\ref{lem:model}.
The involution preserves the triangulation and exchanges tetrahedra
in pairs. A stabilized tetrahedron or face would give a fixed point
at its center. Thus the quotient has a geometric triangulation by
four ideal tetrahedra, and Adams and Sherman \cite[Theorem~5.1]{AS}
identify it with $N_0$. Conversely the regular ideal octahedron
realizing $N_0$ gives $\vol N_0=\voct$.
\end{proof}

\section{The four-cusp example and the proof strategy}\label{sec:example}
Assume now that $n=4$. We give a concrete description of the candidate
in Theorem~\ref{thm:main} and then show that the volume bound forces
its decomposition.
The six-tetrahedron example $N_*$ of Adams and Sherman \cite{AS}
can be built as follows. Take six regular ideal tetrahedra numbered
$0$ to $5$ with vertices colored $0,1,2,3$. Pair faces of each omitted
color by matching the other colors. Each entry in the table is a pair of
tetrahedron numbers.
\[
\begin{array}{c|ccc}
 \text{omitted color}&\multicolumn{3}{c}{\text{pairs}}\\ \hline
 0&01&24&35\\
 1&02&15&34\\
 2&04&13&25\\
 3&03&12&45
\end{array}
\]
This gives the entry \texttt{x255} in SnapPy \cite{Snap}, after
exchanging vertex labels $2,3$ in its tetrahedra $0,5$.
Every two rows give a six-cycle since they are disjoint perfect
matchings on six vertices. Thus the edge valences are six and labels
prevent inversion. Equal horospherical corners fit and give flat
links. Each three-row subgraph is connected and contains a triangle.
When rows $0,1,2,3$ respectively are omitted, use triangles
$034,013,012,024$. Thus all four links are Klein bottles, since
orientations would have to alternate on the graph. These checks
give completeness and $\vol N_*=6\vthree$. Cutting unit equilateral
triangles at the corners gives mutually tangent horoballs in each
tetrahedron, disjoint in their interiors. Each corner lies on the
vertex side of the opposite face, so these fit globally. Each cusp
has area $6\sqrt3/4=3b$.

Here are the main steps. In Sections~\ref{sec:group}
and~\ref{sec:area}, free products of peripheral groups give area
inequalities at infinity. Short arcs between different cusps must
come from pairs that generate. The flat estimates of
Section~\ref{sec:flat} and the volume integral in Section~\ref{sec:fourvol}
show that at most one pair can lack such a short arc. This forces
all sections to be Klein bottles and gives a lift of the orientation
character to $\ZZ$.

For each pair we select a shortest arc. A triangle records three
lifts that realize all three selected arcs simultaneously. At a
vertex of such a triangle, the other two vertices are represented by
a nearest pair between two point orbits in the plane. In
Section~\ref{sec:tri} we show that three realizations of one triangle
force the nearest distance to attain a covering radius. Applying this
at each of its vertices determines the possible distances to the
fourth cusp. On the rescaled section two other orbits exhaust
the Voronoi vertices of a single orbit. A regular hexagon is then
forced without assuming equality of volumes. In Section~\ref{sec:disk} we compare the area bound in
Lemma~\ref{lem:disks} with the volume integral to force the
existence of the three realizations. All
numerical inequalities used in this comparison reduce to endpoint
estimates. Section~\ref{sec:end} gives the equality argument.

\section{Flat covering estimates}\label{sec:flat}
For a point $x$ of a flat torus or Klein bottle, its orbit means the
set of its lifts to the Euclidean plane. The separation is the least
distance between distinct orbit points. The covering radius is the
supremal distance in the plane to this set.

\begin{lem}\label{lem:flat}
On a flat torus or Klein bottle of area one, a point orbit of
separation at least one has covering radius at most $1/\sqrt 2$.
\end{lem}
\begin{proof}
In both cases we may draw the orbit in horizontal rows with step
$u$ along a row, vertical spacing $h=1/u$, and horizontal offset
up to sign $d\in[0,u/2]$ between consecutive rows. For a torus take
a shortest lattice vector horizontally and reduce a second basis
vector modulo the first. For a Klein bottle take the group generated
by a horizontal translation of length $u$ and a vertical glide
reflection with glide length $h$. Successive offsets alternate in
sign. The separation condition gives
\[
                   u\ge1,\qquad d\ge d_0=\sqrt{1-h^2}.
\]
For the torus $d^2+h^2\ge u^2$, so $u\le (4/3)^{1/4}$.
For the Klein bottle $2h\ge1$, so $u\le2$.

First let $h^2\ge d(u-d)$. Triangulate each strip between rows by
triangles with a horizontal base of length $u$, the opposite vertex
offset by $d$ from a base endpoint. The circumradius $R$ satisfies
\[
 R^2=\frac{u^2}{4}+\frac{(h^2-d(u-d))^2}{4h^2}.
\]
A triangle is covered by the disks of circumradius about its vertices,
as follows by averaging squared distances with barycentric weights.
Since $d(u-d)\ge d_0(u-d_0)$, we have
$0\le h^2-d(u-d)\le1-\sqrt{u^2-1}$.
With $t=\sqrt{u^2-1}\in[0,1]$ this gives
\[
       4R^2\le(1+t^2)(1+(1-t)^2)\le2 ,
\]
the difference of the middle expression from $2$ being $-t(1-t)(t^2-t+2)$.

If $h^2<d(u-d)$, then $u>\sqrt 2$, so this is the Klein bottle case.
Translate the picture so the even rows have abscissae $u\ZZ$ and
the odd rows $d+u\ZZ$. The vertical columns are separated alternately
by $d$ and $k=u-d$. Between columns at spacing $q$ triangulate with
vertical bases of length $2h$ and third vertices at midpoint height.
The circumradius is $(q+h^2/q)/2$. The larger value is at $q=k$
since $dk>h^2$. We have $k\ge u/2\ge1/\sqrt2$, and
\[
 k\le u-\sqrt{1-1/u^2}\le 1/\sqrt2+\sqrt{1/2-1/u^2}.
\]
For the last inequality the sum of the two square roots is concave
in $u$ on $[\sqrt2,2]$ and dominates $u-1/\sqrt2$ at both endpoints.
Thus $(k-1/\sqrt2)^2\le1/2-h^2$, or $(k+h^2/k)/2\le1/\sqrt2$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\fill[teal!10] (0,0)--(2,0)--(.73,1.72)--cycle;
\foreach \j in {0,1}{
 \draw[teal!70] (0+2*\j,0)--(2+2*\j,0)--(.73+2*\j,1.72)--(0+2*\j,0);
 \draw[teal!70] (.73+2*\j,1.72)--(2.73+2*\j,1.72)--(2+2*\j,0);
}
\foreach \j in {0,1,2}{
 \fill (2*\j,0) circle (1.6pt);
 \fill (.73+2*\j,1.72) circle (1.6pt);
}
\draw[dashed] (.73,0)--(.73,1.72) node[midway,right] {$h$};
\draw[<->] (0,-.24)--(.73,-.24) node[midway,below] {$d$};
\draw[<->] (2,-.24)--(4,-.24) node[midway,below] {$u$};
\end{scope}
\begin{scope}[xshift=7cm]
\fill[teal!10] (1,0)--(1,2)--(2.9,1)--cycle;
\foreach \j in {0,2.9}{
 \draw[teal!75] (\j,1)--(1,0)--(1,2)--(\j,1);
 \draw[dashed,gray] (\j,1)--(3.9,1);
}
\draw[teal!75] (2.9,1)--(3.9,0)--(3.9,2)--cycle;
\foreach \j in {1,3.9}{
 \fill (\j,0) circle (1.6pt); \fill (\j,2) circle (1.6pt);
}
\fill (0,1) circle (1.6pt); \fill (2.9,1) circle (1.6pt);
\draw[<->] (0,-.24)--(1,-.24) node[midway,below] {$d$};
\draw[<->] (1,-.24)--(2.9,-.24) node[midway,below] {$k$};
\draw[<->] (4.16,0)--(4.16,2) node[midway,right] {$2h$};
\end{scope}
\end{tikzpicture}
\caption{Horizontal strips in the first case and vertical strips in
the second. The horizontal segment at midpoint height in the right
panel indicates the height of the opposite vertices.}
\label{fig:flat}
\end{figure}

\begin{cor}\label{cor:product}
For distinct indices $i,j,k$, if $w_{jk}\ge p$, then
\[
                          w_{ij} w_{ik}\ge S/b .
\]
\end{cor}
\begin{proof}
Suppose $w_{ij}\le w_{ik}$. If $w_{ij}\ge\sqrt{S/b}$ there is
nothing to prove. Otherwise the nearest $j$-orbit at $i$ has
separation at least $\sqrt S/w_{ij}>\sqrt b$. By scaling
Lemma~\ref{lem:flat}, its covering radius is at most $\sqrt{b/2}$.
Take a center in the nearest $k$-orbit and a closest point of the
specified $j$-orbit. Their squared distance is at least
$w_{jk}/(w_{ij}w_{ik})$. Thus $w_{ij}w_{ik}\ge 2w_{jk}/b\ge S/b$.
\end{proof}

\begin{lem}\label{lem:tight}
On a flat torus or Klein bottle of area one, a point orbit of
separation at least $a=1.041$ has covering radius at most $R=0.644$.
\end{lem}
\begin{proof}
Use Figure~\ref{fig:flat} and the notation of Lemma~\ref{lem:flat}.
We have $a\le u\le 2/a$, $d\ge\sqrt{a^2-u^{-2}}$ and
$u^{-2}+u^2/4\ge a^2$. Solving the last inequality for $u^2$
gives $u<1.155$ or $u>1.732$, since the two roots are
$2(a^2\pm\sqrt{a^4-1})$.
In the first range the horizontal triangulation applies. With
$t=\sqrt{a^2u^2-1}\in[0.4,0.68]$, the squared radius is bounded by
\[
         \frac{(1+t^2)(1+(a^2-t)^2)}{4a^2}<0.393<R^2.
\]
Indeed $h^2-d(u-d)\le a^2-t$, and the numerator is convex in $t$,
as its second derivative is $12(t-a^2/2)^2+4-a^4$.
It suffices to evaluate at the two endpoints.

The second range occurs only for a Klein bottle, with $u<1.922$.
We have $d(u-d)\ge \sqrt{a^2-u^{-2}}\,u/2>u^{-2}$,
so use the vertical columns. For $1.732\le u\le1.922$ one has
\[
 R< u/2\le k\le u-\sqrt{a^2-u^{-2}}\le R+\sqrt{R^2-u^{-2}}.
\]
The last bound follows by concavity of the sum of the two square
roots and evaluation at $1.732$ and $1.922$.
It implies $(k+h^2/k)/2\le R$.
\end{proof}

\begin{prop}\label{prop:twoends}
If $n\ge4$, then $w_{ij}>2.78$ for all distinct $i,j$.
\end{prop}
\begin{proof}
Suppose $w_{ij}\le2.78$. The nearest $j$-orbit at $i$ and the
nearest $i$-orbit at $j$ both have separation at least
$\sqrt{S/b}/2.78>1.041$ in area-one coordinates. Thus in area-$b$
coordinates their covering radii are at most $R\sqrt b$ for
$R=0.644$, by Lemma~\ref{lem:tight}. Use any third cusp $k$.
Estimating the distance from a nearest $k$-center to these two orbits
at the respective ends as in Corollary~\ref{cor:product} gives
\[
     \frac{w_{jk}}{w_{ij}w_{ik}}\le bR^2,\qquad
     \frac{w_{ik}}{w_{ij}w_{jk}}\le bR^2.
\]
Multiplying cancels the weights involving $k$, yielding
$1\le w_{ij}bR^2\le2.78b(0.644)^2<1$.
\end{proof}

\begin{lem}\label{lem:relaxed}
On a flat torus or Klein bottle of area one, an orbit of separation at least
$\lambda=0.925$ has covering radius at most $0.8$.
\end{lem}
\begin{proof}
Use the notation and the strip triangulations of
Lemma~\ref{lem:flat} (Figure~\ref{fig:flat}). Now
$\lambda\le u\le2/\lambda$ and
$d\ge \sqrt{\max(0,\lambda^2-h^2)}$.
In the horizontal case $h^2\ge d(u-d)$, substituting the lower bound
on $d$ gives $u\le\sqrt{1+\lambda^4}/\lambda<1.424$.
Indeed for $h<\lambda$ one gets $u\sqrt{\lambda^2-h^2}\le\lambda^2$.
The horizontal radius squared is at most
$(u^2+u^{-2})/4<0.64$ on this interval, by checking the endpoints.
In the vertical case only the Klein bottle can occur, since a reduced torus basis has $u\le (4/3)^{1/4}$. Then $\sqrt2<u\le2/\lambda$ and $k=u-d$ satisfies
\[
 0.8-\sqrt{0.64-u^{-2}}\le u/2\le k
 \le u-\sqrt{\lambda^2-u^{-2}}\le0.8+\sqrt{0.64-u^{-2}} .
\]
The first inequality follows at $\sqrt2$ and then by monotonicity.
The last follows from concavity of the sum of the two square roots
and evaluation at $\sqrt2$ and $2/\lambda$. Thus the vertical
radius $(k+h^2/k)/2$ is at most $0.8$.
\end{proof}

\section{Volume and short arcs}\label{sec:fourvol}
Use the horoballs of area parameter $b$, which are disjoint by Proposition~\ref{prop:area}.
At cusp $i$ use the coordinates $H=\{t\ge1\}$ with stabilizer $P$.
Let $V_i$ be the volume modulo $P$ of the Voronoi region closest to
$H$, comparing signed distances. These regions cover up to their mutual bisectors, which have
measure zero. Indeed every bounded ball meets
only finitely many of the disjoint lifted horoballs, as each such
horoball contains a unit ball within the ball enlarged by two. Thus
$\sum_i V_i=\vol N$.
For the rest of this section and through Section~\ref{sec:end} take $n=4$. Set
\[
 L=2.78,\quad B=3.125,\quad W=4.14,\quad q=\sqrt{2S},\quad D=S/b.
\]
We use the nonincreasing function
\[
 F(x)=\begin{cases}
   p\left(W/x-1-\log(W/x)\right) & x<W,\\
   0 & x\ge W.
 \end{cases}
\]
For $i\ne j$ let $C_{ij}$ be the sum of $F(w)$ over all
$\Gamma$-orbits of pairs of lifts of these labels, with $w$ the
weight of that pair. Equivalently we sum over the $j$-orbits at $i$.
In particular $C_{ij}=C_{ji}$. Define
\[
            E(t)=F(t)+\mathbf 1_{\{t>B\}} F(q).
\]

\begin{lem}\label{lem:fourvolume}
At most two orbits for the pair $i,j$ have weight at most $W$.
Apart from a chosen nearest orbit every orbit has weight at least $q$.
If $w_{ij}\le B$ there is only one orbit of weight at most $W$. We have
\begin{equation}\label{eq:vol}
         2V_i/b\ge W-\sum_{j\ne i} C_{ij},\qquad C_{ij}\le E(w_{ij}).
\end{equation}
\end{lem}
\begin{proof}
A finite horoball with base point $z_0$ and diameter $\delta$ cuts out
the constraint $t^2\ge \delta-|z-z_0|^2$ on the region of $H$. Indeed
the two signed distances are $-\log t$ and
$\log((|z-z_0|^2+t^2)/(\delta t))$.
Write $f(z)$ for the supremum of the positive parts of these quadratic
expressions $\delta-|z-z_0|^2$. Integration of $t^{-3}$ on a vertical ray
gives $2V_i=\int f(z)^{-1}\,dA(z)$ over a planar fundamental region,
with the convention $1/0=+\infty$.
Bound $1/f$ below by $W$ minus the sum of the positive losses
$W-1/(\delta-|z-z_0|^2)$ on the disks where $\delta-|z-z_0|^2>1/W$.
For each $P$-orbit the integral of the losses unfolds to the plane,
since the action on the centers is free. If $\delta=1/x>1/W$, the integral is
\[
  2\pi\int_0^{\sqrt{\delta-1/W}}\left(W-\frac{1}{\delta-r^2}\right)r\,dr
      =bF(x).
\]
Otherwise it vanishes. Using a sum here overcounts overlaps and
therefore gives a lower bound.

There are no contributing lifts of cusp $i$, since $S>W$. For a
fixed other label $j$, if $r$ orbits have weights at most $x$, their
union has separation at least $\sqrt{S}/x$. Planar packing gives
$r\le x^2/S$. As $W^2<3S$, there are at most two orbits of weight at most $W$, and any second orbit has weight at least $\sqrt{2S}$.
If $w_{ij}\le B$, the nearest orbit has separation at least
$\sqrt{S/b}/B>0.925$ in unit area. By Lemma~\ref{lem:relaxed}, its
covering radius in the original plane is at most $0.8\sqrt b$. A
center in a second orbit of weight at most $W$ would have squared
distance at least $S/(BW)>0.64b$ from every point of the first
orbit, a contradiction. These bounds and monotonicity of $F$
give \eqref{eq:vol}.
\end{proof}

Assume $\vol N\le6.095$ through Section~\ref{sec:end}. Summing \eqref{eq:vol}
over the four cusps gives
\begin{equation}\label{eq:loss}
              \sum_{i<j} C_{ij}\ge 2W-6.095/b>1.242.
\end{equation}
We call a pair \emph{short} if $w_{ij}<p$. By the proof of
Proposition~\ref{prop:area} the two stabilizers for any such
minimizing pair of lifts generate $\Gamma$.

\begin{prop}\label{prop:five}
If $n=4$ and $\vol N\le6.095$, then at least five of the six
pairs have weight less than $p$ and hence are generating.
\end{prop}
\begin{proof}
If $w_{ij}\ge t$, the following bounds follow from
Lemma~\ref{lem:fourvolume}. Details for evaluating the constants are
given in Section~\ref{sec:checks}.
\[
\begin{array}{c|cccccc}
t&2.78&2.85&D/2.85&D/2.78&3.17&p\\ \hline
C_{ij}<&0.3300&0.2876&0.2393&0.2040&0.1546&0.0461
\end{array}
\]
For $t\le D/2.78$ use $\max\{F(t),F(B)+F(q)\}=F(t)$.
For the remaining columns use $F(t)+F(q)$.

Suppose first that two disjoint pairs have weight at least $p$,
say $12$ and $34$. At each of $1,2$ the two edges to $3,4$ have
weights $u,v$ with $uv\ge D$ by Corollary~\ref{cor:product}.
Decrease the two lower bounds $u,v$ if necessary until their
product equals $D$, keeping both at least $L$. This is possible
since $L^2<D$. The new bounds are $t,D/t$ with $L\le t\le D/L$.
The two contributions sum to at most $F(t)+F(D/t)$. This function
is convex in $\log t$, so its maximum occurs at an endpoint.
It is less than $0.3300+0.2040=0.5340$. Consequently the total is
less than $2(0.5340)+2(0.0461)<1.242$, contrary to \eqref{eq:loss}.

Now suppose $w_{12},w_{13}\ge p$.
Set $x=w_{14}$, $y=w_{24}$ and $z=w_{34}$, interchanging $2,3$
to arrange $y\le z$. Proposition~\ref{prop:twoends} gives
$w_{23}>2.78$, so
\[
                 C_{14}+C_{24}+C_{34}>1.242-2(0.0461)-0.3300=0.8198 .
\]
If $y\le2.85$, the nearest orbit of label $2$ at cusp $4$ has
separation at least $\sqrt{S/b}/2.85>1.015$ in unit area.
Its covering radius there is at most $0.68$. To verify this last
bound, repeat Lemma~\ref{lem:tight} with $a=1.015$ and $R=0.68$.
The horizontal range has $u<1.252$ and $0.24\le t\le0.80$,
on which the convex bound is less than $0.420$ by its endpoint
values. The vertical range lies in $[1.58,1.975]$, on whose
endpoints $u-\sqrt{a^2-u^{-2}}<R+\sqrt{R^2-u^{-2}}$.
For $u\ge1.58$ we still have
$(u/2)\sqrt{a^2-u^{-2}}>u^{-2}$, so the same vertical triangulation
and concavity argument apply. Consequently
$x\ge p/(b(0.68)^2 y)>3.17$ by measuring to the nearest orbit
of label $1$ at cusp $4$. The three contributions sum to at most
$0.1546+2(0.3300)<0.8198$.

It remains to consider $y\ge2.85$. By Corollary~\ref{cor:product},
$xy,xz\ge D$. For $x\ge D/2.85$ the sum of the three contributions
is at most $0.2393+2(0.2876)<0.8198$. Otherwise
$2.78<x<D/2.85$ and the contributions sum to at most
$F(x)+2F(D/x)$ since all the arguments on the right are at most
$D/2.78$. By convexity in $\log x$ an upper bound is the larger of
$0.3300+2(0.2040)$ and $0.2393+2(0.2876)$. Both are less than
$0.8198$, a contradiction.
\end{proof}

\section{Homology of the four cusp sections}
Recall that we assume $\vol N\le6.095$.

\begin{prop}\label{prop:hom}
All four $B_i$ are Klein bottles. For every pair $i\ne j$ inclusion
induces an isomorphism
\begin{equation}\label{eq:pair}
            H_1(B_i;\FF)\oplus H_1(B_j;\FF)\longrightarrow H_1(N;\FF).
\end{equation}
The orientation character of $\Gamma$ lifts to a homomorphism
$\phi\colon\Gamma\to\ZZ$.
\end{prop}
\begin{proof}
By Proposition~\ref{prop:five} every partition into pairs has
at least one pair of weight less than $p$, hence a generating pair
by Proposition~\ref{prop:area}. Thus $b_1(N;\FF)=4$, since four
generators suffice and there are four cusps.

Write $E_i=H_1(B_i;\FF)$ with its nonsingular intersection form.
The kernel $\mathcal L$ of the map $\bigoplus E_i\to H_1(N;\FF)$
induced by inclusion is a four-dimensional totally isotropic space,
by the exact sequence of the pair and Poincar\'e--Lefschetz duality.
In detail $\mathcal L$ is the Poincar\'e dual on the boundary of the image of
restriction on $H^1$, and products of restricted classes evaluate
trivially on the total boundary. If $i,j$ generate, restriction
of inclusion to $E_i\oplus E_j$ is onto, hence an isomorphism.
Thus $\mathcal L$ projects isomorphically onto the other two summands and
is the graph of an isometry between the two orthogonal sums.
Indeed isotropy forces preservation of the forms, and a map
preserving a nonsingular form is injective. The other two summands
therefore also map isomorphically to $H_1(N;\FF)$. This proves \eqref{eq:pair}.

No torus and Klein bottle can occur together. If they did, group
their summands on one side, so the intersection form there is
$I_2\oplus J$, where $J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
Under the graph isometry from the other side, either one of its
two summands projects isomorphically to each of these first two
summands. A nonzero kernel of either projection would give a nonzero
element of $\mathcal L$ supported in just two summands, contradicting \eqref{eq:pair}.
Its image is therefore the graph of some $A\in\mathrm{GL}_2(\FF)$
with induced form
\[
        I_2+A^t J A=I_2+J.
\]
This is singular, which is impossible. The all-torus case also
cannot occur. If $N$ is nonorientable, torus peripheral subgroups
lie in the proper orientation subgroup, contradicting generation.
If $N$ is orientable then Yoshida's theorem \cite[Theorem~4.3]{Y} gives
$\vol N\ge 2\voct>6.095$.

For each Klein bottle the nonzero torsion class in integral first
homology has order two and reduces to a nonzero element of $E_i$.
Let $h_i$ be its image in $H_1(N;\ZZ)$. Their four reductions are
distinct and nonzero by \eqref{eq:pair}. Thus they span at least three dimensions
over $\FF$ after reduction. As $\chi(N)=0$ and $N$ has a compact core
with nonempty boundary, $b_1(N;\QQ)\ge1$. The structure theorem for
finitely generated abelian groups and $b_1(N;\FF)=4$ now force
$b_1(N;\QQ)=1$ and exactly three cyclic $2$-primary factors,
each of order two. Indeed the element of order two in a cyclic
factor of order at least four and a power of two reduces to zero.
The orientation character vanishes on every $h_i$, since the
torsion generator on a Klein bottle is the transverse translation
in its standard glide reflection presentation. It also vanishes on
odd torsion. The reductions of the $h_i$ span the three-dimensional reduction of
the $2$-primary subgroup. Since this subgroup has exponent two and
is a direct summand, the $h_i$ generate it. Thus the character
factors through the free cyclic quotient,
giving the claimed lift.
\end{proof}

\section{Triangles of shortest arcs}\label{sec:tri}
For each unordered pair $i,j$ select one $\Gamma$-orbit of pairs
of lifts realizing $w_{ij}$. We call it the selected edge of labels
$i,j$. Equivalently this specifies a shortest arc between the two
decorated cusps. Write $\mathcal O_{ij}$ for the resulting orbit
of $j$-centers at $i$. For any three distinct labels $i,j,k$ let
$T_{ijk}$ be the number of $\Gamma$-orbits of triples $(I,J,K)$ of
horoballs of these labels whose three edges are selected. Call such
triples \emph{triangles}. The definition is symmetric in the labels.
It does not require the ideal triangle in the manifold to be embedded.

Fix a representative $(I,J)$ of the selected edge. Its stabilizer is
trivial, so $T_{ijk}$ counts exactly the possible third lifts $K$.
Place $I$ at infinity at height one. With $z_J,z_K$ denoting the
centers on the ideal plane, every such $K$ satisfies
\begin{equation}\label{eq:distance}
       |z_K-z_J|^2=\frac{w_{jk}}{w_{ij}w_{ik}} .
\end{equation}
This is a lower bound on the squared distance from any point of
$\mathcal O_{ij}$ to any point of $\mathcal O_{ik}$. In particular
all the $z_K$ counted here are nearest points to $z_J$ in
$\mathcal O_{ik}$. We only claim this implication, since a nearest
point need not realize the selected edge of labels $j,k$.

At each cusp choose Euclidean coordinates in which the stabilizer
is generated by
\[
       U(x,y)=(x+u,y),\qquad V(x,y)=(-x,y+h),\qquad uh=b.
\]
These are the usual coordinates of a flat Klein bottle, with the
axis of the glide reflection vertical. The translation subgroup has
rectangular periods $u$ and $2h$. An element $U^aV^c$ has zero
class in the mod-$2$ homology of the section precisely when $a,c$
are both even.

\begin{lem}\label{lem:vertical}
Let $(I,J,K)$ and $(I,J,K')$ be distinct triangles with the same
first two lifts. No vertical translation in the stabilizer of $I$
takes $K$ to $K'$.
\end{lem}
\begin{proof}
As both triangles realize the same selected edges, there are elements
$g_i\in\operatorname{Stab}(I)$ and $g_j\in\operatorname{Stab}(J)$
with $g_iK=g_jK=K'$. Indeed the pairs $(I,K)$ and $(I,K')$
represent one selected edge, so an element taking one to the other
must fix $I$. The same argument uses $(J,K)$ and $(J,K')$ at $J$. Then $g_k=g_j^{-1}g_i$ fixes $K$. None is
trivial, for $K\ne K'$ and $\operatorname{Stab}(I,J)=1$.

Suppose $g_i$ is a vertical translation. It is a power of $V^2$ at
$I$, so its mod-$2$ class vanishes. Since $g_i=g_jg_k$,
\eqref{eq:pair} for $j,k$ implies that $g_j$ and $g_k$ have zero
classes in their own peripheral groups. Here and below the different
choices of base paths to a section do not affect homology.

Each of the three elements takes one nearest point in a point orbit
to another nearest point to the same reference point. For $g_i$
use \eqref{eq:distance} at $I$ with reference $J$, and for $g_j$
use it at $J$ with reference $I$. At $K$ the two triangles to compare
are $(I,J,K)$ and $(g_j^{-1}I,J,K)$, the latter obtained by applying
$g_j^{-1}$ to $(I,J,K')$. The reference point is $J$ and
$g_k I=g_j^{-1}I$.

In each of these three coordinate systems the displacement between
two such nearest points has horizontal component of absolute value
at most $u$ and vertical component of absolute value at most $2h$.
Indeed either point is within $u/2$ horizontally and $h$ vertically
of the reference point, by comparison with its translates under
$U$ and $V^2$. An element of zero mod-$2$ class acts by translation
through $(2au,2ch)$ for integers $a,c$. Nontriviality now forces
each of $g_i,g_j,g_k$ to be $V^{\pm2}$ in its own coordinates.
The integral lift $\phi$ of Proposition~\ref{prop:hom} takes an
odd value on every glide reflection $V$. Hence
\[
    2\equiv\phi(g_i)=\phi(g_j)+\phi(g_k)\equiv 2+2\equiv0\pmod 4 ,
\]
a contradiction.
\end{proof}

\begin{lem}\label{lem:radius}
If $T_{ijk}\ge3$, the covering radii of both $\mathcal O_{ij}$
and $\mathcal O_{ik}$ at $I$ are
$\sqrt{w_{jk}/(w_{ij}w_{ik})}$.
\end{lem}
\begin{proof}
Fix $I,J$ as above. At least three distinct centers in
$\mathcal O_{ik}$ realize \eqref{eq:distance}. They lie in the
horizontal rows of Lemma~\ref{lem:flat}, now at area $b$. Rows
of the same parity have identical sets of abscissae. Two of the
centers cannot lie in different rows of the same parity. Indeed
the vertical bound in the preceding proof forces such rows to
be exactly $2h$ apart, with $z_J$ at midpoint height. Equal
abscissae are excluded by Lemma~\ref{lem:vertical}. For unequal
abscissae they must be horizontally $u$ apart, both at horizontal
distance $u/2$ from $z_J$. The intervening row then has a point at
distance at most $u/2$ from $z_J$, strictly closer.

There are thus at most two occupied rows, necessarily consecutive.
Each has at most two nearest points. One row has two, and $z_J$
is horizontally midway between them. Choose the two points to
be $(0,0),(u,0)$ and take the second row at height $h$. A nearest
point on that row is at abscissa $d$ or $u-d$, where $d\in[0,u/2]$
is the reduced offset. Thus $z_J$ is a circumcenter with squared
radius
\[
               \frac{u^2}{4}+\frac{(h^2-d(u-d))^2}{4h^2}.
\]
Every horizontal strip can be triangulated by congruent copies of
this triangle. Disks of this radius about the vertices cover each
triangle, regardless of whether the circumcenter lies inside.
The radius therefore bounds the covering radius from above, and
the distance at $z_J$ realizes this bound (Figure~\ref{fig:rows}).
This proves the assertion for $\mathcal O_{ik}$. Interchange $j,k$
for the other assertion.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.24cm,y=1.24cm,font=\small]
\begin{scope}
\foreach \y in {0,1,2} {\draw[gray!50] (-.72,\y)--(2.73,\y);}
\draw[densely dashed,gray] (0,0)--(2,2);
\draw[teal,very thick] (.35,1)--(1,1);
\foreach \x in {0,2} {\foreach \y in {0,2} {\fill (\x,\y) circle (1.6pt);}}
\fill (.35,1) circle (1.6pt); \fill (2.35,1) circle (1.6pt);
\fill[teal] (1,1) circle (2pt) node[above left] {$z_J$};
\node[below] at (0,0) {$z_K$};
\node[above] at (2,2) {$z_{K'}$};
\draw[<->] (-.47,0)--(-.47,2) node[midway,left] {$2h$};
\end{scope}
\begin{scope}[xshift=6.75cm]
\pgfmathsetmacro{\cy}{(1.8*1.8-.7*1.3)/3.6}
\pgfmathsetmacro{\rr}{sqrt(1+\cy*\cy)}
\foreach \y in {0,1.8} {\draw[gray!50] (-.85,\y)--(2.94,\y);}
\fill[teal!9] (0,0)--(2,0)--(.7,1.8)--cycle;
\draw[gray] (0,0)--(2,0)--(.7,1.8)--cycle;
\draw[teal] (1,\cy) circle[radius=\rr];
\draw[dashed] (1,0)--(1,\cy)--(.7,1.8);
\draw[dashed] (.7,1.8)--(.7,0);
\foreach \x in {0,2} {\fill (\x,0) circle (1.6pt);}
\foreach \x in {.7,2.7} {\fill (\x,1.8) circle (1.6pt);}
\fill[teal] (1,\cy) circle (2pt) node[right] {$z_J$};
\draw[densely dotted] (0,0)--(0,-.65) (.7,0)--(.7,-.65);
\draw[<->] (0,-.65)--(.7,-.65) node[midway,below] {$d$};
\draw[<->] (-.52,0)--(-.52,1.8) node[midway,left] {$h$};
\end{scope}
\end{tikzpicture}
\caption{On the left the intervening row supplies a strictly closer
point if the proposed nearest points lie diagonally across a period
rectangle. On the right three nearest points on consecutive rows
determine the covering radius. Black points belong to $\mathcal O_{ik}$.}
\label{fig:rows}
\end{figure}

\begin{prop}\label{prop:rigid}
If $T_{ijk}\ge3$ for one triple, then $w_{rs}=3$ for every
$r\ne s$.
\end{prop}
\begin{proof}
Let $\ell$ be the fourth label. At $I$, take a point of
$\mathcal O_{i\ell}$ and measure its distance to $\mathcal O_{ij}$.
At $J$ use $\mathcal O_{j\ell}$ and $\mathcal O_{ji}$ instead.
By Lemma~\ref{lem:radius} we have
\[
  \frac{w_{j\ell}}{w_{ij}w_{i\ell}}
       \le \frac{w_{jk}}{w_{ij}w_{ik}},\qquad
  \frac{w_{i\ell}}{w_{ij}w_{j\ell}}
       \le \frac{w_{ik}}{w_{ij}w_{jk}}.
\]
Multiplying the two inequalities gives equality. Hence both are equalities.
Permuting the triangle labels gives
\begin{equation}\label{eq:opposite}
       w_{ij}w_{k\ell}=w_{ik}w_{j\ell}=w_{i\ell}w_{jk}.
\end{equation}
By \eqref{eq:opposite}, $a_r=w_{rs}w_{rt}/w_{st}$ is independent of the choice
of distinct $s,t$ different from $r$, and $a_ra_s=w_{rs}^2$.
Choose $s,t$ so that both incident pairs at $r$ are short, using
Proposition~\ref{prop:five}. Then
\[
                 a_r<p^2/L<S\le s_r .
\]
Thus \eqref{eq:packing} holds with equality for every distinct pair
and strict inequality for every self-pair.

Normalize the rescaled lift of $i$ to height one at infinity.
This multiplies all horizontal coordinates by $\sqrt{a_i}$.
A neighbor of label $j$ in the chosen orbit now has diameter
$\sqrt{a_i a_j}/w_{ij}=1$. Each selected neighbor orbit thus
consists of centers of diameter-one
horoballs, and the union of the three orbits has separation at least
one. We keep the notation $\mathcal O_{ij}$ for these rescaled
orbits. By Lemma~\ref{lem:radius} the covering radius of
$\mathcal O_{ij}$ is precisely
\[
             \sqrt{a_i}\sqrt{\frac{w_{jk}}{w_{ij}w_{ik}}}=1 .
\]

Every point of $\mathcal O_{ik}$ or $\mathcal O_{i\ell}$ is therefore
at distance exactly one from $\mathcal O_{ij}$. Every such point
is a vertex of its Voronoi diagram. In fact an interior point of
a cell cannot maximize the distance, and on an open Voronoi edge
the squared distance is strictly convex. The diagram has one face
orbit and at most two vertex orbits. To see this, count per
fundamental domain on a large translation cover. If $v,e$ are the
vertex and edge counts per original domain, then $v-e+1=0$
and $3v\le2e$. Thus the two distinct orbits just found exhaust
the vertices, $v=2$, $e=3$, and every vertex is trivalent.
By transitivity every cell has six sides.

The six vertices of each cell lie on the unit circle about its
center. They are pairwise at distance at least one, since they
belong to the other two selected orbits. Each of the six angular
gaps is thus at least $\pi/3$, so the cell is a regular hexagon.
Its area is $3b$. Since the cell has area $a_i b$, we have $a_i=3$.
The same argument with the vertices of the original triangle
permuted gives $a_j=a_k=3$.

To include the fourth cusp, fix a point of $\mathcal O_{i\ell}$.
At this trivalent vertex there are three centers of
$\mathcal O_{ij}$ at distance one. Each gives a tangency of labels
$j,\ell$, necessarily realizing the minimum weight since
$a_j a_\ell=w_{j\ell}^2$. Moreover
\[
          w_{j\ell}<\sqrt{3p^2/L}<q .
\]
By Lemma~\ref{lem:fourvolume} there is only one orbit realizing this
weight. Thus all three tangencies belong to the selected edge.
Fixing the lifts of $i,\ell$ gives $T_{ij\ell}\ge3$.
Apply the same cell argument at $\ell$ to obtain $a_\ell=3$.
Here the packing is unchanged since its parameters are determined
by the weights through \eqref{eq:opposite}. This proves the claim.
\end{proof}

\section{Forcing three realizations}\label{sec:disk}
We now prove that some $T_{ijk}$ is at least three. The argument
compares two different uses of the same weights. The volume bound
\eqref{eq:loss} requires a large sum of the contributions $C_{ij}$.
Shorter weights also increase the areas of disks on the sections.
If every $T_{ijk}$ is at most two, the intersections of these disks
are too small for them to fit.

Put
\[
   Q=4.067,\qquad K_0=\pi Q/4,\qquad X=L^{-2}.
\]
For $t>0$ set
\[
 J(t)=
 \begin{cases}
  \tfrac12\bigl(W\arccos\sqrt{t/W}-\sqrt{t(W-t)}\bigr)& t<W,\\
  0 & t\ge W,
 \end{cases}
 \qquad H(t)=J(t)+\mathbf1_{\{t>B\}}J(q).
\]
Here $J(t)$ is the area common to two disks of radius $\sqrt W/2$
with centers $\sqrt t$ apart. In particular $J$ is nonincreasing.
Write $x_{ij}=w_{ij}^{-2}$ and $H_{ij}=H(w_{ij})$.

\begin{lem}\label{lem:disks}
Suppose $T_{ijk}\le2$ for all triples. At a cusp $i$ with all three incident
pairs short, one has
\begin{equation}\label{eq:disk}
   b\ \ge\ K_0\sum_{j\ne i} x_{ij}
       -\sum_{\substack{j<k\\j,k\ne i}} H_{jk}(x_{ij}+x_{ik}).
\end{equation}
\end{lem}
\begin{proof}
For each $j\ne i$ center disks of radius $\sqrt Q/(2w_{ij})$ at
the points of $\mathcal O_{ij}$. Within this orbit the disks are
disjoint since their centers have separation at least
$\sqrt S/w_{ij}$ and $S>Q$. The area per fundamental domain for
this family is $K_0x_{ij}$.

Fix two labels $j,k$ different from $i$, and put $u=w_{ij}$,
$v=w_{ik}$, ordering them so $u\ge v$. If their centers come from
finite horoballs of mutual weight $z$, the distance between centers
is $\sqrt{z/(uv)}$. An intersection of positive area requires
\begin{equation}\label{eq:cut}
 z< Q\frac{(u+v)^2}{4uv}
 \ \le\ Q\frac{(p+L)^2}{4pL}< W ,
\end{equation}
since $1\le u/v\le p/L$. The intersection has area at most
$J(z)/(uv)$. In fact replacing the two radii by their average cannot
decrease the intersection. To see this, take slices parallel to the line
of centers at height $y$ from it. When both slices exist, the sum of
their half-lengths is at most the sum for the averaged radii, by
concavity of $r\mapsto\sqrt{r^2-y^2}$ on $r\ge |y|$. The intersection
length is bounded by the positive part of the difference between this sum
and the center distance, with equality for equal radii. At other heights the original
intersection is empty. By \eqref{eq:cut} the averaged radius can be
increased to $\sqrt W/(2\sqrt{uv})$. Scaling gives the claim.

Fix the $j$-center. The $k$-centers giving intersections are in a disk
of radius $R=\sqrt{W/(uv)}$, and their separation is at least
\[
      \sqrt S/v\ \ge\ \sqrt{S/W}\, R > 1.32 R .
\]
There are at most four. Indeed among five points two would subtend
an angle at most $2\pi/5$ and their distance would be at most
$\max(1,2\sin(\pi/5))R<1.32R$, by maximizing over the two radial
coordinates. A point at the center would already exclude all others.
Since the stabilizer of a $j$-center in the cusp group is trivial,
this counts intersection orbits exactly. In particular when the
edge of labels $j,k$ is selected, fixing this $j$-center fixes the
whole edge of labels $i,j$ upstairs. Each such $k$-center is then
one of the third lifts in the definition of $T_{ijk}$.

At most two of these intersections use the selected $jk$ edge,
by the definition of $T_{ijk}$. Each contributes at most
$J(w_{jk})/(uv)$. By Lemma~\ref{lem:fourvolume} all others have
$z\ge\max(q,w_{jk})$ and none occurs if $w_{jk}\le B$.
In an ordering with selected intersections first, use the bound
$J(w_{jk})/(uv)$ for up to the first two terms, whether selected
or not. Any remaining terms, at most two in number, are bounded
by $J(q)/(uv)$ each and can occur only if $w_{jk}>B$. The total intersection area per fundamental domain for
these two labels is therefore at most
\[
              \frac{2H_{jk}}{uv}\le H_{jk}(x_{ij}+x_{ik}).
\]
The sum of the disk areas minus all pairwise intersections bounds
the union area from below, even at multiple intersections. Integrate
this pointwise inequality over a fundamental domain, unfolding each
orbit to the plane. The union contributes at most $b$. This proves
\eqref{eq:disk}.
\end{proof}

\subsection{Three one-variable inequalities}
Put
\[
             d_*=0.0624,\qquad M=0.2913,\qquad h_*=0.0945 .
\]
For $L\le t\le p$ we have $d_*\le H(t)\le M$, and for $t\ge p$
we have $H(t)\le h_*$. Indeed $J(p)>0.0624$,
$J(p)+J(q)<0.0945$, $J(L)<0.2913$ and $J(B)+J(q)<0.2138$.

\begin{lem}\label{lem:arithmetic}
For $L\le t\le p$, writing $x=t^{-2}$, one has
\begin{align*}
  A_0(t)&=2K_0x-4XH(t)+4d_*(X-x)-0.8E(t)>0.4119,\\
  A_1(t)&=(2K_0-4M)x-0.5E(t)>0.373,\\
  A_2(t)&=(K_0-h_*)x-XH(t)-0.5E(t)>0.198 .
\end{align*}
\end{lem}
\begin{proof}
On each side of $B$ the expressions have the form
$A(t)=a/t^2-\beta J(t)-\lambda F(t)+c$, where the pairs
$(\beta,\lambda)$ are $(4X,0.8),(0,0.5),(X,0.5)$, respectively.
Differentiating gives
\begin{align*}
 t^3 A'(t)&=-2a+\tfrac{\beta}{2}t^{5/2}\sqrt{W-t}
                    +\lambda p\,t(W-t),\\
 (t^3A'(t))'&=\frac{\beta}{4}\frac{t^{3/2}(5W-6t)}{\sqrt{W-t}}
                    +\lambda p(W-2t).
\end{align*}
The last expression is negative. For $t\ge3.45$ this follows from
$5W-6t\le0$. Below $3.45$ it is bounded above by
\[
  \frac{\beta}{4}\frac{3.45^{3/2}(5W-6L)}{\sqrt{0.69}}
        -1.42\lambda p
    < 31.1\frac{\beta}{4}-1.42\lambda p\le 0
\]
when $\beta>0$, and negativity is immediate for $\beta=0$.
Thus $A'$ can only change sign from positive to negative.
The jump at $B$ is downward from the value at $B$ to the right
limit. It is enough to check the following strict lower bounds.
\[
\begin{array}{c|ccc}
   & L & B^+ & p\\ \hline
 A_0 &0.41191&0.41360&0.41309\\
 A_1 &0.51085&0.44942&0.37389\\
 A_2 &0.19841&0.20432&0.20031
\end{array}\qedhere
\]
\end{proof}

\subsection{Verification of the constants}\label{sec:checks}
Here are details for reproducing the estimates with rational
bounds. The intervals enclosing the function values below have width $10^{-8}$.
Each displayed entry is a lower endpoint. Only the indicated values
are needed.
\[
\begin{array}{c|cc}
 t&F(t)&J(t)\\ \hline
 L&0.32998006&0.29120295\\
 2.85&0.28750455&\\
 D/2.85&0.23922648&\\
 D/L&0.20395077&\\
 B&0.15794019&0.18177685\\
 3.17&0.14158333&\\
 p&0.03310527&0.06248094\\
 q&0.01293100&0.03194263
\end{array}
\]
For example, the upper endpoints for $F(L),J(L)$ give
$A_0(L)>2K_0X-4X(0.29120296)-0.8(0.32998007)>0.41191$.
For the $B^+$ column add $F(q),J(q)$ to $F(B),J(B)$ before
substitution. To verify the table use
$3.141592653589793<\pi<3.141592653589794$ and enclose square roots
by squaring rational endpoints at $15$ decimal places. For $r>1$ use
\[
 y=\frac{r-1}{r+1},\qquad
 0<\log r-2\sum_{\nu=0}^{15}\frac{y^{2\nu+1}}{2\nu+1}
   \le\frac{2y^{33}}{33(1-y^2)}.
\]
For the angle in $J(t)$, take $z=\sqrt{(W-t)/t}<0.70$ and use
$\arccos\sqrt{t/W}=\arctan z$. The alternating sums through
$\nu=39$ and $\nu=40$ of $(-1)^\nu z^{2\nu+1}/(2\nu+1)$ bound it
from below and above. The same series and Machin's formula
$\pi/4=4\arctan(1/5)-\arctan(1/239)$ suffice for the stated
bounds on $\pi$.

For completeness the ideal tetrahedron volume formula \cite{Rat}
and the sine product give
\[
 \vthree=-3\int_0^{\pi/3}\log(2\sin t)\,dt
 =\pi\left(1-\log(2\pi/3)+
       \sum_{\nu=1}^\infty\frac{\zeta(2\nu)}{\nu(2\nu+1)9^\nu}\right).
\]
Use $\pi^2/6,\pi^4/90,\pi^6/945,\pi^8/9450$ for the first four
zeta values. Bounding the remaining ones by $2$ bounds the tail
inside the parentheses by $2/(55\cdot 9^5(1-1/9))$ and gives
$\vthree<1.01495$.

\subsection{Summing over the sections}
\begin{prop}\label{prop:three}
Some $T_{ijk}$ is at least three.
\end{prop}
\begin{proof}
Suppose otherwise. We use edge subscripts $e=ij$ and call edges
adjacent if they share exactly one endpoint. By
Proposition~\ref{prop:five} either all six pairs are short or just
one fails to be short.

If all are short, sum \eqref{eq:disk} over the four cusps. Each
$x_e$ occurs twice in the positive part. For every ordered pair of
adjacent edges $e,f$, the term $H_e x_f$ occurs once in the
subtracted part, at the endpoint of $f$ outside $e$. Since
$H_e\ge d_*$ and $x_f\le X$,
\[
                H_e x_f\le X H_e-d_*(X-x_f).
\]
Each edge has four adjacent edges, so Lemma~\ref{lem:arithmetic},
$E(w_e)\ge C_e$ and \eqref{eq:loss} give
\begin{align*}
  4b &\ge\sum_e\bigl(2K_0x_e-4XH_e+4d_*(X-x_e)\bigr)\\
     &> 6(0.4119)+0.8(1.242)=3.465>4b ,
\end{align*}
a contradiction.

Otherwise let $12$ be the exceptional pair and set
$\mathcal S=\{13,14,23,24\}$. Sum \eqref{eq:disk} only at $3,4$.
The terms subtracted are exactly
\[
   H_{12}\sum_{e\in\mathcal S}x_e
   +x_{34}\sum_{e\in\mathcal S}H_e
   +H_{14}x_{13}+H_{24}x_{23}+H_{13}x_{14}+H_{23}x_{24}.
\]
Use $H_{12}\le h_*$, $H_e\le M$ for $e\in\mathcal S$, and
$x_e\le X$ in the last four products. We obtain
\begin{align*}
  2b&\ge(2K_0-4M)x_{34}
          +\sum_{e\in\mathcal S}\bigl((K_0-h_*)x_e-XH_e\bigr)\\
    &>0.373+4(0.198)+0.5(1.242-0.0461)=1.76295>2b.
\end{align*}
Here we used the bounds for $A_1,A_2$ and $C_{12}<0.0461$ from
the proof of Proposition~\ref{prop:five}. Both alternatives are
impossible.
\end{proof}

\section{The regular decomposition and the volume gap}\label{sec:end}
\begin{proof}[The four-cusp part of Theorem~\ref{thm:main}]
Assume $\vol N\le6.095$. Propositions~\ref{prop:three}
and~\ref{prop:rigid} give a packing with all four
sections of area $3b$ and all distinct pairs tangent. Thus
\eqref{eq:density} gives $\vol N\ge6\vthree$. At each lift,
placed at height one at infinity, the tangent horoballs have diameter
one. Their centers are separated by at least one and include at least
three orbits per area $3b$. By equality in planar packing there are
exactly three orbits forming a unit triangular lattice.

Adjacent lattice points cannot have the same cusp label, since
that would give self-tangency at area $3b$. Thus every elementary
triangle displays all three other labels. Its vertices correspond
to mutually tangent horoballs, as the sides have length one.

Each elementary triangle together with its cusp at infinity gives
a regular ideal tetrahedron. Intrinsically these are exactly the
quadruples of mutually tangent horoballs. To see directly that they
tile, start with one such tetrahedron. Across any face, viewed with
one vertex at infinity, the other two vertices of that face give a
unit lattice edge. The two incident triangles give exactly the
tetrahedron and its reflection in the face. Continuing across faces
therefore gives the regular ideal tetrahedral tessellation of
$\HH^3$, by the reflection theorem for the Coxeter simplex with
angles $\pi/3$ \cite{Rat}. No additional tetrahedron of this form
is needed. In fact all decorated horoballs belong to this tessellation.
The selected horoballs on its vertices already have cusp sections
given by the full unit triangular lattices. To verify exhaustion,
consider another horoball in the packing and a point in its interior.
In a regular ideal tetrahedron the part outside the four open
corner horoballs is compact. Thus every point outside the tessellation
horoballs is within a uniform distance of one of them. A further
horoball disjoint in its interior would contain points arbitrarily
far from all of them, a contradiction. At any vertex the lattice
of the tessellation already fills the link, so its incident
tetrahedra exhaust all mutually tangent quadruples there.
Consequently the tessellation is $\Gamma$-invariant. Its quotient
is a union of whole tetrahedra. Indeed the stabilizer of each
tetrahedron is trivial, since a symmetry preserving it permutes
its vertices and $\Gamma$ is torsion-free. Thus $\vol N/\vthree$
is an integer. As $6\vthree\le\vol N\le6.095<7\vthree$, there are
exactly six tetrahedra.

Here is a direct uniqueness argument, in agreement with
\cite[Theorem~5.2]{AS}. The four cusp colors distinguish the four
vertices in each tetrahedron. Each face pairing matches colors, so
each omitted color gives a perfect matching on the six tetrahedra.
A face cannot be paired to itself by a color-preserving map.
Two matchings cannot share an edge since that would give a valence
two edge in the triangulation. Adding the unused matching gives
a factorization of the complete graph on six vertices. This
factorization is unique up to relabeling, even with the unused
matching distinguished. Indeed fix that matching and a second one,
whose union is an alternating hexagon. Each remaining edge is a
diameter or a side of one of the two triangles on alternate vertices.
Each remaining matching must use an odd number of diameters, so
uses exactly one. Its other edges are then forced. This determines
the colored gluing up to renaming the cusps. Thus $N$ is isometric
to $N_*$, which realizes the bound by Section~\ref{sec:example}.
\end{proof}

\section{The unrestricted upper bound}\label{upper}
For completeness we give a construction for every $n\ge3$.
Color the faces of a regular ideal octahedron alternately white
and black. Label the white faces $1,2,3,4$ and give each black
face the label of the opposite white face. Pair black faces
$1$ to $2$ and $3$ to $4$ by the restrictions of the octahedral
symmetry inducing $(12)(34)$ on the white faces. The remaining
boundary consists of two totally geodesic thrice-punctured spheres,
one for each pair of white triangles. Indeed the three edges of
each white triangle are identified with the corresponding edges
of its partner and the dihedral angles add to $\pi$.

Label each ideal vertex by the two incident white faces. At $12$
and $34$ the opposite black sides of a square link are paired with
the white sides interchanged, giving a M\"obius band in each case.
The pairs $\{13,24\}$ and $\{14,23\}$ give annuli joining the two
boundary components. Place $n-2$ copies in a cycle. At each seam
match the punctures adjacent to the M\"obius bands and match like
annulus labels. These permutations are realized by isometries of
thrice-punctured spheres. The gluings preserve small horocycles
of a common length, so the flat cusp sections close up and the
metric is complete. There is one Klein bottle cusp at each seam
and one cusp for each of the two annulus labels. This gives
$n$ cusps and volume $(n-2)\voct$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The three- and four-cusp assertions were proved above. For $n\ge5$,
sum Theorem~\ref{thm:general} and apply Theorem~\ref{thm:odd}
when $n$ is odd. The construction gives the opposite bound.
\end{proof}

\section{The orientable octahedral inequality}\label{oct}
For the rest of the paper manifolds are connected and orientable,
with complete hyperbolic metrics of curvature $-1$ and finite volume.
Boundary, when present, is totally geodesic unless the setting is
explicitly topological. A pant is a thrice-punctured sphere.
Recall that $n(M)$ counts torus cusps. For a manifold without
boundary put $q(M)=\vol M/n(M)$ when $n(M)>0$.
We now study the orientable limit in Agol's conjecture
\cite[Conjecture~4.1]{Ag2}.
Our comparison, Theorem~\ref{global}, gives
existence of the limit. Theorem~\ref{final} expresses it in terms of
a single type of piece with two boundary pants. Its proof uses
only a fixed-size smearing estimate before passage to the limit.

Let $\HHs$ consist of the cusped manifolds without boundary that
contain an embedded, closed, nonseparating, incompressible orientable
surface of genus two. The test in this part of the paper is
\begin{equation*}\tag{T}\label{test}
                      q(M)\ge\voct\quad(M\in\HHs).
\end{equation*}
Agol's conjecture implies \eqref{test}. Indeed, the integral character
dual to the surface is onto and vanishes on every cusp group.
The cyclic cover of degree $m$ has $mn(M)$ cusps and volume
$m\vol M$. A single violation of \eqref{test} therefore contradicts
the conjectured limit. In this cover the $m$ lifts of the surface
are disjoint but homologous. Their number divided by the cusp
count is exactly $1/n(M)$.

\begin{thm}\label{dense}
Let $M$ have $n$ cusps and no boundary. Suppose it contains $k\ge1$
pairwise disjoint embedded closed orientable totally geodesic surfaces
of genus two. Then
\[
                \vol M>9.57k+1.316n .
\]
In particular $\vol M>n\voct$ if $4k\ge n$. The same conclusions
hold for incompressible surfaces of the indicated topological type
if every component cut out by them admits a finite-volume hyperbolic
metric with totally geodesic boundary.
\end{thm}

For a different restriction, fix $\sigma=0.104$. A subscript $s$
on a class requires $\sys>s$, including closed geodesics in boundary
components. Define the following classes.
\begin{itemize}
\item $\PPs$ consists of manifolds with boundary two pants and with
three annular cusps. One annulus joins the pants and each pant has one
returning annulus. Write $h=h(P)$ for the number of
additional torus cusps and put $p(P)=\vol P/(h+1)$.
\item $\GGs$ consists of the members of $\HHs_\sigma$ with a
nonseparating totally geodesic copy of the particular closed genus-two
surface $S_*$ constructed in Section~\ref{cap}. Its normal collar of
half-width $1.19$ must be embedded.
\end{itemize}
\begin{thm}\label{reduce}
The following infima agree.
\[
 \inf_{\HHs}q=\inf_{\HHs_{\sigma}}q=\inf_{\GGs}q
             =\inf_{\PPs}p=\inf_{\PPs_\sigma}p .
\]
In $\GGs$ one can require any prescribed finite number of copies of
$S_*$ with disjoint collars of this width and connected complement.
In $\PPs_\sigma$ one can impose any fixed lower bound on $h$.
\end{thm}
In particular, the test even with the systole restriction $\sigma$
is equivalent to
\begin{equation*}\tag{P}\label{relative}
             \vol P\ge(h+1)\voct \qquad(P\in\PPs_\sigma).
\end{equation*}
A violation must have $h\ge2$. For $h=0$ this follows from
Miyamoto's theorem \cite{Miy}, and for $h=1$ from the bound
for three annular cusps and at least four cusps in total
\cite[Lemma~3.2 and Theorem~4.1]{Y}, as stated in \cite[Theorem~2.7]{Z}. The first bound is sharp, as the
one-octahedron example below shows.

\begin{cor}\label{linear}
If \eqref{test} fails, there are constants $\eta,\delta>0$ and a
sequence in $\GGs$ with $n\to\infty$, $q\le\voct-\eta$, and
$k\ge\delta n$ disjoint copies as in Theorem~\ref{reduce} with
connected complement. The chosen systems can have $k/n$ tending
to an arbitrarily small positive number.
\end{cor}
The issue for this approach is how large a density can be forced.
For $k$ such copies with disjoint collars, the collars alone give
\[
  \vol M\ \ge\ 8\pi k\int_0^{1.19}\cosh^2s\,ds
                   >48.60 k .
\]
Taking account of cusp overlap improves this criterion to
$17k\ge n$ in Proposition~\ref{wide}.
Neither the ordinary cyclic cover nor the construction below
gives this density in general.

\section{Short geodesics and pants}\label{short}
Gluings of pants below use orientation-reversing isometries for the
induced boundary orientations. Any prescribed matching of the three
punctures is possible. Small horocycles of the same length on all the
ends match, so the Euclidean annuli glue completely and any closed
section is a torus. This gives complete metrics and additive volumes.

\begin{lem}\label{tube}
In a manifold without boundary, a primitive closed geodesic of
length $s\le\sigma$ has an embedded tube of radius $1.03$ and
misses every embedded geodesic pant. Drilling it produces a
hyperbolic manifold of volume less than the original volume plus $0.22$.
\end{lem}
\begin{proof}
For the initial maximal tube radius $R_0$ use Meyerhoff's theorem
\cite[p.~1046]{Meyerhoff}. With $\kappa=\cosh\sqrt{4\pi s/\sqrt3}-1$
it gives an embedded tube and
\[
 \sinh^2 R_0\ge\frac12
       \left(\frac{\sqrt{1-2\kappa}}{\kappa}-1\right),\qquad
          \kappa<0.4016,\quad R_0>0.22 .
\]
The area estimate of Hodgson and Kerckhoff in the form
\cite[Theorem~4.21]{FPS} gives
\[
     2\pi s\ge H(R_0), \qquad H(x)=3.3957\tanh x/\cosh(2x).
\]
This function has just one critical point on the positive axis,
a maximum. Both $H(0.22)$ and $H(1.03)$ exceed $2\pi\sigma$.
Hence $R_0>1.03$. This uses the area estimate before applying
the deformation theorem, so an initial numerical test on rotation
angles is unnecessary. Since $s<0.15601$ and $R_0>0.531$, the
drilling deformation of Futer, Purcell and Schleimer
\cite[Theorem~5.14]{FPS} gives a tube of radius greater than $1.03$
throughout, by the decreasing branch of $H$.
For cone angle
$\alpha$ put $t=\alpha^2$ and $u(t)=\alpha/\ell(\alpha)$, where
$\ell(\alpha)$ denotes the singular length. As $\tanh(1.03)>0.77$,
the differential inequality \cite[Lemma~6.9]{FPS} gives
\[
  u(t)\ge\frac{2\pi}s-4\pi^2
       \frac{(1+0.77^2)^2}{6.7914(0.77)^3(3-0.77^2)}
       >\frac{2\pi}s-14 .
\]
By the Schl\"afli formula \cite{HK} the increase in volume is
$\frac14\int_0^{4\pi^2}dt/u(t)<\pi^2/(2\pi/\sigma-14)<0.22$.

Here is a direct bound for the intrinsic injectivity radius anywhere
on a pant. Split it into two ideal triangles with corresponding edges
identified without shear. In the triangle with vertices $0,1,\infty$
use the mutually tangent horoballs with horizontal one at height one.
The exponential of signed distance to the nearest horoball at $x+iy$
is
\[
 \min\{1/y,(x^2+y^2)/y,((1-x)^2+y^2)/y\}\le2/\sqrt3 .
\]
For $y\ge\sqrt3/2$ use the first term. Otherwise by symmetry take
$x\le1/2$. Then $y\ge\sqrt{x(1-x)}\ge x$, and the second term
increases with $y$ up to $\sqrt3/2$. Since the horocycle lengths
on the pant are two, the parabolic displacement formula bounds the
injectivity radius by $\operatorname{arsinh}(2/\sqrt3)<1$.

If the geodesic met the pant transversely, take a lift of the
intersection on an axis and the lifted plane there. The open planar
disk of radius $1.03$ at the intersection lies in the lifted tube.
Any deck transformation taking this disk to a disk meeting it
must stabilize the axis by tube embeddedness and the plane by
pant embeddedness. It fixes their unique intersection and is trivial.
This contradicts the radius bound. Containment is impossible
because a pant has no simple closed geodesic.
\end{proof}

\begin{lem}\label{drill}
For every $P\in\PPs$ there is a $P'\in\PPs_\sigma$ with
$p(P')\le p(P)$.
\end{lem}
\begin{proof}
Glue the two pants of $P$ together, matching the joining punctures
and the two pairs of returning punctures. This gives a manifold $N$
of the same volume with $h+2$ cusps. If $P$ has a closed geodesic
of length at most $\sigma$, its primitive image in $N$ misses the
seam by Lemma~\ref{tube}. Drill it. The seam remains incompressible
since its group injects even after filling back. By Adams'
theorem \cite[Theorem~3.1]{SolAd} it is isotopic to a geodesic pant.
Cutting recovers the same annular incidence and one more torus cusp.
The cost is less than $0.22$. By Adams' volume bound \cite{Ad} we
have $\vol P=\vol N\ge(h+2)\vthree$, so the ratio strictly decreases.
Iteration terminates, since $j$ drillings would give
$(h+2+j)\vthree\le\vol P+0.22j$.
\end{proof}

\section{A fixed block with two closed boundary components}\label{cap}
We give coordinates in order to control both the collar and the
systole after gluing. The construction is independent of the
manifold to which the block will be attached.

\begin{lem}\label{caplemma}
There is a finite-volume block $X$ with two isometric closed genus-two
boundary components $S_*$, four boundary pants, six annular cusps and
eight torus cusps. The two $S_*$ have disjoint inward collars of
width $1.19$ missing the pants. The double $DX$ along all boundary
surfaces has systole greater than $0.6$.
\end{lem}
\begin{proof}
Put $\theta=\pi/5$, $c=\cos\theta$, $d=(\cos(2\theta))^{-1/2}$,
$r=\sqrt{d^2-1}$ and $R=d+r$. In upper half-space with horizontal
coordinate $z\in\CC$ and height $t$, take the region $C$ inside
the hemisphere $U$ and outside the other hemispheres in this table.
Indices are taken modulo five.
\[
\begin{array}{ccc}
\toprule
\text{face}&\text{center}&\text{radius}\\
\midrule
D&0&1\\
A_j&d\exp(2j\mathrm i\theta)&r\\
B_j&(R/c)\exp((2j+1)\mathrm i\theta)&R\tan\theta\\
U&0&R\\
\bottomrule
\end{array}
\]
To check the faces set $u=|z|^2+t^2$. In $1\le u\le R^2$ the
other inequalities become
\[
 \Re(e^{-2j\mathrm i\theta}z)\le a=\frac{u+1}{2d},
 \qquad
 \Re(e^{-(2j+1)\mathrm i\theta}z)\le b=\frac{c(u+R^2)}{2R}.
\]
The ratio $b/a$ decreases strictly from $cd^2>1/c$ to $c$.
Thus the horizontal sections in these affine coordinates start
with a pentagon bounded by the $A_j$, become alternating decagons
when $b/a$ passes $1/c$, and end with the $B_j$ pentagon. The
vertex incidences are
\[
 (D,A_j,A_{j+1}),\quad(A_j,A_{j+1},B_j),\quad
 (U,A_j,B_{j-1},B_j).
\]
In the first two triples all planes are pairwise orthogonal by
the center and radius formulas. Their spacelike unit normals
therefore span a positive definite three-space, so each triple
has a finite intersection. The last vertices have $z=R e^{2j\mathrm
i\theta}$ and $t=0$. Convexity of $u\ge|z|^2$ now verifies that
the entire affine polytope lies in the model, with only these five
ideal vertices. All edges have right angle and the ideal links
are rectangles. For clarity the only tangent pairs are $U,A_j$
and $B_{j-1},B_j$. For disjoint planes at positive distance $l$
the same formulas give, with $\varphi=(1+\sqrt5)/2$,
\[
\begin{array}{c|ccccc}
\text{pair}& D,U&D,B_j&A_j,A_{j+2}& B_j,B_{j+2}
 &A_j,B_i\ (i\ne j,j-1)\\ \hline
\cosh l &d&\varphi^{3/2}&\varphi&\varphi^3&\ge\sqrt2\,\varphi .
\end{array}
\]
Indeed for centers $p,q$ and radii $a',b'$ the expression is
$\big||p-q|^2-(a')^2-(b')^2\big|/(2a'b')$.

Label sixteen copies by $\FF^4$ with standard basis $e_i$. Leave
$D,B_0$ free. Identify equal faces by the identity between copies
whose labels differ by the face color, using
\[
 (A_0,A_1,A_2,A_3,A_4)=(e_1,e_2,e_3,e_1,e_2),\qquad
 U=e_1,\qquad B_1=B_2=B_3=B_4=e_4 .
\]
The colors span, and the parity of the coordinate sum alternates
the orientations. Along an edge the glued colors are independent,
as are those at each finite vertex. The right angles thus give
smooth interior or boundary charts. At ideal vertices the rectangles
join to flat tori or annuli, giving complete ends. In order
$j=0,\ldots,4$ the ranks of the colors on the glued sides of the
links are $2,3,3,2,3$. The first two types meet $B_0$ and give
$4+2$ annuli. The other three give $2+4+2$ tori.

The $D$ faces have adjacent colors spanning a three-space, so give
two identical surfaces of eight regular right-angled pentagons each.
Each surface has area $4\pi$ and genus two. This defines $S_*$.
The $B_0$ faces are triangles with two ideal corners and a right
angle. Their neighboring colors are $e_1,e_2,e_1$. Each of the
four components has area $2\pi$, with two ends over the corner
with equal colors and one over the other ideal corner. These are
the required pants. In each pentagon, normals to $D$ stay between
the perpendicular side planes $A_j$ and cannot reach another
face before distance $\operatorname{arcosh}d>1.19$. These normal
prisms match across the side planes. Their interiors in different
cells are disjoint, giving the asserted collars.

Finally, suppose a closed geodesic in $DX$ has length at most $0.6$.
Perturb its loop to be transverse to faces and disjoint from edges,
of length less than $0.62$. Fold it into $C$ by the cell markings.
Every crossed face lies within distance $0.31$ of the same point
$x$ of the folded loop. No two crossed faces are ultraparallel,
by the table. Their Lorentzian outward unit normals have pairwise
inner product $0$ or $-1$ for distinct faces. Two tangencies sharing
a face would give three normals whose sum $v$ has squared norm
at most $-1$. This is impossible since
$1\le|\langle v,x\rangle|\le3\sinh(0.31)<1$.
If there is a tangent pair, the sum of its normals is a nonzero
null vector orthogonal to every crossed normal. Otherwise the
normals are orthonormal and have a common timelike orthogonal
vector. Developing the loop across the marked faces expresses its
holonomy as a product of their reflections. In either case the
product fixes a timelike or nonzero null vector, which is impossible
for a loxodromic element.
\end{proof}

\section{From closed surfaces to two pants}\label{toblock}

\begin{lem}\label{forward}
For each $M\in\HHs$ one has $\inf_{\PPs}p\le q(M)$.
\end{lem}
\begin{proof}
Fix a surface $S$ as in the definition of $\HHs$ and truncate the
cusps disjointly from it. The segment $L_m$ of $m$ periods of the
infinite cyclic cover dual to $S$ has two ends marked by $S$ and
$mn(M)$ torus boundaries. Attach the two closed boundaries of a
single truncated $X$ to those ends by fixed orientation-reversing
diffeomorphisms. Denote the result by $A_m$, retaining its four
pants and its cusp sections.

\smallskip\noindent
\emph{Geometric realization.}
Double $A_m$ across the four pants to obtain $Z_m$. It consists of
two copies of $L_m$ attached to the fixed block $B$ obtained by
doubling $X$ along its pants. Here and below we round corners at
truncations. The block $B$ is hyperbolic with four compact geodesic
boundary components. Thus it is irreducible, boundary incompressible
and atoroidal, with no essential annulus between the closed genus-two
boundary components, even if both ends are on the same one. Indeed
an essential annulus would conjugate a nontrivial cyclic subgroup
into stabilizers of two distinct boundary planes, impossible since
their common perpendicular has trivial stabilizer in the torsion-free
group. An annulus lifting with ends on one plane is homotopic into
the boundary by equivariant nearest-point projection onto that plane,
and hence parallel into it \cite{Hat,JS}.

The segment $L_m$ is irreducible, boundary incompressible and
atoroidal. To see this, view it as the manifold obtained by cutting
the degree-$m$ cover along one lift of $S$. Incompressibility
gives injectivity of the cut piece and a bounding ball for a sphere
in that piece cannot contain the cutting surface. An incompressible
torus is parallel to a cusp in the cover and the parallelism cannot
contain the nonabelian surface group. These facts persist on gluing
to $B$ as follows. The usual innermost disk argument gives
irreducibility and the gluing surfaces remain incompressible.
An essential torus minimizing intersection with them would cut out
incompressible annuli in $B$. An outermost boundary parallelism
removes an intersection pair, so the torus can be placed in a
single piece, where it is peripheral.

Consequently $Z_m$ is Haken and atoroidal. It cannot be Seifert
fibered since it has torus boundary and contains a closed essential
genus-two surface, which could be neither vertical nor horizontal
\cite{Hat}. Hyperbolization \cite{ThNotes,BP} gives a finite-volume
metric on its interior. Use product collars for the gluing and
round corners equivariantly, so the action on the compact
truncation is smooth. The doubling involution is conjugate to an
isometry by equivariant geometrization \cite[Theorem~5.5]{DL},
applied to the action on a compact truncation and extended over the
ends. Its fixed surfaces are the four pants. The half $A_m$
therefore has a metric with geodesic pants and volume $\vol Z_m/2$.

\smallskip\noindent
\emph{Volume control without a metric on the cut surface.}
Write $\overline M$ for the compact truncation. Choose a finite real
relative fundamental cycle $c$ with
$\|c\|_1\le\vol M/\vthree+\epsilon$ by the proportionality theorem
\cite{Grom,ThNotes}. Let $z$ be a triangulated fundamental chain of
one period, with matching triangulations on its two ends and
opposite boundary signs. Choose compatible vertex orders so that
these ends cancel as singular chains. With $\pi$ the covering map,
\[
      \pi_*z-c=\partial u+v
\]
for a finite $4$-chain $u$ and a chain $v$ supported on the truncation
tori. Choose one lift of each simplex in $c,u,v$, giving chains
$\widetilde c,\widetilde u,\widetilde v$. If $T$ is the generator
moving one period to the right, there is a finite $3$-chain $w$ with
\[
   z-\widetilde c-\partial\widetilde u-\widetilde v=(1-T)w .
\]
Indeed the left side projects to zero. For each simplex downstairs
the Laurent polynomial of coefficients of its lifts vanishes at
one, hence is divisible by $1-T$.

Index periods from $0$ to $m-1$. Choose a fixed integer $b$ large
enough that translates of all the chains in the last identity by
$T^i$ for $b\le i<m-b$, and also $T^{m-b}w$, are supported in
$L_m$ away from its two surface ends. Such a $b$ exists by
compactness of the finitely many simplex images. For $m>2b$ replace
the sum of $T^i z$ over the middle periods by
\[
       \sum_{i=b}^{m-b-1}T^i\widetilde c+T^b w-T^{m-b}w .
\]
The difference is a boundary modulo the cusp tori. The two end
chains are unchanged. Do this on both halves of the double and add
a fixed fundamental chain of $B$ with the prescribed triangulations
on its closed boundary. The markings and triangulations may be
chosen together at the outset. The resulting relative fundamental
cycle gives
\[
 2\vol A_m=\vol Z_m
 \le \vthree\big(2(m-2b)\|c\|_1+4b\|z\|_1+
                          4\|w\|_1+O(1)\big).
\]
In particular $\vol A_m\le m(\vol M+\epsilon\vthree)+O_{M,\epsilon}(1)$.

\smallskip\noindent
\emph{Arranging the annuli.}
Glue any two of the four pants of $A_m$ to each other. The remaining
two have either three joining annuli or one joining annulus and two
returns. In the former case attach the following block to one pant.
Take a regular ideal octahedron with faces colored alternately black
and white. Label the white faces $1,2,3,4$ and each black face by
the label of the opposite white face. Pair black faces $1,2$ by
the symmetry interchanging labels $1,2$ and black faces $3,4$ by the
symmetry interchanging labels $3,4$. Both reverse orientation. Each
edge joins two right angles along the boundary. Label ideal vertices
by their two white faces. The squares at $12,34$ give return annuli,
and the squares at $13,23,24,14$ give a joining annulus. The white
faces in each pair form a pant. Thus this block belongs to $\PPs$
and has volume $\voct$. Its near return connects two of the three
joining annuli into a return on the old free pant, and its far
return remains unchanged.

This produces $P_m\in\PPs$ with $h(P_m)\ge mn(M)$ and
$\vol P_m\le\vol A_m+\voct$. Divide by $h(P_m)+1$, let $m$ tend
to infinity and then let $\epsilon$ decrease to zero.
\end{proof}

\section{Returning to a fixed genus-two metric}\label{fixedmetric}
Fix $P\in\PPs_\sigma$. Form a linear chain $P_j$ of $j$ copies of
$P$, matching joining punctures at every seam and matching returning
punctures in pairs. One new torus cusp is closed at each seam. The
two outer pants have the same incidence as before, so
\[
           h(P_j)=j(h+1)-1,\qquad p(P_j)=p(P).
\]
The chain belongs to $\PPs_\sigma$. Indeed closing the outer pants
as in Lemma~\ref{drill} gives a manifold in which a geodesic of
length at most $\sigma$ must miss every seam by Lemma~\ref{tube}.
It would then lie in a single copy of $P$.

Attach one copy of $X$ to each end of $P_j$ along a pant. Pair up
the six remaining pants in any fashion. Write $W_j$ for this block
and $t_j$ for its number of torus cusps. Its boundary consists of
four copies of $S_*$. We have
\begin{equation}\label{counts}
 \vol W_j=j\vol P+2\vol X,\qquad
 j(h+1)+15\le t_j\le j(h+1)+30 .
\end{equation}
Indeed the two copies of $X$ contribute sixteen torus cusps and the
fifteen annuli of the three blocks can close to at most fifteen
additional tori. The inward collars are unchanged by the pant gluings.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,ink,thick]
\foreach \a in {0,7.7}{
  \draw[fill=teal!8,rounded corners=2pt] (\a,-.52) rectangle ++(1.45,1.04);
  \node at (\a+.725,0){$X$};
  \foreach \b in {.30,1.15}{
  \draw[teal,line width=2pt] (\a+\b-.18,.52)--(\a+\b+.18,.52);
  \node[teal,font=\footnotesize] at (\a+\b,.83){$S_*$};}
  \foreach \b in {.30,.725,1.15}{\draw (\a+\b,-.52)--(\a+\b,-.74);}
}
\foreach \a/\b in {2.1/1,3.7/2,6/j}{
  \draw[rounded corners=2pt] (\a,-.34) rectangle ++(1.1,.68);
  \node at (\a+.55,0){$P^{(\b)}$};}
\draw (1.45,0)--(2.1,0) (3.2,0)--(3.7,0) (4.8,0)--(5.1,0)
 (5.7,0)--(6,0) (7.1,0)--(7.7,0);
\node at (5.4,0){$\cdots$};
\draw (.30,-.74) to[out=-90,in=-90] (.725,-.74);
\draw (8.425,-.74) to[out=-90,in=-90] (8.85,-.74);
\draw (1.15,-.74) -- (1.15,-1.23) -- (8,-1.23) -- (8,-.74);
\node[fill=white,font=\footnotesize] at (4.575,-1.23){pant identification};
\end{tikzpicture}
\caption{One choice of gluings for $W_j$. Each horizontal link in
the chain identifies two pants. The four marked boundaries remain
free for the double.}\label{diagram}
\end{figure}

Double $W_j$ along the four marked components by the identity.
Any geodesic of length at most $\sigma$ misses every pant seam.
It therefore lies in a copy of $P$ or in two copies of $X$ joined
along their two closed boundaries. The latter piece maps locally
isometrically to $DX$ away from the pants, contradicting
Lemma~\ref{caplemma}. Hence the double has systole greater than
$\sigma$.

For $m\ge1$ take $m$ copies of $W_j$ and $m$ mirror copies, indexed
in each family by $\ZZ/m\ZZ$. At the first three closed boundaries
pair equal indices, and at the fourth pair index $i$ with mirror
index $i+1$. These are identity identifications in the double's
markings. The resulting manifold $M_{j,m}$ is a connected cover
of the double, hence it has the same systolic lower bound.
Its graph of pieces has $2m$ vertices and $4m$ edges. Retain a
spanning tree and cut at all $2m+1$ other edges. The complement
is connected, so the corresponding intersection characters are
independent over $\ZZ$ by loops crossing just one cut once. All
the collars of half-width $1.19$ are disjoint.

\begin{proof}[Proof of Theorem~\ref{reduce} and Corollary~\ref{linear}]
Since all final gluings occur along closed surfaces,
\[
 n(M_{j,m})=2mt_j,\qquad
 q(M_{j,m})=\frac{j\vol P+2\vol X}{t_j}
                 \longrightarrow p(P) \quad(j\to\infty)
\]
uniformly in $m$. This proves $\inf_{\GGs}q\le\inf_{\PPs_\sigma}p$
even with the additional cuts. Lemmas~\ref{forward} and~\ref{drill}
and the inclusions $\GGs\subset\HHs_{\sigma}\subset\HHs$ give equality.
The chains $P_j$ prove the last assertion about $h$.

If \eqref{test} fails, choose $P\in\PPs_\sigma$ with
$\Delta=(h+1)\voct-\vol P>0$. For any fixed $j>2\vol X/\Delta$,
\eqref{counts} gives
\[
 \voct-q(M_{j,m})\ge\frac{j\Delta-2\vol X}{t_j}>0,\qquad
 \frac{2m+1}{n(M_{j,m})}\longrightarrow \frac1{t_j}
                 \quad(m\to\infty).
\]
The right-hand density is positive and can be made as small as
desired by choosing $j$ large. The assertion concerns the indicated
system of cuts. It gives no upper bound on the size of a largest
system of such cuts.
\end{proof}

\begin{cor}\label{asym}
For \eqref{test} it suffices to prove, on $\PPs_\sigma$ alone,
$\vol P\ge h\voct-f(h)$ with $f(h)/h\to0$.
\end{cor}
\begin{proof}
Apply this bound to $P_j$, divide by $j$ and let $j\to\infty$.
This yields \eqref{relative}, including the entire contribution of
the joining and returning annuli.
\end{proof}

\subsection{A simultaneous packing}
\begin{lem}\label{lem:sim}
Let $N$ have no boundary and at least four cusps. Suppose that no
two peripheral groups belonging to different cusps generate
$\Gamma=\pi_1N$, allowing arbitrary choices of lifts. Then $N$
admits mutually disjoint open horocusps with sections all of area
$\pi$.
\end{lem}

\begin{proof}
By Lemma~\ref{lem:group} both types of homomorphisms there
are injective with infinite-index image. By Proposition~\ref{prop:area}
we may set all area parameters equal to $p=\pi/b$ in
\eqref{eq:packing}. The area is $bp=\pi$.
\end{proof}

\section{A collar estimate for genus-two boundary}\label{sec:genustwocollar}

\begin{prop}\label{prop:genustwocollar}
Let $Y$ be a connected finite-volume hyperbolic three-manifold
with $h$ cusps and $d\ge1$ compact totally geodesic boundary
components, each an orientable surface of genus two. Assume there
are no other boundary components. Then
\[
                   \vol Y> 4.785d+1.316h .
\]
In particular, $\vol Y>h\voct$ if $h\le 2d$.
\end{prop}

\begin{proof}[Proof of Proposition~\ref{prop:genustwocollar}]
We take a collar of width $R=1/2$ and stop each normal at its
first meeting with a bisector of boundary planes. The crucial
point is to estimate the volume lost to these bisectors and the
volume covered by cusps using a common area bound on the boundary.

\smallskip\noindent
\emph{Cusp sections.}
When $h>0$ the double $X$ of $Y$ admits a simultaneous packing
by cusp sections of area $\pi$. If $h\ge3$ this follows directly
from Lemma~\ref{lem:sim}, since $b_1(X)\ge 2h>4$. For $h=2$ it is enough to rule out a
generating pair of peripheral groups of distinct cusps in $X$. By the retraction $X\to Y$ such a pair
would give a generating pair in $Y$, where the boundary rank
calculation gives $b_1(Y;\FF)\ge h+2d$. Hence $d=1$, the two
cusps are distinct and $b_1=4$. Since $\chi(Y)=-1$, we have
$b_2=2$, with the two cusp sections giving a basis. The mod-two
argument in the proof of Lemma~\ref{lem:group} now makes $\pi_1Y$ a free product
of the two cusp groups. This is impossible by the subgroup theorem
for free products \cite{Serre}, since a closed surface group of
genus two embeds in $\pi_1Y$ and is freely indecomposable and not
virtually abelian.

If $h=1$, take a connected double cover of $Y$ defined by a
nonzero mod-two character vanishing on the cusp. Such a character
exists since $b_1\ge 3$. The cover has two cusps and the sum of
the boundary genera is at least three. Its first Betti number is
therefore at least five. Its double admits no generating pair by
retraction and has four cusps, so the same packing conclusion
applies. The packing descends to $X$ since all cusp covering
degrees are one and the horoballs of the specified area are
canonical. In all cases reflection in the double exchanges cusps
and preserves the packing. Thus the horoballs have interiors
disjoint from the reflection surfaces and give a packing in $Y$.

\smallskip\noindent
\emph{Separation.}
In a convex lift of $Y$ the distinct boundary planes are
ultraparallel, by compactness of the boundary and the existence
of a tubular neighborhood. Their exterior half-spaces are mutually
disjoint. Write $l_{PQ}$ for the distance between $P$ and $Q$.
For two feet on $P$ of the perpendiculars to $Q,Q'$ their
distance $D$ satisfies
\[
     \cosh D=
       \frac{\cosh l_{QQ'}+\cosh l_{PQ}\cosh l_{PQ'}}
            {\sinh l_{PQ}\sinh l_{PQ'}} .
\]
Indeed with outward unit spacelike normals $n_P,n_Q$ in the
hyperboloid model, $\langle n_P,n_Q\rangle=-\cosh l_{PQ}$,
and the foot on $P$ is
$(n_Q+\cosh l_{PQ}\,n_P)/\sinh l_{PQ}$.

For a boundary component $S$, let $l$ be the shortest distance
between two distinct lifts of $S$. Such a minimum is attained by
compactness and local finiteness. Both feet of this shortest
perpendicular give centers on $S$. All their lifts to one plane
are distinct, since a transformation interchanging the endpoints
would fix the midpoint and one fixing a foot is trivial. By the
displayed formula the separation is at least $2u$, where
\[
          \cosh^2 u=1+\frac{1+\cosh l}{2\sinh^2 l}.
\]
The two embedded disks have total area at most $4\pi$, giving
$\cosh u\le2$ and hence $\cosh l\ge7/6$. For two arbitrary
planes at distance $l$ take the orbit of just one foot under the
stabilizer of its plane. The opposite planes all lift the same
component, so the formula gives a disk with
$\cosh^2 u=1+(1+7/6)/(2\sinh^2 l)$.
Here $\cosh u\le3$, whence
\[
                    \sinh^2 l\ge13/96,\qquad l>0.36 .
\]

Normalize a horoball $H$ to height $z\ge1$ in upper half-space.
Each plane $P$ is a hemisphere of radius
$r=r_{PH}=\exp(-d(P,H))$. The stabilizer orbit of its center has
separation at least $2r\sqrt{13/12}$ since the distance between
the corresponding hemispheres has hyperbolic cosine at least
$7/6$. Planar packing \cite{Fej} and disjointness of the exterior
half-spaces give
\begin{equation}\label{eq:g2r}
 r\le\sqrt{\frac{12\pi}{26\sqrt3}}<0.916,\qquad
 \sum_{P\bmod \operatorname{Stab}(H)}r_{PH}^2\le1 .
\end{equation}

\smallskip\noindent
\emph{Loss to other planes.}
The full normal collar, counted with multiplicity, has volume
$4\pi d F$, where $F=R/2+\sinh(2R)/4$. Retain only points
closer to the starting plane than to any other plane. This stays
inside the convex lift, since reaching any other plane entails
crossing its bisector first. The retained collars are disjoint.
For $l=l_{PQ}<2R$ the loss at $P$ due to $Q$ is at most
\begin{align*}
 D(l)&=\int_{l/2}^R2\pi
 \left(\frac{\tanh s}{\tanh(l/2)}-1\right)\cosh^2s\,ds\\
 &=\pi\big(\sinh^2 R\coth(l/2)-\sinh R\cosh R-R+l/2\big).
\end{align*}
Indeed the bisector at depth $s$ projects to the circle about the
foot on $P$ with radius $w$ given by
$\cosh w=\tanh s/\tanh(l/2)$, by taking the inner product of
$y\cosh s-n_P\sinh s$ with $n_P-n_Q$, for $y\in P$.

Assign to $Q$ the disk on $P$ of radius $\rho_l$ with
$\cosh\rho_l=\coth l$. These are the orthogonal shadows of the
exterior half-spaces. They are disjoint on $P$, also directly by
the formula for $\cosh D$. Their areas are $A(l)=2\pi(\coth l-1)$.
For $0.36\le l\le1$,
\[
                   D(l)\le a A(l),\qquad a=0.163 .
\]
To verify this, put $x=l/2$, $f(x)=D(2x)/\pi$. The sign of the
derivative of $D(2x)/A(2x)$ is the sign of
$q(x)=f(x)+(1-e^{-4x})f'(x)/4$. But $q(R)=0$ and
\[
        q'(x)=(1+e^{-4x})
                   \left(1-\frac{\sinh^2R}{\cosh(2x)}\right)>0.
\]
The ratio is thus at most $D(0.36)/A(0.36)<0.16271$.

\smallskip\noindent
\emph{Area reserved for cusps.}
For every $H$ with $r=r_{PH}\ge e^{-R}$, put a disk of radius
$u(r)=\log(1+br)$, $b=0.94$, at the foot on $P$ of the
perpendicular to $H$. Here $b$ is local to this calculation.
We claim these disks are mutually disjoint and avoid all shadows
used above, with $l\le1$.

Represent $H$ by the future null vector $v_H$ normalized by
$-\langle y,v_H\rangle=1$ on the horosphere. Then
$\langle n_P,v_H\rangle=-1/r$ and its foot is $rv_H+n_P$.
Two horoballs $H,H'$ with disjoint interiors have
$-\langle v_H,v_{H'}\rangle\ge 2$, as is seen on their common
perpendicular. Thus the distance of their feet has hyperbolic
cosine at least $1+2rr'$. On the range in question
\[
   \sinh u(r)=br\frac{2+br}{2+2br}<0.78r\le\sqrt{rr'} ,
\]
where $r'\ge e^{-R}$ and $r<0.916$. This proves mutual
disjointness. The distance between the feet for $H$ and $Q$
has hyperbolic cosine
\[
      \frac{\cosh l+r/r_{QH}}{\sinh l}.
\]
This is at least $\cosh(\rho_l+u(r))$, since
\[
 \cosh l(\cosh u(r)-1)+\sinh u(r)
 =br\left(1+(\cosh l-1)\frac{br}{2+2br}\right)
 <\frac{r}{0.916}.
\]
All these disks descend disjointly to the boundary, taking one
per stabilizer orbit. Indeed the common stabilizer of a pair of
planes or of a plane and a horoball fixes the corresponding
foot and is trivial. The collar retained before subtracting cusp
overlaps therefore has volume at least
\[
        4\pi d(F-a)+a\sum_{(P,H)}\frac{\pi b^2 r^2}{1+br}.
\]
The sum uses one representative of each orbit of pairs with
$r\ge e^{-R}$.

\smallskip\noindent
\emph{Loss inside the cusps.}
Now sum the same pairs by fixing each cusp lift in turn and
taking planes modulo its stabilizer. For $H=\{z\ge1\}$ the
intersection with the full collar of the hemisphere of radius
$r$ has volume
\[
 C(r)=\pi\int_1^{re^R}\frac{r^2+2zr\sinh R-z^2}{z^3}\,dz
 =\pi\left(\frac{r^2-e^{-2R}}2+
       2\sinh R(r-e^{-R})-R-\log r\right).
\]
This follows from the signed distance formula to the hemisphere.
The net cost per pair is at most
$J(r)=C(r)-a\pi b^2r^2/(1+br)$. It is convex since
\[
            J''(r)/\pi=1+r^{-2}-2ab^2/(1+br)^3>0 .
\]
By \eqref{eq:g2r} at most two terms occur at a cusp, and if
there are two, both radii are less than $0.8$, since
$0.8^2+e^{-1}>1$. We have
\[
 J(e^{-R})<0,\qquad J(0.8)<0.026,\qquad J(0.916)<0.2545.
\]
Thus the net cost per cusp is at most $0.2545$. Adding the
horoball volumes gives
\[
   \vol Y\ge 4\pi d(F-a)+h(\pi/2-0.2545)
            >4.785d+1.316h .
\]
All displayed decimal estimates follow, for instance, from
$3.14159<\pi<3.14160$, the degree-$14$ Taylor polynomial for
$e^x$ with error at most $3/15!$ on $[-1,1]$, and the first
six terms of $\log r=2\operatorname{arctanh}((r-1)/(r+1))$
with the geometric tail bound for $r=0.8,0.916$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dense}]
Cut along the $k$ surfaces. Summing Proposition~\ref{prop:genustwocollar}
over the components counts each boundary surface twice and each
cusp once. In the topological case the Agol--Storm--Thurston
inequality \cite[Theorem~9.1]{AST} bounds $\vol M$ below by
$\vthree/2$ times the simplicial volume of the double of the cut
manifold. By proportionality \cite{ThNotes} this equals the sum
of the geodesic-boundary volumes of its pieces. Finally,
$9.57/4+1.316>3.664$.
\end{proof}

\section{Counting collars of prescribed width}
\begin{prop}\label{wide}
Suppose $k$ surfaces as in the geodesic case of Theorem~\ref{dense}
have mutually disjoint embedded normal collars of half-width $1.19$.
Then
\[
                    \vol M>48.60k+0.885n .
\]
In particular $\vol M>n\voct$ whenever $17k\ge n$.
\end{prop}
\begin{proof}
Cut and choose the same area-$\pi$ cusp packing on each component
as in Proposition~\ref{prop:genustwocollar}. Now put $R=1.19$,
$c=\cosh R$. The full collars are disjoint. All distances between
distinct boundary planes in a convex lift are at least $2R$.
For one horoball $H$ at height one consider the radii $r$ of planes
meeting its collar overlap condition $r\ge e^{-R}$. If two such
planes have horizontal centers $z,z'$ and radii $r,r'$, then
\[
      |z-z'|^2\ge(r-r')^2+4c^2rr'.
\]
In particular translates of the same plane by the cusp lattice
have centers separated by at least $2cr$. Planar packing gives
$r\le \sqrt{\pi/(2\sqrt3)}/c<0.531$. Since $e^{-R}>0.304$,
\[
   (\sqrt r-\sqrt{r'})^2\le(\sqrt{0.531}-\sqrt{0.304})^2<0.032 .
\]
Consequently the planar disks of radii $c(r-a)$ for $a=0.016$
are disjoint, as their radii sum to at most $2c\sqrt{rr'}$.
On the area-$\pi$ torus this yields
$\sum(r-a)^2\le1/c^2<0.311$.

Use the same function $C(r)$ as above with the present $R$.
For just one radius the volume lost is at most $C(0.531)<0.674$.
If there are at least two, each radius is at most
$a+\sqrt{0.311-(0.304-a)^2}<0.494$.
On $e^{-R}\le r\le0.494$ one has $C(r)\le2.2(r-a)^2$.
Indeed $C$ is increasing and convex as a function of $(r-a)^2$:
the sign of the second derivative is that of
\[
       (r-a)C''(r)-C'(r)
         =\pi(2/r-a-a/r^2-2\sinh R)>0 .
\]
At the lower endpoint $C=0$ and at the upper endpoint
$C(0.494)/(0.494-a)^2<2.16$. The loss is therefore at most
$2.2(0.311)<0.685$ in all cases. Adding the remaining cusp
volumes to the disjoint collars gives
\[
     \vol M\ge8\pi k(R/2+\sinh(2R)/4)+n(\pi/2-0.685).
\]
This proves the stated bound.
\end{proof}

\section{An independent comparison with the asymptotic slope}\label{slope}
We now compare the test to arbitrary manifolds. The argument
requires an error small compared with the number of cusps. It
uses a compact regular tetrahedron of \emph{fixed} size until
after passage to the limit in the cusp number. This order of
limits removes the need for an additive error uniform in the size
of the tetrahedron.

\begin{thm}\label{global}
The limit $\lim_{n\to\infty}\mu_n^+/n$ exists and equals the
common infimum in Theorem~\ref{reduce}. In particular Agol's
conjecture is equivalent to each of \eqref{test} and \eqref{relative}.
\end{thm}

\begin{proof}[Upper comparison]
Fix any $P\in\PPs$. We use only the cusp count for the chain,
which requires no systole bound. Close the chain $P_j$ of Section~\ref{fixedmetric} by the prescribed matching.
First insert $a$ copies of the single-octahedron block in the
chain, where $0\le a<h+1$. The result has $j(h+1)+a+1$ cusps
and volume $j\vol P+a\voct$. This realizes every sufficiently
large cusp number, so $\limsup\mu_n^+/n\le\inf_{\PPs}p$.
Using only $n-1$ single-octahedron blocks gives
$\mu_n^+\le(n-1)\voct$ for $n\ge2$.
\end{proof}

\subsection{A surface of bounded complexity}
Let $M$ have no boundary, $n\ge5$ cusps and volume at most $4n$.
The next construction gives uniform geometric control near a
closed surface enclosing one or two cusp ends.
\begin{lem}\label{lem:local}
There is a properly embedded complete geodesic $\ell$ from a cusp
to a cusp, possibly the same one, with the following properties.
Take the $u\in\{1,2\}$ ends involved, together with one tube along
the intervening compact arc of $\ell$. Their closed regular
neighbourhood $W$ can be chosen with connected frontier $F$ of
genus two. It has a triangulation by at most $J$
embedded geodesic triangles of diameter at most $D_0$, and the
ambient injectivity radius on $F$ is at least $\eta>0$.
The exterior $E=\overline{M\setminus W}$ is connected and has
$n-u$ remaining cusps.
\end{lem}

\begin{proof}
Choose $\delta>0$ small enough that a horospherical translation
of length $2\delta$ displaces a point less than the Margulis constant.
At each cusp use the section where the shortest nonzero translation
has Euclidean length $\delta$. These neighbourhoods are disjoint even
after doubling all linear scales. In fact at a point of overlap two
parabolics with different fixed points would generate a virtually
nilpotent group by the Margulis lemma \cite{BP}, which is impossible.
This also applies to two different lifts of one neighbourhood.

The flat areas are bounded below by $\sqrt3\,\delta^2/2$ by the
planar lattice bound. The ambient injectivity radius
at the initial sections is bounded below by a positive constant. For elements outside the
stabilizer this follows from the buffer of width $\log 2$ just
obtained, and inside it follows from the horospherical displacement
formula. Since cusp volume is half the area, at least $n/2$ sections
have area at most $16$. Retain just these neighbourhoods. Their flat
metrics range in a compact family up to change of marking. Indeed a reduced
lattice basis is bounded in length by the area and systole bounds,
and the lattice covolume is bounded below.

Expand all retained neighbourhoods at unit normal speed up to their
first contact, including contacts with translates of themselves.
The time $t$ is at least $\log2$ and bounded above by an absolute
constant, since the total initial volume is bounded below by a
positive constant times $n$ and grows by $e^{2t}$. First contact
is attained by local finiteness on bounded expansion intervals,
or by taking a minimum on the finitely many compact sections.
The common perpendicular through a tangency has length $2t$ between
the initial sections. Its two open halves lie in the disjoint normal
collars swept out before first contact. Its feet, if on the same
section, are distinct, since the two terminal velocities point in
opposite directions. Extending radially into the ends gives $\ell$.
A handle attached to the end sections along this arc gives the
asserted frontier. Its connectedness also implies connectedness
of the exterior.

We give some detail about uniformity of the triangulation. Otherwise
choose a sequence for which the triangle count, diameter and reciprocal
thickness cannot all be bounded. Base at the middle of the arc.
Injectivity radius on each fixed-radius ball about this point has
a positive lower bound depending on the radius. Indeed, normalize the groups
at a foot, where there is a uniform positive injectivity radius.
Pass to a Chabauty limit. The displacement bound makes the limit
discrete and torsion free, since a fixed power converging to the
identity must eventually be the identity. Smooth pointed
convergence on compact sets follows as in
\cite[Theorem E.1.13]{BP}. Move the basepoint a bounded distance
to the middle of the arc.
The sections, with their feet marked, subconverge in the same charts
together with their normal fields. To see this in lifts, use bounded
flat fundamental polygons and the horospherical parametrizations
specified by the frames at the feet. Pass also to a limit of $t$.
For every fixed positive distance short of contact the collars
remain embedded in the limit. On compact subcollars the normal
parametrizations are local diffeomorphisms on a slightly larger
domain. Overlap in the limit would therefore give overlap before
the limit. The collars extend a fixed distance into the original
ends as well.

The limiting arc is still embedded, by disjointness on the open halves
and the opposite velocities at contact. The midpoint cannot lie on
an earlier part of either collar, by the same open-overlap argument.
The marked feet cannot coalesce, by uniqueness of normal geodesics.
Thus the two sections (or the single section) and the joining arc
give a fixed compact embedded configuration with transverse
attachments. A small smooth rounded frontier transfers to the sequence
by ambient isotopy, using convergence of the configurations. All the adjustments
of this frontier, including the triangulated approximation below,
can be supported away from the arc and its continuations into the
cusps.

For clarity, a smooth compact frontier admits an arbitrarily close
embedded approximation by geodesic triangles. Start with a smooth
triangulation, refine by small similar triangles in the parameter
simplices, and join the images of their vertices by straight simplices
in hyperbolic charts. In local Klein coordinates these are secants.
The position error tends to zero and the tangent-plane error on
each face tends uniformly to zero by Taylor's formula and bounded
aspect ratio in the finitely many initial charts. Equivalently use
normalized linear interpolation in the hyperboloid model to make the
parametrizations agree on edges. Normal projection is then locally
one-to-one, also in a vertex star by the piecewise derivative estimate
in surface coordinates, and is homotopic to the identity
after using the original parametrization. This local homeomorphism
is a covering with surjective fundamental group map, hence a
homeomorphism. The new surface is a normal graph, giving the isotopy.
One such fixed triangulation in the limit transfers by moving its
vertices and straightening in the converging charts. Its bounds
contradict the choice of sequence.
\end{proof}

\begin{lem}\label{ext}
The exterior $E$ is irreducible and atoroidal with incompressible
boundary after truncating its remaining ends.
\end{lem}
\begin{proof}
The group of $W$ injects into $\pi_1 M$. For distinct cusps this
is the free product of their peripheral groups. For a return to
the same cusp it is the free product of one peripheral group and
a cyclic group generated using the arc. The arc joins distinct lifts,
so the extra element is outside the stabilizer. Both assertions
follow from the proof of Lemma~\ref{lem:group}, since $b_1(M)\ge5$.
A sphere in the interior of $E$ bounds a ball in $M$, disjoint
from the connected unbounded $W$. The remaining cusp sections
are incompressible.

A compressing disk for $F$ in $E$ would have boundary trivial in
$\pi_1W$. By Dehn's lemma \cite{Hat} this curve bounds a disk in $W$,
and the resulting sphere bounds a ball in $M$. The latter disk
separates $W$ since the sphere separates its two local sides.
The part of $W$ inside the ball is compact, with a positive-genus
boundary obtained by compression of $F$. Indeed the single boundary
$F$ is separated by the essential disk boundary and both capped
sides have positive genus. Thus that compact part has positive
first Betti number, and its group is a free factor of $\pi_1 W$
by van Kampen. This contradicts injectivity into $\pi_1M$.
The loop theorem gives the assertion on $F$ \cite{Hat}.

If an incompressible torus in $E$ is incompressible in $M$, its
parallelism to a cusp cannot contain $W$, by the nonabelian
injection. Otherwise it bounds a solid torus or lies in a ball
in $M$ \cite{Hat}. A solid torus is disjoint from $W$ and gives
a compression. In the ball case lift the torus to $\HH^3$. The
complement of all lifts of the complete geodesic $\ell$ retracts
onto the preimage of $E$ up to collars, by retracting each end
with its vertical rays deleted onto the punctured section and
removing open normal tubes about the remaining arcs. The geodesic
family is locally finite by properness. A large generic metric ball
containing the lifted torus meets finitely many disjoint chords.
Their complement has free fundamental group. Indeed, sweep by
concentric spheres about a generic center. Each chord has a single
minimum of distance, with the minimum levels distinct. Between
them the punctured sections vary by isotopy, and each minimum
introduces a small boundary-parallel arc in a ball missing all
other arcs, adding one $1$-handle to the exterior. This proves the
claim by induction. The map of the torus group into the lifted
exterior thus factors through a free group, contradicting
injectivity.
\end{proof}

Take two copies of $E$ and glue their frontiers to the two closed
boundaries of $X$ by orientation-reversing diffeomorphisms. The
result $A$ has four pants. Exactly the doubling and hyperbolization
argument of Lemma~\ref{forward} applies with the exteriors in
place of the segments, by Lemma~\ref{ext}. Write $Z$ for the
resulting hyperbolic double across the pants. It has four copies
of $E$ attached to the fixed piece $B$. We can triangulate the
truncation of $B$ using at most $b$ tetrahedra with the given
frontier triangulations, for an absolute constant $b$. Indeed the
triangulations of bounded size have only finitely many abstract
marked face incidences. For each boundary type choose the attaching
homeomorphism and extend its boundary triangulation over the
fixed piece. The choices on the reflected copies agree.

\subsection{Smearing a fixed finite tetrahedron}
\begin{lem}\label{smear}
Let $\Delta$ be a compact regular hyperbolic tetrahedron of volume
$v$ and diameter $L$. There is a constant $C_L$, independent of
$M$, such that
\[
                        \vol A\le 2(\vthree/v)\vol M+C_L .
\]
\end{lem}
\begin{proof}
Use the smearing construction of Gromov and Thurston
\cite{Grom,ThNotes,FGM}. Let $f$ be the identification of the topological
double with its hyperbolic realization, changed by a compactly
supported homotopy so that every frontier triangle maps straight
in a lift. Use normalized linear interpolation of hyperboloid
vectors, and extend the homotopy over collars on both sides. Maps
can be taken piecewise smooth, proper of degree one, and smooth on
the ends. For a smooth compactly supported form
$0\le\omega\le d\vol_Z$ we have $\int_Z\omega=\int f^*\omega$.
The contribution of $B$ is at most $b\vthree$. Indeed, straighten
its triangulation after taking truncations sufficiently far out.
Prisms of internal faces cancel, those over frontier triangles lie
in planes and those at cusp tori stay in convex horoballs missing
the support. Each straight tetrahedron contributes at most $\vthree$
in absolute value \cite{Rat}.

For each copy of $E$ orient its ambient model $M$ so that the
identification on $E$ preserves the orientation induced by $Z$.
Compute placement signs relative to this choice. Consider one
copy of $E$. Place $\Delta$ by all isometries of
$\HH^3$ modulo the deck group of $M$, using both orientations.
Normalize Haar measure $\nu$ on this quotient so that evaluation
at any one point pushes it to hyperbolic volume on $M$. This uses
the compact point stabilizer and right invariance. For a placement
$\tau$ set $R_\tau=\Delta\cap\tau^{-1}(E)$, and let $\epsilon_\tau$
be its orientation sign. By Fubini,
\begin{equation}\label{average}
   v\int_E f^*\omega
       =\int\epsilon_\tau\int_{R_\tau}(f\tau)^*\omega\,d\nu(\tau).
\end{equation}
If $\tau\Delta$ meets $F$, its center lies within $L$ of $F$.
Such placements have measure bounded by a constant depending only
on $L$ and the bounds of Lemma~\ref{lem:local}. Indeed the
$L$-neighborhood is covered by $J$ projected balls of radius
$L+D_0$. A lift of the tetrahedron meets at most a bounded number
of lifted frontier triangles for the same reason: for each of the
$J$ triangles mark a vertex, whose distinct lifts are separated
by $2\eta$. Those from triangles meeting the tetrahedron lie in
one ball of radius $L+D_0$.

We explain the straightening of the integrand to ensure cancellation
at the original faces. Ignore the null set of nongeneric placements.
On each original face of $\Delta$, draw the intersections with
the lifted frontier triangles, subdividing at triangle edges.
Triangulate the retained polygons, allowing holes, with exactly
these vertices and the original retained vertices. Such a constrained
triangulation is obtained by adding noncrossing diagonals, first
bridging any holes. Choose the diagonals deterministically using
the ordered face coordinates, for instance by the lexicographically
first possible list. On an original edge the only subdivisions
are the crossings with the frontier. Thus the face triangulations
agree on edges and each depends only on the restricted placement
of that face. Straighten $f\tau$ on these triangles in lifts by
vertex interpolation, using the homotopy class of the original
map to determine the lifts. This gives prescribed maps on the
retained parts of the four original faces.

If the placement misses $F$ and is in $E$, use ordinary straightening
on $\Delta$. Otherwise partition the lifted tetrahedron by the planes
of all meeting frontier triangles, adding planes through their edges
to delimit each triangle. Include also planes extending the diagonals
just chosen on the original faces. Here edge planes are chosen transverse to the face being delimited.
This finite arrangement cuts
$R_\tau$ into convex cells with uniformly bounded total complexity
for fixed $L$, since a bounded number of planes is involved.
Triangulate compatibly by barycentric subdivision. This refines
the face triangulations and the frontier triangles. On the original
faces keep the prescribed maps exactly. At other vertices use
$f\tau$, and on other edges use straight interpolation in the lifted
homotopy class. Map each remaining triangle by coning its mapped
edges to the image of its center, using $f\tau$ there. Finally
cone the boundary of each small tetrahedron to the image under
$f\tau$ of its center. On each refined simplex lift the
original map first. At a vertex lying on an original face, lift
its prescribed homotopy starting from this lift. This fixes the
terminal vertex lift. At all other vertices take the constant track.
Restrictions to a common face differ only by a single deck
transformation, since the initial lifts do and the prescribed vertex
tracks agree. Geodesic interpolation and coning commute with this
transformation. This defines the homotopy simplex by simplex,
without any assumption on the fundamental group of $R_\tau$.
On a frontier triangle all images
and all interpolation tracks remain in its target plane. This holds
also on its intersection with an original face, where the prescribed
map straightens each intersection segment between its two endpoints.

Call the resulting map $g_\tau$. A restriction of a prescribed
straight face map to a smaller geodesic triangle still parametrizes
a straight triangle, possibly degenerate. This follows in projective
coordinates, or by normalizing positive linear combinations of
hyperboloid vertices. Each final cone over a triangle or one of its
three sectors therefore has absolute integral at most $\vthree$.
Consequently $\left|\int_{R_\tau}g_\tau^*\omega\right|$ is bounded
by a constant for placements meeting $F$, and by $\vthree$ for all
other placements.

The straight homotopy in lifts from $f\tau$ to $g_\tau$ changes
the integral by the sum of the boundary prism integrals, by Stokes'
theorem. The frontier terms vanish. For each original face, right
multiplication by reflection in that face fixes its restriction
pointwise and reverses the placement sign. Both the prescribed face
map and the homotopy there are unchanged. The corresponding signed
prism integral thus averages to zero. All choices can be made
measurably by ordering finite incidence data in the simplex
coordinates. For fixed $M,L,f,\omega$ these integrals are absolutely
integrable. Outside a compact set of centers the simplex lies deep
in an end and either misses $E$ or maps into one convex horoball
missing the support, including the straight homotopy. On the
remaining compact set the original map has bounded piecewise
derivative. Lifted images of individual triangles have bounded
diameter by length control there. Parametrizing the face triangles
from standard simplices by normalized linear combinations gives a
uniform bound for the prism integrals even when a source triangle
becomes thin. Their number is bounded as above.

We can now replace the inner map in \eqref{average} by $g_\tau$.
The total measure is $\vol M$, and only a bounded measure of
placements needs the larger bound. Hence
$v\int_E f^*\omega\le\vthree\vol M+O_L(1)$. Sum over the four
exteriors, include $B$, exhaust by compactly supported forms and
divide by two.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{global}]
Finish the pants of $A$ as in Lemma~\ref{forward} to obtain
$P\in\PPs$ with $h(P)\ge2(n-2)$ and volume at most $\vol A+\voct$.
Take manifolds of volume $\mu_n^+$ along a subsequence realizing
the lower limit. For every fixed finite regular tetrahedron,
Lemma~\ref{smear} gives
\[
      \inf_{\PPs}p\le
        \frac{\vthree}{v}\liminf_{n\to\infty}\frac{\mu_n^+}{n}.
\]
Now let the tetrahedra tend to the regular ideal one, so
$v\to\vthree$. Together with the upper comparison and
Theorem~\ref{reduce} this proves the result.
\end{proof}

\begin{cor}\label{excessrank}
Among orientable cusped manifolds without boundary one has
\[
 \lim_{n\to\infty}\frac{\mu_n^+}{n}
  =\inf\{q(M): b_1(M;\QQ)>n(M)\}.
\]
Consequently Agol's conjecture is equivalent to the inequality
$\vol M\ge n(M)\voct$ on this class, with no lower threshold
on the number of cusps.
\end{cor}
\begin{proof}
The image of boundary homology has rank $n(M)$, by the duality
calculation of Section~\ref{sec:group}. Hence the strict inequality
on $b_1$ is equivalent to the existence of a primitive integral
character vanishing on every peripheral group. Indeed, clear
denominators in a nonzero rational functional annihilating the image
and divide by the positive generator of its image in $\ZZ$.
The cyclic cover of degree $j$ then has $j n(M)$ cusps.
Consequently $\mu^+_{j n(M)}/(j n(M))\le q(M)$ for every $j$.
Conversely every $M\in\HHs$ admits such a character by intersection
with the nonseparating surface. Apply Theorems~\ref{global}
and~\ref{reduce}, and use the Whitehead link upper bound.
\end{proof}

\section{A reduction with three joining annuli}\label{three}
Let $\mathcal Q$ consist of manifolds with two boundary pants,
three annular cusps all joining the two pants, and $h\ge0$ torus
cusps. Let $\mathcal Q^*$ consist of the members with $h\ge1$,
systole greater than $\sigma$, and no separating, properly embedded
totally geodesic pant disjoint from the boundary.

\begin{thm}\label{final}
One has
\[
 \lim_{n\to\infty}\frac{\mu_n^+}{n}
        =\inf_{Q\in\mathcal Q^*}\frac{\vol Q}{h(Q)} .
\]
Thus the remaining inequality can be taken to be
$\vol Q\ge h(Q)\voct$ on $\mathcal Q^*$. A violation must have
$h(Q)\ge3$.
\end{thm}
\begin{proof}
First take any $Q\in\mathcal Q$ with $h>0$. Make a chain of $j$
copies, always matching the ends so the three annuli run through
the whole chain. Attach the single-octahedron return block to
one end. The result is in $\PPs$, with $jh$ torus cusps and volume
$j\vol Q+\voct$. Thus $\inf_{\PPs}p\le\vol Q/h$.

In the other direction take $P\in\PPs_\sigma$. Make a block $K$
by identifying corresponding black faces of two oppositely oriented
regular ideal octahedra with checkerboard coloring. The four
white faces double to pants, labeled $1,2,3,4$. There is one
annulus $ab$ for each unordered pair of distinct pants, from the
two squares at the common ideal vertex. This is the usual block of
fundamental shadow links \cite{CostantinoD}.
Its double has no geodesic of length at most $\sigma$.
Indeed the folding argument of Lemma~\ref{caplemma} applies directly:
the outward normals of the regular octahedron are
$(1,\pm1,\pm1,\pm1)/\sqrt2$ in time-first Lorentz coordinates.
Distinct inner products are $0,-1,-2$, so the same short-loop
argument gives the assertion.

Attach the two ends of $P_j$ to pants $3,4$ of $K$. At each attach
the joining end to $34$ and the two return ends to the ends going
to $1$ and $2$. The through annulus closes with $34$ to a torus.
The two returns now each join $1$ to $2$, as does $12$. The
result $Q_j$ belongs to $\mathcal Q$ and satisfies
\[
   h(Q_j)=j(h(P)+1),\qquad
   \vol Q_j=j\vol P+2\voct .
\]
It has systole greater than $\sigma$, since after closing the two
free pants a geodesic of length at most $\sigma$ would miss every seam by
Lemma~\ref{tube}. It would then be in one of the original blocks.

If there is a properly embedded separating geodesic pant in the interior, cut along
it. Each original boundary pant lies on a different side. Indeed
the number of pants of any piece is even since their punctures
are paired by annuli. On taking sufficiently deep sections, each
original joining annulus must be crossed by at least one puncture
circle, since its ends are on opposite sides. There are just three
circles, hence one on each annulus and none on a torus. The two
new pieces therefore belong to $\mathcal Q$ and both volume and
$h$ add. No shorter closed geodesic is created by cutting.
The process ends by Miyamoto's lower bound $\voct$ per piece
\cite{Miy}. Discarding pieces with $h=0$ only lowers the total
volume while preserving total $h$. Some remaining piece belongs to
$\mathcal Q^*$ and has volume divided by $h$ at most
$\vol Q_j/h(Q_j)$. Pass to the limit in $j$ and use
Theorems~\ref{reduce} and~\ref{global}.

Finally, with three annular cusps and at least one torus cusp
one has $\vol Q\ge2\voct$ by Yoshida's estimate
\cite[Lemma~3.2 and Theorem~4.1]{Y}, as stated in \cite[Theorem~2.7]{Z}. This suffices for
$h=1,2$.
\end{proof}

\begin{cor}\label{plain}
Equivalently the same infimum is obtained from
$\vol N/(n(N)-3)$ for manifolds $N$ without boundary having at
least four cusps, systole greater than $\sigma$, and an embedded
geodesic pant meeting three distinct cusps.
\end{cor}
\begin{proof}
Identify the pants of $Q\in\mathcal Q^*$ so that each joining
annulus closes to its own torus. Lemma~\ref{tube} preserves the
length restriction. Conversely such a pant in $N$ is nonseparating:
a transverse loop on one of its cusp sections crosses it once.
Cutting gives a member of $\mathcal Q$ with $h=n(N)-3$. Apply
the first paragraph of the preceding proof.
\end{proof}

\section{A test involving just one distinguished cusp}
There is also a formulation with no boundary and no subtraction
from the cusp number. For an embedded oriented geodesic pant
meeting a single torus cusp, the three oriented sections are
parallel simple curves on that torus. Call their orientations
mixed if they represent both signs of a primitive class. This
property is independent of the orientation choices.

\begin{cor}\label{mixed}
Let $\mathcal U$ consist of the manifolds without boundary with
$\sys>0.104$ admitting such a pant with mixed orientations on one
cusp. Then
\[
   \lim_{n\to\infty}\frac{\mu_n^+}{n}
    =\inf_{\mathcal U}q=\inf_{\mathcal U\cap\GGs}q .
\]
The last infimum is unchanged on requiring any fixed number of
disjoint copies of $S_*$ with disjoint collars as in Theorem~\ref{reduce}
and connected complement.
\end{cor}
\begin{proof}
On a transverse circle of the torus the signed intersection with
the three curves is $\pm1$. Thus the pant is nonseparating.
Cut along it. Consecutive curves with different signs bound a
return annulus, since the region between them meets the same side
of the oriented pant at its two ends. Consecutive curves with equal
signs yield a joining annulus. The two sign changes give one
return on each side. We get $P\in\PPs_\sigma$ with
$h=n-1$ and $p(P)=q(N)$ for the original manifold $N$.
This proves the required lower bound on $\mathcal U$.

For the opposite bound, start with any $P\in\PPs_\sigma$.
In the chain $P_j$ with $j\ge2$ change the matching at just one
internal seam. Match the through puncture on each side to a
returning puncture on the other side, and pair the two remaining
punctures. The through path now crosses this seam three times,
twice in one direction and once in the other. The two returns
have become part of this path. The chain still has one joining
annulus and one return at each outer end, but loses exactly one
torus cusp.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[ink,thick,x=.88cm,y=.8cm]
\foreach \a in {0,6}{
 \draw[gray,densely dashed] (\a+2,-1.45)--(\a+2,1.45);
 \draw[teal,line width=1.15pt] (\a,1)--(\a+1.55,1)
    (\a+1.55,0) ..controls (\a+.4,0) and (\a+.4,-1)..(\a+1.55,-1);
 \foreach \b in {-1,0,1}{\fill (\a+2,\b) circle(1.65pt);}
}
\draw[teal,line width=1.15pt] (1.55,1)--(4,1)
(1.55,0)--(2.45,0) ..controls (3.6,0) and (3.6,-1)..(2.45,-1)--(1.55,-1);
\draw[teal,line width=1.15pt] (7.55,1)--(8.45,1)
..controls (9.6,1) and (9.6,0)..(8.45,0)--(7.55,0)
(7.55,-1)--(10,-1);
\draw[teal,->] (7.62,1)--(7.91,1);
\draw[teal,->] (8.39,0)--(8.10,0);
\draw[teal,->] (7.62,-1)--(7.91,-1);
\node[font=\small] at (2,-1.85){One path and one circle};
\node[font=\small] at (8,-1.85){One path};
\end{tikzpicture}
\caption{The two matchings at a seam. Each strand records a cusp
annulus. The three dots mark the ends of the gluing pant.}
\end{figure}

Complete the modified chain using the two copies of $X$ and the
graph cover from Section~\ref{fixedmetric}. All three punctures of the chosen seam
are on the same torus with mixed orientations. This remains true
in the graph cover since all cover gluings occur on closed surfaces.
The proof using Lemma~\ref{tube} still gives $\sys>\sigma$.
The bounds for $t_j$ in \eqref{counts} shift down by one and all
volumes are unchanged. Thus the limiting ratio is still $p(P)$,
as required.
\end{proof}
This variant allows the two restrictions, a specified genus-two
geometry and a pant on one cusp, to be imposed at the same time.
It does not supply a density independent of the starting block.

\section{A quantitative consequence of drilling}
Set $\lambda=\lim\mu_n^+/n$. By Theorem~\ref{thm:main}, $\lambda\ge1.907$.
The following bound records the cost of short geodesics without
assuming the conjectural value of $\lambda$.

\begin{prop}\label{defect}
Suppose a manifold $N$ without boundary contains an embedded
geodesic pant $S$ meeting $u$ distinct torus cusps. Put
$\varepsilon=1$ if cutting at $S$ produces a return annulus and
$\varepsilon=0$ otherwise. Starting with $N$, drill one primitive
geodesic of length at most $\sigma$ at a time, straightening $S$
after each drilling, until no such geodesic remains. Every such
sequence terminates, and its length $r$ satisfies
\[
     \vol N\ \ge\
     \lambda\big(n(N)-u+\varepsilon\big)+(\lambda-0.22)r .
\]
In particular, if all three punctures lie on one cusp with mixed
orientations, then $\vol N-\lambda n(N)\ge1.687r$.
\end{prop}
\begin{proof}
Some cusp sees an odd number of the three punctures. A transverse
loop on that torus has odd mod-two intersection number with $S$,
so cutting gives a connected piece. It has $n(N)-u$ torus cusps
and three annuli. When there is a return it belongs to $\PPs$.
Otherwise it belongs to $\mathcal Q$. Consequently its volume
is at least $\lambda(n(N)-u+\varepsilon)$ by
Theorems~\ref{reduce} and~\ref{global} and the first comparison
in Theorem~\ref{final}. In the case $\varepsilon=0$ and $n(N)=u$
the estimate simply follows from positivity.

As in Lemma~\ref{drill}, at each step the geodesic misses the pant.
Adams' theorem restores the geodesic representative after drilling
without changing $u$ or $\varepsilon$. Each step adds one cusp and
increases volume by less than $0.22$, so Adams' volume bound forces
termination. Apply the preceding paragraph to the final manifold
and subtract at most $0.22r$.
\end{proof}

For example, if all three punctures lie on one cusp with mixed
orientations and $\vol N<\lambda n(N)+1.687$, then $\sys N>0.104$. This is a restriction relative to the actual slope.
It would be circular to insert $\voct$ for $\lambda$ in this
estimate when trying to determine the slope.

\section*{Scope and verification}
For fixed $n$, Schmalian \cite[Proposition~1.4]{Sch} gives an
algorithm producing a finite list containing every orientable
minimizer. Such a list may include manifolds of larger volume.
The estimates here do not require constructing that list.

The argument leaves Agol's conjecture open. In the reduction to
Theorem~\ref{final}, the three annuli are forced to go straight
through any separating pant. There is no proof here that the
remaining torus cusps in a piece without such a separation cost
$\voct$ each. In the closed-surface formulation,
\eqref{counts} can dilute the selected surfaces as the length
of the chain increases. No argument here forces a different
system meeting the density threshold in Proposition~\ref{wide}.
In particular a positive density with an unspecified constant
does not justify invoking that proposition to conclude a
contradiction.

\section*{Use of artificial intelligence and computation}
OpenAI's ChatGPT was used extensively in developing and checking
the arguments, locating literature, preparing Python checks and
writing the English text and \LaTeX{} source. SnapPy \cite{Snap}
and Python were used to obtain or compare face pairings for
\texttt{m124} and \texttt{x255}, check edge classes and cusp links,
and explore examples. Python was also used to check scalar estimates.
The arguments include the face pairings and analytic estimates
they use. They do not rely on an enumeration of manifolds or the
completeness of a census. This preprint has not undergone independent
mathematical review.

\end{document}